\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Double cosets and dimension fields in the rank-finiteness problem for fusion categories},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\newcommand{\F}{{\mathcal F}}
\newcommand{\C}{{\mathcal C}}
\newcommand{\B}{{\mathcal B}}
\newcommand{\E}{{\mathcal E}}
\newcommand{\K}{{\mathcal K}}
\newcommand{\M}{{\mathcal M}}
\newcommand{\N}{{\mathcal N}}
\newcommand{\D}{{\mathcal D}}
\newcommand{\Z}{{\mathcal Z}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Diag}{\operatorname{diag}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexpaper}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Double cosets and dimension fields in the\\
rank-finiteness problem for fusion categories\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 29 December 2026
\end{center}

\noindent\textbf{Abstract.}
We prove rank-finiteness for $G$-quadratic fusion categories over
$\CC$ for every finite group $G$, answering the question highlighted
by Edie-Michell, Izumi and Penneys. This also proves Schopieray's
conjecture bounding near-group multiplicities for each finite
group. More generally, we prove
Ostrik's rank-finiteness conjecture whenever the ratio of any
two nonintegral simple Frobenius--Perron dimensions is rational.
In this class, which includes all near-integral fusion categories,
even a bound on the intrinsic global dimension implies finiteness.
We also prove finiteness without any rank bound for categories
with two double cosets over a fusion subcategory of bounded
Frobenius--Perron dimension, which may be nonintegral.
For categories of bounded rank whose Frobenius--Perron
dimension belongs to a fixed number field, we prove finiteness
when its absolute norm is odd. In general we reduce failure
over a fixed field to a real quadratic subfield.
With three double cosets over an integral subcategory, we
prove that all but finitely many categories of any fixed rank
have a pseudo-unitary Galois conjugate.
We require no pivotal structure, braiding or positivity assumption
for these results.
In the two-class problem a conductor bound leaves arbitrarily
large powers of a quadratic
unit. We separate the two extreme powers using a primitive prime
divisor and the local modular action at two. In a modular factor
obtained by de-equivariantization, no twist order is divisible by
both primes. Two parity constraints on second indicators then
exclude any unbounded sequence. The extension to a nonintegral
base uses module traces and a four-term $S$-unit equation.
For the field results we show that in any minimal unbounded
family every nontrivial Galois translate of the vacuum gives
a generating object.

\section{Rank-finiteness and simple dimensions}\label{intro}
Ostrik asked whether the rank of a complex fusion category bounds
the number of tensor equivalence classes \cite[p.~2]{O2}.
The rank counts isomorphism classes of simple objects.
Cuntz \cite[p.~967]{CW} records the general conjecture at
the 2007 Oberwolfach Arbeitsgemeinschaft on conformal field
theory, attributing it to Wang and Ostrik.
Edie-Michell, Izumi and Penneys \cite[p.~494]{EIP} singled
out the $G$-quadratic case. Here the simple objects consist of
a finite group $G$ of invertibles and one further orbit under
left multiplication by $G$. For a fixed $G$ the orbit size is bounded,
but the multiplicities in products of orbit objects need not be
bounded at the level of fusion rings.

Our hypothesis concerns dimensions alone. We consider
the classes of simple Frobenius--Perron dimensions in
$\mathbb R_{>0}/\Q_{>0}$. The identity class consists of the integral
dimensions, since all the dimensions are algebraic integers.

\begin{theorem}\label{main}
For each positive integer $r$ there are only finitely many complex
fusion categories of rank $r$, up to tensor equivalence, whose simple
Frobenius--Perron dimensions represent at most two classes in
$\mathbb R_{>0}/\Q_{>0}$.
\end{theorem}

The common irrational factor and the ratios may vary with the
category. The hypothesis is stronger than requiring that all
dimensions lie in a real quadratic field. For instance, the
Deligne product of two Fibonacci categories has dimensions
$1,\varphi,\varphi,\varphi^2$, where $\varphi=(1+\sqrt5)/2$,
and thus has three classes.

The more general Theorem~\ref{doublethm} below concerns a
fusion subcategory $\B$ for which all outside simples form
one double coset. This means that for any two such simples $X,Y$
there exist simple $b,c\in\B$ with $Y$ a summand of $bXc$. We
prove that a bound on $\FP\B$ alone gives finiteness in this setting.
For a nonintegral base the outside dimensions can have
irrational ratios, so Theorem~\ref{main} does not apply directly.

\begin{corollary}\label{examples}
Rank-finiteness holds in each of the following classes.
\begin{enumerate}
\item Categories with a fusion subcategory of corank one.
\item Categories in which the invertible objects act transitively
by left tensor product on the noninvertible simples.
\item Categories with an integral fusion subcategory $\B$ such that
the simples outside $\B$ form one $\B$--$\B$ double coset.
\end{enumerate}
For every finite group $G$ there are only finitely many
$G$-quadratic fusion categories over $\CC$, up to tensor equivalence.
In particular, only finitely many integers $m\geq 0$ occur in
complex fusion categories with simple objects
$G\sqcup\{X\}$ and products
\[
  gX=Xg=X,\qquad X^2=\sum_{g\in G}g+mX .
\]
\end{corollary}

\begin{proof}
In the first case, for every simple $b$ of the subcategory,
$bX$ is a sum of copies of the remaining simple $X$, so $\FP(b)$
is integral. In the second case all noninvertible simples have
the same dimension. In the third case the positive dimension
vector outside $\B$ is a Perron vector of the integral matrix
for left and right multiplication by
$R_\B=\sum_{b\in\Irr\B}\FP(b)b$, acting by $x\mapsto R_\B x R_\B$.
The single double coset makes this matrix strictly positive, and
its Perron eigenvalue is $(\FP\B)^2$. Its Perron line is therefore
defined over $\Q$. In the $G$-quadratic case the extra orbit
has constant dimension and the rank is at most $2|G|$.
The final assertion is the case of a singleton orbit.
\end{proof}

Etingof, Nikshych and Ostrik proved finiteness for a fixed fusion
ring and rank-finiteness in the weakly integral case
\cite[Theorem~2.28 and Proposition~8.38]{ENO}.
Bruillard, Ng, Rowell and Wang proved the modular case
\cite[Theorem~3.1]{BNRW}.
Jones, Morrison, Nikshych and Rowell extended it to braided and
$G$-crossed braided categories
\cite[Theorem~4.6 and Corollary~4.7]{JMNR}. The center of every
fusion category is braided, but bounding its rank in terms of the
original rank is itself a central difficulty.

In Sections~\ref{normsection}--\ref{plane} we remove
the restriction on double cosets. For a proper fusion
subcategory $\B$, write $n=\FP\B$ and $D=\FP\C$. Under
bounds on rank and $n$, Theorem~\ref{normbound} gives
\[
       |N_{\Q(D/n)/\Q}(D/n-1)|\gg\sqrt D .
\]
Palcoux \cite[Theorem~50.2]{Pa6} proved rank-finiteness
when $D$ has odd prime degree or lies in a fixed number field
of odd degree. We consider an arbitrary fixed number field.
Theorem~\ref{degreecase} gives finiteness when $N(D)$ is odd,
where $N$ denotes absolute norm from the field generated
by its argument. If finiteness fails over the fixed field,
it fails over a real quadratic subfield. Without a parity
assumption, Theorem~\ref{largeprimes} shows that primes up to
$(\log D)^{1-\eta}$ contribute only $o(\log D)$ to $\log N(D)$
for every $0<\eta<1$. Theorem~\ref{relativecase} gives further
odd-norm cases with varying fields. It suffices, for instance,
that the largest subfield of $\Q(D)$ in which two splits
completely have odd prime degree.
Theorem~\ref{escapethm} permits varying fields without a
parity assumption. For some fixed $\rho>0$, it suffices that
all subfields of $\Q(D)$ of conductor at most $D^\rho$ lie
in a prescribed field of odd degree.
Theorem~\ref{thirdheight} shows that at bounded rank
and large $D$, at least three irreducible representations
of the signed order have formal codegrees with a conjugate
of size at least a fixed power of $D$. In a pivotal category
this also holds for the ordinary fusion ring. For quadratic
$D$, Theorem~\ref{irrationalheight} gives descent to a
pseudo-unitary conjugate, up to finitely many exceptions,
when the irrational signed codegrees off the dimension orbit
have bounded conjugates. Theorem~\ref{threecase} identifies
a nontrivial integral subcategory with three double cosets
when just three constituents of the signed regular algebra
have large codegrees. Conversely,
for three double cosets over any integral subcategory,
Theorem~\ref{threegeneral} proves descent up to finitely many
exceptions and gives two arithmetic alternatives for the
remaining dimensions. In the first alternative
Propositions~\ref{singlecase} and \ref{invertcase}
identify the one-sided components and show that both
outside bimodule categories are invertible. Theorem~\ref{relativefull} proves
rank-finiteness over a fixed number field when the number
of double cosets over an integral base equals the degree
of the field of all simple dimensions.

For a real quadratic field $K=\Q(D)$, write $D/D'=\eps^t$
with $\eps>1$ generating the totally positive units and
the prime denoting conjugation. Let $E$ be the intrinsic
global dimension. The denominators of the traces of $1/D$
and $1/E$ need not control the denominator of the entire
projection onto a dimension plane. Sections~\ref{fractions}
and \ref{primitivenorm} address this loss. With bounded
rank and both trace denominators bounded we prove finiteness
if $t$ has at most two distinct odd prime divisors. We also
obtain a simultaneous bound on the multiplicities of the
primitive primes, under a condition on the integral
subcategory, without any rank or denominator bound
in the pseudo-unitary case. The unrestricted fixed-rank
problem remains open.

The first class of Corollary~\ref{examples} is the near-integral
class of Dong and Schopieray \cite{DS}. The second includes the
generalized near-group categories. Edie-Michell, Izumi and Penneys
\cite[Theorem~A]{EIP} classified the unitary $C_2$-quadratic
categories.
In his 2022 talk at the CRM in Montréal, Schopieray asked for a
bound on the near-group multiplicity $m$ for each finite group,
and singled out $m=k|G|$ with $G$ abelian
\cite[pp.~6 and 8]{CRM}. The singleton-orbit case of
Corollary~\ref{examples} answers both questions.
Schopieray \cite[Theorem~1.1]{Elem} classified the admissible
multiplicities for nontrivial elementary abelian $2$-groups.
For an abelian group of odd order and odd $m$, Blasco
\cite[Theorem~6.7]{Bl} proved that $m=|G|$.
For abelian $G$ and $m$ a positive multiple of $|G|$,
Schopieray, Wang and Yu \cite[Proposition~6.2 and Theorem~6.7]{SWY}
bounded the conductor and excluded such multiplicities for
infinite families of groups.

For $G=C_4$, Meng and Yu \cite[Theorem~1.1]{MY} obtained
the list $0,3,4$. For $G=C_7$, the necessary list $0,6,7,14,42$ is given in
\cite[Theorem~1.1]{Zh}. Palcoux and Wang
\cite[Theorem~8.1]{PW} also report constructions at every level
on this list. For $C_{13}$ their Proposition~8.3 shows that
a multiplicity above $13$ is either $4680$ or a multiple of
$4680$ at least $6\,074\,640$. We use the idea from \cite[Proposition~4.1]{Zh} of
separating extreme character values by a primitive prime divisor.
We do not require the invertible objects to lift to the center.
Our result is qualitative. The proposed sharp bound for $C_p$
in \cite[Question~8.2]{PW} remains a separate problem.

The dimension condition also gives a restricted form of the
discreteness asked for by Etingof, Nikshych and Ostrik
\cite[arXiv version, p.~13]{ENO}.

\begin{corollary}\label{global}
Among the categories of Theorem~\ref{main}, only finitely many
tensor equivalence classes have intrinsic global dimension at
most a given real number. For each positive integer $N$ there
is a $\delta_N>0$ such that a category in this class having
exactly $N$ invertible simples is either pointed or has
intrinsic global dimension greater than $N+\delta_N$.
\end{corollary}

\begin{proof}
We use Theorem~\ref{main} and the notation of
Proposition~\ref{rigidparams} below. When $\FP\C$ is integral,
$\C$ is pseudo-unitary \cite[Proposition~8.24]{ENO} and
$\operatorname{rank}(\C)\le\dim\C$.
Otherwise the integral simples number at most $n$ and the
remaining simples number at most $l=n/\alpha\le n$.
By pseudo-unitarity of the integral subcategory, it
contributes $n$ to $\dim\C$, and all
squared norms are positive \cite[Theorem~2.3]{ENO}.
Thus $\operatorname{rank}(\C)\le2\dim\C$, proving finiteness.
For the second assertion each invertible contributes one, so the
nonpointed categories in question have dimension strictly above
$N$. Finiteness up to $N+1$ gives the gap.
\end{proof}

This proves the gap proposed in \cite[p.~11]{CRM} within our
class. On p.~12 of that talk the gap was used conditionally to
obtain rank-finiteness for a single nontrivial simple dimension.
Here the gap follows from rank-finiteness.

To see the difficulty left by a conductor bound, take $\lvert G\rvert=n$
and $m=kn$, with $k$ a positive integer. Put $d=\FP(X)$,
$D=n+d^2$, and suppose $d$ is irrational. Denote quadratic
conjugation by a prime. Then
\[
 u=D/D'=d^2/n,\qquad u+u^{-1}=2+nk^2,\qquad
 \frac1D+\frac1{D'}=\frac1n .
\]
The field can remain fixed as $k$ grows along a Pell sequence.
For instance, if $n=7$ and $(8+3\sqrt7)^j=v+w\sqrt7$, the choice
$k=2w$ satisfies these equations with $u=(8+3\sqrt7)^{2j}$.
The arithmetic possibility of these parameters says nothing about
the existence of associativity constraints.

We first obtain the same unit parameter for the full class of
Theorem~\ref{main}. For a hypothetical unbounded sequence the local
Weyl matrix of the center at two has uniformly bounded row
supports and entries in a fixed finite set. This uses the local integrality theorem of Palcoux \cite{Pa},
whose required part we prove below. In each of the resulting
short linear relations we compare two limits, one taken before
and one after quadratic conjugation. At a primitive divisor the
contributions from intermediate powers are fixed by the local
group. Up to these terms, the resulting vector is the difference
between the Galois translate of a regular object and the object
itself. We use its centralizer to separate the two parts
of the twist spectrum. The final obstruction comes from comparing
second indicators before and after restriction to a subcategory.

Section~\ref{double} handles the nonintegral base. The squared
norms and the positive dimensions of the outside simples give
two a priori different parameters. A unit equation identifies
them up to inversion. We then pass to a pseudo-unitary
subcategory in which a conjugated formal codegree identity
forces the base to be integral.

For the field results, a rank descent gives a family in which
all proper subcategories have bounded dimension. We use the
centralizer of the objects lying over these subcategories
to force generation. This supplies the key hypothesis in the
interpolation argument of Palcoux and Wang \cite[\S94]{PW}.
The remaining fixed-field case is quadratic. Here we use the
second indicator to exclude odd norm.

\section{The quadratic parameter and positive dimensions}\label{param}
For a fusion category $\C$ we distinguish its intrinsic global
dimension $\dim\C$, the sum of the squared norms, from $\FP\C$,
the sum of the squares of the simple Frobenius--Perron dimensions.
Equality defines pseudo-unitarity. We write $[V:Y]$ for the
multiplicity of a simple $Y$ in $V$. In the fusion ring $Y^*$
denotes the dual class. Left and right duals have the same class
by semisimplicity and rigidity.

\begin{proposition}\label{rigidparams}
Let $\C$ satisfy the dimension condition of Theorem~\ref{main},
with $\FP\C$ irrational. Its integral simples form a fusion
subcategory $\B$. Write $n=\FP\B$ and number the remaining
simples $X_i$ so that
\[
  \FP(X_i)=w_i d,\qquad
  w_i\in\ZZ_{>0},\quad \gcd_i w_i=1,\qquad l=\sum_i w_i^2 .
\]
Then
\begin{equation}\label{quadratic}
 d^2=\alpha+md,\qquad
 \alpha=n/l\in\ZZ_{>0},\quad m\in\ZZ_{>0}.
\end{equation}
The $X_i$ form a single indecomposable left $\B$-module
component. For fixed $n$, apart from bounded $m$, the category
has a pseudo-unitary Galois conjugate.
\end{proposition}

\begin{proof}
A product of integral simples contains no $X_i$, since otherwise
its dimension has a strictly positive coefficient of the irrational
number $d$. The number $d$ is an algebraic integer by Bézout's
identity. The products $X_i X_i^*$ express $d^2$ as
$\alpha+md$ with rational $\alpha>0$ and $m\geq 0$. The
coefficients $\alpha w_i^2$ and $m w_i^2$ count respectively
the integral dimension and the sum of the weights outside $\B$
in these products. They are integers for every $i$, proving
integrality in \eqref{quadratic}. Irrationality of $\FP\C$
excludes $m=0$.

There is a direct way to recover $\alpha$ and the module
components at once. Multiplication by an object of $\B$ preserves
the outside simples as a set of possible constituents, by rigidity.
For $R_\B=\sum_{b\in\Irr\B}\FP(b)b$, reciprocity gives
\[
 [R_\B X_j:X_i]=
 \sum_{b\in\Irr\B}\FP(b)[X_i X_j^*:b]=\alpha w_iw_j .
\]
The last equality compares the rational parts of the dimensions
in the basis $1,d$. This strictly positive matrix has rank one,
so the outside simples form a single left component.
Applying dimensions to $R_\B X_j$ gives $n=\alpha l$.

Let $d'=m-d$ be the conjugate of $d$. Put
$D=n+ld^2$ and $D'=n+l(d')^2$. Since $dd'=-\alpha$, we have
\begin{equation}\label{reciprocal}
 \frac1D+\frac1{D'}=\frac1n,\qquad
 \frac{d}{D}+\frac{d'}{D'}=0 .
\end{equation}
In particular the vectors of the dimension character and its
quadratic conjugate are orthogonal, since $n+ldd'=0$.

We give the positivity argument since the category need not
come with a pivotal structure. In the sphericalization
\cite[Proposition~5.14 and the proof of Proposition~8.22]{ENO},
a simple $Y$ has two lifts of dimensions $\pm |Y|$, where
$|Y|$ is the positive square root of its squared norm.
Let $Y^+$ denote the positive lift of $Y$. The other lift is
$\eta\otimes Y^+$, where $\eta$ is the lift of the unit of
dimension $-1$. For $b\in\Irr\B$, the squared norm is intrinsic
to the full fusion subcategory containing $b$, so $|b|=\FP(b)$
by \cite[Propositions~8.23--8.24]{ENO}. Positive lifts over $\B$
are closed under products, since any negative summand would
strictly decrease the dimension. Duals preserve positive lifts.

Set $y_i=|X_i|$ and write $M_b$ for the matrix of multiplicities
in $bX_i$, with input indexed by the row. Comparing dimensions
upstairs gives
\[
  \FP(b)y_i\leq\sum_j (M_b)_{ij}y_j.
\]
The relation $M_b^t=M_{b^*}$ and $M_{b^*}w=\FP(b)w$ show
that weighting these inequalities by $w_i$ and summing gives
equality. As every $w_i$ is positive, equality holds in each row.
Thus $b^+ X_i^+$ has only positive summands. The vector $(y_i)_i$
is a positive eigenvector for the action of $R_\B$, hence
$y_i=w_i e$ for a single $e>0$.
Moreover, $b^- X_i^+=\eta\otimes b^+ X_i^+$ has only negative summands, so
$\Hom(b^-, X_i^+(X_i^+)^*)=0$ by rigidity.
The integral outputs contribute $\alpha w_i^2$. Comparing the
remaining signed weights gives
\[
  e^2=\alpha+Me,\qquad M\in\ZZ,\qquad |M|\leq m .
\]
Indeed, $M w_i^2$ is the signed sum of the outside weights in
this product. The common coefficient $M$ is integral by the
same gcd argument.

Write $E=\dim\C=n+le^2$. Proposition~8.22 of \cite{ENO} gives
$E/D$ algebraically integral. For $L=\Q(e,d)$ set
$\mathfrak n(z)=|N_{L/\Q}(z)|^{1/[L:\Q]}$. We obtain
\[
 n\sqrt{4+m^2/\alpha}=\sqrt{DD'}=\mathfrak n(D)
             \le \mathfrak n(E).
\]
If $e$ is rational, both $e$ and $\alpha/e=e-M$ are positive
integers. Thus $\mathfrak n(E)=E\le n(1+\alpha)$, which bounds
$m$. Otherwise $\mathfrak n(E)=n\sqrt{4+M^2/\alpha}$ by the same
quadratic norm computation. This forces $|M|=m$ and gives
$e=d$ or $e=-d'$. Hence $E=D$ or $E=D'$.
In the latter case apply an automorphism of $\CC$ interchanging
$D$ and $D'$. The squared norms are transported by this
automorphism, while the fusion rules and their positive dimension
character stay unchanged. The resulting category is pseudo-unitary.
\end{proof}

Suppose Theorem~\ref{main} fails and choose the least rank for
which it fails. Bounded $\FP\C$ bounds all the fusion
coefficients, hence gives finiteness by \cite[Theorem~2.28]{ENO}.
We may take a sequence with $D\to\infty$ and $D$ irrational
by \cite[Proposition~8.38]{ENO}. The same proposition bounds
$n$, so we may fix $n,l,\alpha$ and the list $w_i$, passing to a
subsequence. Proposition~\ref{rigidparams} allows us to take each
category pseudo-unitary with its positive spherical structure
\cite[Proposition~8.23]{ENO}. We have $m\to\infty$ and
\begin{equation}\label{u}
 u=\frac D{D'}=\frac{d^2}{\alpha},\qquad
 D=n(1+u),\qquad u+u^{-1}=2+\frac{m^2}{\alpha}.
\end{equation}
The quotient $u$ is an algebraic unit by the $d$-number
property of formal codegrees \cite[Theorem~1.2]{Ocode}.
In particular, $m^2/\alpha$ is an integer.
By minimality of rank, for all sufficiently large terms every
fusion subcategory containing some $X_i$ is all of $\C$.
Indeed, smaller ranks satisfying our hypothesis have bounded
simple dimensions, whereas $\FP(X_i)\ge d\to\infty$.
We retain this generating property throughout.

\begin{lemma}\label{field}
After passage to a subsequence the real quadratic field
$K=\Q(d)$ is fixed. Write $u=\eps^t$ for a generator $\eps>1$
of its totally positive units and $t\to\infty$. Then the
valuations of $D$ over $2$ are uniformly bounded. There are
rational primes $q\to\infty$ for which $\eps$ has order $2t$
at every prime of $K$ over $q$.
\end{lemma}

\begin{proof}
The dimension character field is $\Q(d)=\Q(D)=K$, since
$D=2n+lmd$. For its nontrivial quadratic character of conductor
$f_K$, Schopieray's estimate \cite[Theorem~5.1]{Sch} gives
\[
 \left|\frac1D-\frac1{D'}\right|\le f_K^{-1/2}.
\]
By \eqref{reciprocal} the left side tends to $1/n$, so only
finitely many fields occur. We also give a direct verification
of this finiteness after \eqref{gal}.

Use valuations normalized by $v(p)=1$ at a prime above $p$.
At a prime above $2$ let $k$ be the residue order of $\eps$.
If $k\nmid t$ then $1+\eps^t$ is a unit there.
Write $t=k2^a b$ with $b$ odd otherwise. The valuation is that
of $1+\eps^{k2^a}$, by factoring out the odd power.
Since $\eps^{k2^a}\to 1$ in the local field, these valuations
are bounded. Equation~\eqref{u} gives the assertion for $D$.

We include a primitive divisor argument. For the cyclotomic
polynomial $\Phi_j$ one has
\[
  \log\bigl|N_{K/\Q}\Phi_j(\eps)\bigr|
     =\varphi(j)\log\eps+O_\eps(1).
\]
Indeed, Möbius inversion reduces the error to a constant times
$\sum_{a\ge1}|\log(1-\eps^{-a})|$. If a prime over $p$
divides $\Phi_j(\eps)$, the residue order $k$ satisfies
$j=kp^a$ by reduction of cyclotomic polynomials.
For $a>0$ the valuation of $\Phi_j(\eps)$ equals
\[
 v(\eps^{kp^a}-1)-v(\eps^{kp^{a-1}}-1).
\]
Indeed the proper divisors of $k$ give units in the
cyclotomic product formula. The difference equals one for
$p\ge5$, by the binomial expansion since
$v(\eps^k-1)\ge 1/2>1/(p-1)$. At $2,3$ the differences are
bounded, since for each such place the same argument applies
after finitely many powers. For each $p\ge5$ the product of all
such norm contributions over $p$ is at most $p^2$, since $K$ is
quadratic. Thus the nonprimitive contribution to the absolute
norm is $O_\eps(j^2)$. As
$\varphi(j)\geq\sqrt{j/2}$, a primitive prime exists for
$j=2t$ sufficiently large. Its residue field has size at most
$q^2$ for the underlying rational prime $q$, whence $q\to\infty$.
Conjugation sends $\eps$ to its inverse, proving the assertion
at all primes above $q$.
\end{proof}

In what follows we discard finitely many terms whenever needed
to avoid a fixed finite set of primes. In particular $q$ is odd,
$q\nmid n$, and at every place above $q$ we have
\begin{equation}\label{modq}
 u\equiv -1,\qquad D\equiv0,\qquad
 d\equiv m/2,\qquad m^2\equiv-4\alpha .
\end{equation}
The last two congruences follow from $d^2=\alpha u=\alpha+md$.

\section{Local modular matrices}\label{local}
Let $\M$ be a pseudo-unitary modular category with positive
spherical structure. Write $S$ for the unitary normalization of
its modular matrix, $0$ for the tensor unit, and
$T=\Diag(\theta_Y)$ for the twists. We follow \cite[(1.6)]{NS},
using the double braiding with the first object dualized.
Write $\delta_Y=S_{0Y}$, so that
$\delta_Y=\FP(Y)/\sqrt{\FP\M}$. The entries of $S$ satisfy
\[
 S_{XY}/\delta_Y\ \text{is an algebraic integer},
 \qquad \delta_Y^{-2}\ \text{is an algebraic integer}.
\]
These are character values and formal codegrees of the
commutative fusion ring. In particular $S$ is unitary as a
matrix. Indeed the multiplication matrices are commuting normal
matrices with adjoint given by duality. Hence complex conjugating
a character value dualizes its argument. Together with $S^2$
equal to charge conjugation and the symmetry of $S$, this gives
$S^*=S^{-1}$.

Take a linear lift $\rho$ of the modular action, with
$\rho(s)=S$ and $\rho(t_0)=\lambda T$ for
\[
 s=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad t_0=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
Here $\lambda^3$ is the inverse multiplicative central charge.
For a center take $\lambda=1$. By the congruence and Galois
theorems \cite[Theorems~6.7--6.8]{NS}, \cite[Theorem~II]{DLN},
the action factors through $\SL_2(\ZZ/L)$ for
$L=\ord(\lambda T)$ and is defined over $\Q(\zeta_L)$.
For $a$ prime to $L$ and $\sigma_a(\zeta_L)=\zeta_L^a$,
\begin{equation}\label{gal}
 \sigma_a(S)=H(a)S=S H(a)^{-1},\qquad
 H(a)=\rho\bigl(\Diag(a,a^{-1})\bigr)
\end{equation}
with $H(a)$ a signed permutation. On the full representation
$\sigma_a$ acts by precomposition with conjugation by
$\Diag(a,1)$, as follows on the two generators. Thus all complex
embeddings take every matrix of the representation to a unitary
matrix.

\smallskip
\noindent\textit{A direct bound on the ramified primes.}
We verify the field finiteness in Lemma~\ref{field} independently.
Take $\M=\Z(\C)$, so $\sqrt{\FP\M}=D$ and
$\delta_Y=\FP(Y)/D\in K$, since the forgetful functor to $\C$
preserves Frobenius--Perron dimensions. As $\delta_0$ generates
$K\subset\Q(\zeta_L)$, the
orbit of the first row under Galois has exactly two elements.
By \eqref{gal} the other row is indexed by a simple $J$, with
positive sign since $1/D'>0$. The matrices $H(a)$ permute $e_0,e_J$
according to the quadratic character $\chi$ of $K$, where $e_Y$
denotes the coordinate vector at $Y$. Both vectors
are fixed by $T$ because $H(a)$ normalizes the upper unipotents.
Thus for $x=(e_0-e_J)/\sqrt2$ we have
\[
 H(a)x=\chi(a)x,\qquad
 \langle x,Sx\rangle=D^{-1}-(D')^{-1}.
\]
Indeed $S_{JJ}=S_{00}$ by applying quadratic conjugation twice.
For $a$ a unit modulo $L$, put $b=a^{-1}$ there. The identity
\[
 s t_0^a s^{-1}=t_0^{-b}\Diag(-b,-a)s t_0^{-b}
\]
and $\chi(-1)=1$ give
\[
 \sum_Y |(S^{-1}x)_Y|^2\theta_Y^a
   =\chi(a)\bigl(D^{-1}-(D')^{-1}\bigr).
\]
Let $p$ be an odd ramified prime of $K$, so $p\mid L$.
Keep $a=1$ on the prime-to-$p$ part of $L$ and vary it on the
$p$-part. There $\chi$ is the Legendre symbol, the unique
nontrivial quadratic character of the units. Multiply the last
identity by $\chi(a)$ and average. A twist contributes zero
unless its $p$-part has order exactly $p$, by summing first over
the lifts of each nonzero residue modulo $p$. In the latter case
the absolute value of its average is $\sqrt p/(p-1)$ by the
quadratic Gauss sum. Since the squared coefficients sum to one,
\[
 \left|D^{-1}-(D')^{-1}\right|\le\frac{\sqrt p}{p-1}.
\]
Since $|D^{-1}-(D')^{-1}|\to1/n$, all odd ramified
primes are bounded. Every odd prime dividing the squarefree
radicand of $K$ ramifies. This proves field finiteness.

\smallskip
\noindent\textit{Local factors.}
For a prime $p$ denote by $S_p$ and $S_{p'}$ the images of
the Weyl elements in the $p$-part and the complementary part
of the Chinese remainder decomposition. Thus $S=S_pS_{p'}$,
with commuting factors. The corresponding upper unipotents
act by the respective parts of $\lambda T$. Let $T_p$ denote
the diagonal of the $p$-parts of the twists. An absent factor
acts as the identity. The local group at $p$ is generated by the
upper unipotent with parameter one and its conjugate by $S_p$
(or by $S$), since elementary matrices generate over a local
ring. We call a vector $p$-invariant if this entire group fixes it.

\begin{lemma}[Local integrality {\cite[Theorem~2.3]{Pa}}]\label{int}
Every matrix of the complementary group at $p$, including its
inverse, is integral at every place over $p$.
\end{lemma}

\begin{proof}
We give the reduction argument from \cite[\S2]{Pa}. Work over
a discrete valuation ring $\mathcal O$ at the chosen place in
a sufficiently large number field, with uniformizer $\pi$.
Let $L_x$ be the matrix of multiplication by $x$ in the fusion
ring extended to $\mathcal O$, acting on columns. The matrices
\[
 B_j(x)=(ST^j)L_x(ST^j)^{-1}\qquad(j\ge1)
\]
are integral, and for $k$ a power of $p$ they satisfy
\begin{equation}\label{rotation}
 B_k(x)_{ij}^{\,k}\equiv B_1(x^k)_{ij}\pmod{\pi}.
\end{equation}
For a simple $a$, write $N_{a,l}^{k}=[a\otimes l:k]$.
Using $N_{a,l}^{k}=N_{k,l^*}^{a}$, we obtain
\[
 B_r(a)_{ij}=\sum_{k,l} S_{ik}S_{j,l^*}
           (\theta_k/\theta_l)^r\,N_{k,l^*}^{a}
       =\nu_{r,1}^{(i,j^*)}(a).
\]
The last equality is \cite[Proposition~6.1]{NS}, with the second
summation index dualized. It is the trace of the rotation on
$\Hom(i\otimes j^*,a^{\otimes r})$, for the lift $(i,j^*)$ in
$\Z(\M)\simeq\M\boxtimes\M^{\mathrm{rev}}$. Its $r$-th power
is the scalar $\theta_j/\theta_i$, so the trace is integral.
For $r=k$ the $k$-th power of this operator
has trace $\nu_{k,k}^{(i,j^*)}(a)=\nu_{1,1}^{(i,j^*)}(a^{\otimes k})
=B_1(a^k)_{ij}$ by
\cite[Lemmas~2.5, 2.7 and Proposition~2.8(ii)]{NS}. Reduction of the
trace commutes with taking $k$-th powers in the residue field.
Linearity and Frobenius in the commutative residue ring give
\eqref{rotation} for arbitrary $x$.

Upper unipotents of the complementary group are integral.
For lower unipotents it suffices to treat
$A=ST^b S^{-1}$ with $b\equiv0$ on the $p$-part of $L$.
By Verlinde diagonalization $A$ is a multiplication matrix.
If it is not integral, take the least positive $h$ for which
$\pi^h A=L_x$ is integral. Its unit column puts $x$ in the
order. The eigenvalues are $\pi^h$ times roots of unity, so
Cayley--Hamilton makes $L_x$ nilpotent modulo $\pi$. Applying
a vanishing power to the unit gives nilpotence of $x$ modulo
$\pi$. Choose $k=p^j$ arbitrarily large and congruent
to $1$ on the prime-to-$p$ part of $L$. By \eqref{rotation},
$B_k(x)$ reduces to zero. Yet
\[
 B_k(x)=T^{-k}L_x T^k .
\]
Indeed on the $p$-factor the conjugated group element
$s t_0^b s^{-1}$ is trivial. On the complement the equality
follows from $s t_0=t_0^{-1}\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$
and commutation of lower unipotents. Scalar factors cancel.
The last matrix has a unit entry by minimality of $h$, a
contradiction. These unipotents generate the complementary group.
\end{proof}

\begin{corollary}\label{sparse}
The following consequences hold for the same lift.
\begin{enumerate}
\item If $p\nmid\ord(\lambda)$, $\theta_{Y,p}=1$, and
$\delta_Y$ is a unit at every place over $p$, then $e_Y$ is
$p$-invariant.
\item In a family of centers with $D=\sqrt{\FP\M}$ of bounded
valuation at all places above $2$, the matrices $W=S_2$ and
$W^{-1}$ have uniformly bounded row and column supports.
All their entries belong to one finite set.
\end{enumerate}
\end{corollary}

\begin{proof}
In the first assertion $S e_Y$ is integral at $p$ by the
character formula. So is $S_p e_Y=S_{p'}^{-1}S e_Y$ by
Lemma~\ref{int}. Away from $p$, $S_p$ itself is integral.
Every conjugate matrix is unitary by \eqref{gal} and the
corresponding Galois action on the representation. A nonzero
entry of this column has all conjugates of absolute value at
most one and is an algebraic integer. Taking its norm shows
that it has absolute value one. The column has a single nonzero
entry. Therefore $e_Y$ spans a common eigenline for the local
upper unipotent and its conjugate by $S_p^{-1}$. These generate
the local group. On this line the upper unipotent acts trivially
by the hypotheses on $\lambda$ and $\theta_Y$. Its conjugate
then acts trivially as well.

For the second assertion, $DS$ is integral by the character
formula. Thus $2^c W$ is integral for a fixed integer $c$ by
Lemma~\ref{int}, using $W=S_{2'}^{-1}S$ at two and integrality
of $W$ at the other primes. A nonzero entry of $W$ has mean
squared absolute value over its conjugates at least $2^{-2c}$
by the arithmetic-geometric mean inequality. Summing over any
row or column gives the bound $2^{2c}$ on its support.
For any $\sigma_a$ the matrix $\sigma_a(W)$ is $W H(b)^{-1}$
where $b$ equals $a$ on the $2$-part of $L$ and $1$ elsewhere.
This follows by applying the conjugation rule after \eqref{gal}
to the local Weyl element. Thus the degree
of each entry is at most twice the row support bound. Algebraic
integers of bounded degree with bounded conjugates form a finite
set, by bounding the coefficients of their minimal polynomials.
Apply this to $2^cW$ and use $W^{-1}=W^*$.
\end{proof}

We record a second consequence for later use. The notation
$R^\M(b)=ST^b S$ always uses the actual twists.
\begin{lemma}\label{replace}
Suppose $q$ is an odd prime with $q\nmid\ord(\lambda)$ and
no twist of $\M$ has order divisible by $2q$. If $b$ is prime
to $L$ and $b\equiv 2$ modulo the odd part of $L$, then
\[
 R^\M(2)_{00}-R^\M(b)_{00}
 \quad\text{is integral at every place above }q.
\]
Moreover, for $c$ inverse to $b$ modulo $L$,
\[
 R^\M(b)_{00}=\lambda^{-b-2c}\,
                  \sigma_c\bigl(1/\sqrt{\FP\M}\bigr).
\]
\end{lemma}
\begin{proof}
The span of the coordinates with $\theta_{Y,2}\ne1$ and its
orthogonal complement are preserved by the $q$-factor, which
commutes with $T_2$. The upper unipotent of that factor acts
trivially on the first space by the hypotheses on $\lambda$ and
the twists. Hence the entire $q$-factor acts trivially there.
The difference $T^2-T^b$ is supported on this subspace.
We may therefore replace both copies of $S$ in
$S(T^2-T^b)S$ by $S_{q'}$ and apply Lemma~\ref{int}.
For the second assertion use
\[
 s t_0^b s=t_0^{-c}\Diag(c,c^{-1})s t_0^{-c}
        \quad\text{in }\SL_2(\ZZ/L)
\]
and \eqref{gal}, taking the vacuum entry.
\end{proof}

\section{The extreme powers of the quadratic unit}\label{extreme}
Return to the putative sequence of Section~\ref{param}. We work
in $\M=\Z(\C)$, with forgetful functor $F:\M\to\C$. In particular
$\sqrt{\FP\M}=D$. For each simple $Y$ write
\[
 \FP(FY)=a_Y+b_Y d,\qquad
 a_Y=\sum_{b\in\Irr\B}[FY:b]\FP(b),\qquad
 b_Y=\sum_i[FY:X_i]w_i .
\]
Call $Y$ pure if $a_Y=0$. Equations~\eqref{reciprocal} give
\begin{equation}\label{delta}
 \delta_Y=\frac{a_Y+b_Y d}{D},\qquad
 \delta_Y+\delta'_Y=\frac{a_Y}{n}.
\end{equation}
Fix a single automorphism $\sigma$ of $\overline{\Q}$ inducing
the nontrivial automorphism on the common field $K$ of the
sequence. As in Section~\ref{local}, $\delta'$ is the row of a
simple $J$ with positive sign, since $\delta'_0=1/D'>0$.
Hence $\FP(J)=u$. The two rows are distinct because $D\ne D'$.
They are orthogonal real unit vectors, so \eqref{delta} gives
\begin{equation}\label{asquare}
 \sum_Y a_Y^2=2n^2 .
\end{equation}
This is the identity in the proof of
\cite[Proposition~3.1]{Rao} for two double cosets. In particular there are at most
$2n^2$ nonpure labels, regardless of the rank of $\M$.

All nonpure twists have bounded order. For $b\in\Irr\B$, take
$j$ to be the order of the twist matrix of $\Z(\B)$. The
ordinary indicator $\nu_j(b)$ in $\B$ equals $\FP(b)$ by
\cite[Corollary~5.6]{NS}. The rotation defining it is the same
in $\C$ because the positive spherical structure restricts to
that of $\B$. By the same center formula in $\C$ and
$\FP(FI(b))=D\FP(b)$ for the adjoint $I$ of $F$
\cite[Proposition~5.4]{ENO},
\[
 \FP(b)=\sum_Y \theta_Y^j\delta_Y[FY:b],
 \qquad \FP(b)=\sum_Y \delta_Y[FY:b].
\]
Positivity gives $\theta_Y^j=1$ on every summand. There are
only finitely many possibilities for $\B$ by \cite{ENO}.

\begin{lemma}\label{powers}
For a nonpure label $Y$,
\[
 t_Y:=\frac{\delta'_Y}{\delta_Y}=\eps^{j_Y},
       \qquad -t\le j_Y\le t .
\]
The labels with $j_Y=t$ form the set of simples of the fusion
subcategory $\E=F^{-1}(\B)$. Galois conjugation exchanges these
labels with those having $j_Y=-t$, with positive signs.
Every coordinate with $|j_Y|<t$ is $q$-invariant for all
sufficiently large terms of the sequence.
\end{lemma}

\begin{proof}
The ratio is a character value on $J$, hence integral, with
conjugate its inverse. For the signed permutation
$\Gamma=S^{-1}\sigma(S)$, write
$\Gamma e_Y=\eta_Y e_{\widehat\sigma Y}$. Then
$\delta'_Y=\eta_Y\delta_{\widehat\sigma Y}$. Since $\sigma^2$
acts trivially on $K$, we also have
$\delta_Y=\eta_Y\delta'_{\widehat\sigma Y}$. Adding yields
$a_Y=\eta_Y a_{\widehat\sigma Y}$. Thus $\eta_Y=1$ for
nonpure $Y$, and $t_Y$ is totally positive with
$t_{\widehat\sigma Y}=t_Y^{-1}$. Consequently $t_Y$ is a power
of $\eps$. Moreover
\[
 t_Y=u\,\frac{a_Y+b_Yd'}{a_Y+b_Yd}\le u,
\]
with equality precisely when $b_Y=0$. The inverse bound follows
by applying the same inequality to $\widehat\sigma Y$.

Finally, $\delta_Y^{-1}=n(1+\eps^{j_Y})/a_Y$.
By primitivity of $q$ and \eqref{asquare}, this is a unit at
every place above $q$ for $|j_Y|<t$. Since the nonpure twists
have bounded order, Corollary~\ref{sparse}(1) applies.
\end{proof}

The following limit argument is the step that permits intermediate
powers $j_Y$ to be unbounded. Even a pure label with
$\delta_Y$ bounded away from zero is allowed.

\begin{proposition}\label{separate}
Along the sequence of Section~\ref{param}, after passing to a
subsequence, no simple object of the centralizer $\E'$ in $\M$
has twist of order divisible by $2q$.
\end{proposition}
\begin{proof}
Pass to a subsequence on which we can index the nonpure labels
by a fixed finite set. For each index take $a_Y$ constant and
$j_Y$ constant or tending to one of $\pm\infty$. Also fix the
sets of indices with $j_Y=t$ and $j_Y=-t$, respectively.
In each category define $v$ by
\[
 v_Y=\begin{cases}
 -a_Y& j_Y\to+\infty,\\
  a_Y& j_Y\to-\infty,\\
  0&\text{otherwise},
 \end{cases}
\]
with zero entries on the pure labels.

Let $W=S_2$. Because $W^{-1}S=S_{2'}$ commutes with $T_2$
and $T_2 e_0=e_0$, we have $T_2W^{-1}\delta=W^{-1}\delta$.
We claim that eventually
\begin{equation}\label{extraction}
                 T_2W^{-1}v=W^{-1}v .
\end{equation}
Otherwise, for infinitely many terms choose a row violating
\eqref{extraction}. At that row the $2$-part of the twist is
nontrivial. By Lemma~\ref{field} and Corollary~\ref{sparse}(2),
after a further passage to a subsequence we obtain
\[
 \sum_{i=1}^s \beta_i\delta_{Y_i}=0,
 \qquad \sum_{i=1}^s \beta_i v_{Y_i}\ne 0
\]
with $s$ and all the coefficients $\beta_i$ fixed. For each
position $i$ we may arrange that $Y_i$ is always pure or always
one fixed nonpure index. In the
pure case $\delta'_{Y_i}=-\delta_{Y_i}$ by \eqref{delta}.
Then $\delta_{Y_i}^{-2}$ is a positive rational algebraic integer.
After one more extraction at these finitely many positions,
each pure entry is constant or tends to zero. For a nonpure term use
$\delta_Y=a_Y/(n(1+\eps^{j_Y}))$. The two limits in
\[
 n\left(\lim\delta_{Y_i}
       -\sigma^{-1}\bigl(\lim\delta'_{Y_i}\bigr)\right)=v_{Y_i}
\]
exist and are algebraic. The right side is constant along our
subsequence. For a constant entry the difference vanishes
exactly. For a diverging power the two limits are $0$ and
$a_{Y_i}/n$ in the order dictated by the sign of $j_{Y_i}$.

Taking the limit of the first equation above gives
$\sum_i\beta_i\lim\delta_{Y_i}=0$. Applying $\sigma$ to each
finite equation first and then passing to the limit gives
$\sum_i\sigma(\beta_i)\lim\delta'_{Y_i}=0$. Only now do we
apply $\sigma^{-1}$ to this algebraic identity. Subtraction
gives $\sum_i\beta_i v_{Y_i}=0$, a contradiction.
This proves \eqref{extraction}.

Since the complementary action commutes with $T_2$,
\eqref{extraction} also gives $T_2 S^{-1}v=S^{-1}v$.
The square of $S$ is duality and commutes with $T_2$, hence
\begin{equation}\label{support}
                       T_2 S v=S v .
\end{equation}
Set $e=\FP\E$ and $r_\E=\sum_{Y\in\Irr\E}\FP(Y)e_Y$.
Here $e$ replaces the scalar from Proposition~\ref{rigidparams}.
On the indices $j_Y=t$ we have $\FP(Y)=a_Y$. The positive
permutation on the nonpure labels exchanges these indices with
the indices $j_Y=-t$, preserving $a_Y$. Hence
$v-(\Gamma r_\E-r_\E)$ is supported on intermediate nonpure
indices. It is $q$-invariant by Lemma~\ref{powers}.
The same holds for its $S$-image by normality of the local
factor. A $q$-invariant vector vanishes at every $Z$ with
$\theta_{Z,q}\ne1$. At all such $Z$ we have
\begin{equation}\label{filter}
 (Sv)_Z=(\sigma-1)(S r_\E)_Z
       =e(\delta'_Z-\delta_Z)\,\mathbf 1_{\{Z\in\E'\}} .
\end{equation}
The first equality uses $S\Gamma=\sigma(S)$ and the integrality
of the entries of $r_\E$. For the second, evaluate the regular
idempotent $r_\E/e$ of $\E$ under the character
$Y\mapsto S_{ZY}/\delta_Z$. Its value is one precisely when
that character restricts to the dimension character on $\E$.
This is equivalent to $Z\in\E'$ by \cite[(30)--(31)]{DGNO}.
Dualizing a label in our $S$ convention leaves the criterion
unchanged. If the restricted character differs from the
dimension character, the idempotent evaluates to zero.
All $Z$ in \eqref{filter} are pure for large $q$, since
nonpure twists have bounded order. Thus $\delta'_Z=-\delta_Z$
and the right side is nonzero for $Z\in\E'$.
Equations~\eqref{support} and \eqref{filter} give the assertion.
\end{proof}

\section{A modular factor of the center}\label{factor}
We retain the notation $\E=F^{-1}(\B)$ and put
$\K=\E\cap\E'$. All dimensions of objects of $\E$ are integers
and $e$ is bounded by \eqref{asquare}.

\begin{lemma}\label{full}
On the subsequence of Proposition~\ref{separate}, for all
sufficiently large terms the forgetful functor $\E\to\B$ is
fully faithful, and $\K$ is Tannakian.
\end{lemma}

\begin{proof}
The object $FJ$ has irrational dimension $u=1+(m/\alpha)d$.
It contains an outside simple and generates $\C$ by the minimal
rank choice in Section~\ref{param}.
By Lemma~\ref{powers}, $S_{JY}=u\delta_Y$ on simple $Y\in\E$,
so $\E$ centralizes $J$. For any $Y\in\E$ and morphism
$g:\one\to FY$, naturality gives
$c_{J,FY}(\mathrm{id}_{FJ}\otimes g)=g\otimes\mathrm{id}_{FJ}$.
Applying the inverse $c_{Y,FJ}$ gives
\[
      c_{Y,FJ}(g\otimes\mathrm{id}_{FJ})
            =\mathrm{id}_{FJ}\otimes g ,
\]
with unit constraints understood. The analogous identity in
the second argument is preserved by tensor products (by the
half-braiding axiom), sums and summands. The row of $J$ is
real, so $J$ is self-dual. Thus every object of $\C$ satisfies
the identity and $g$ lifts to a morphism in the center.
Applying this to $Y^*\otimes Z$ proves fullness on every Hom
space. Faithfulness is automatic. Restricting half-braidings to
$\B$ gives a fully faithful braided functor $\E\to\Z(\B)$,
preserving the positive spherical structures and twists.

There must be a simple of $\E'$ with $\theta_{Y,q}\ne 1$.
Otherwise both $r_\E$ and $S r_\E$ are fixed by $T_q$, the
latter by the regular idempotent calculation. Thus $T_q$ and
$S^{-1}T_qS$ fix $r_\E$, so the full local group fixes it.
Consequently
$S r_\E=S_{q'} r_\E$ is integral at $q$ by Lemma~\ref{int}.
Its vacuum entry $e/D$ has negative valuation at every place
above $q$ by \eqref{modq}, since $1\le e\le2n^2<q$ eventually.

Take such a simple $Y$. Its twist has odd order by
Proposition~\ref{separate}. In the symmetric category $\K$ the
twists on simples are signs. If a simple $Z$ had twist $-1$,
each summand of $ZY$ would belong to $\E'$ and have twist
$-\theta_Y$, of order divisible by $2q$. Thus the twists on
$\K$ are trivial. By the structure theorem for symmetric fusion
categories with their positive spherical structure
\cite[Definition~2.47 and the discussion before Corollary~2.50]{DGNO},
$\K$ is Tannakian.
\end{proof}

The generating property above is essential. For example, take
$\C=\mathrm{Vec}_{C_2}\boxtimes\mathrm{Fib}$, with
$\mathrm{Fib}$ the Fibonacci category. Here $\B=\mathrm{Vec}_{C_2}$
and $\E=\Z(\mathrm{Vec}_{C_2})$ under the product presentation of
the center. The four simples of $\E$ forget in pairs to the two
simples of $\B$. In this example $FJ$ generates only the
Fibonacci factor.

Write $\K=\Rep(H)$, $h=|H|$, and let $A$ be the algebra of
functions on $H$ with the left translation action.
By Lemma~\ref{full} this algebra stays
connected upon forgetting to $\B$ or $\C$. Use subscripts $A$
for right modules. Given a module $P$ with action $\mu_P$ and
central half-braiding $c_{A,-}$, the left action in $\C$ or
$\B$ used to form the balanced tensor product is
$\mu_P c_{A,P}$, as in \cite[Definition~3.17]{DMNO}.
On $\E$ and $\E'$ the object $A$ is transparent, so
$c_{A,P}=c_{P,A}^{-1}$ there. In particular the two choices of
braiding in \cite[Remark~3.18]{DMNO} agree on these modules.
Put
\[
 \C_0=\C_A,\quad \B_0=\B_A,\quad \F=\E_A,\qquad
 D_0=D/h,\quad n_0=n/h,\quad f=\FP\F=e/h.
\]
Here and below the subscript on a category denotes this quotient,
independently of the label $0$ of its tensor unit.

\begin{proposition}\label{splitting}
There are compatible modular factorizations
\begin{equation}\label{factors}
 \Z(\C_0)\simeq\F\boxtimes\M_0,\qquad
 \Z(\B_0)\simeq\F\boxtimes\N,\qquad
 \M_0=(\E')_A .
\end{equation}
The twists of $\M_0$ have orders indivisible by $2q$.
The categories $\B_0,\F,\N$ are integral, with
\[
 \FP\B_0=n_0,\quad f\mid n_0,\qquad \FP\N=n_0^2/f .
\]
Under the two embeddings of $\F$ in \eqref{factors} the
half-braiding with an object of $\B_0$ is the same.
\end{proposition}

\begin{proof}
For $\D$ equal to $\C,\B,\E$ or $\E'$, the central copy of
$\Rep(H)$ remains fully faithful in $\D$. In the first two
cases this uses Lemma~\ref{full}. By
\cite[Theorem~4.18, Proposition~4.19 and Remark~4.21]{DGNO},
$\D_A$ is a fusion category and $\D\simeq(\D_A)^H$.
Both intrinsic and Frobenius--Perron dimensions of the
categories are divided by $h$ under this passage
\cite[Proposition~4.26]{DGNO}, so $\D_A$ is pseudo-unitary.
Write $U$ for forgetting the module action. For every module $P$,
\[
                    \FP(U(P))=h\FP(P).
\]
Indeed the free-module functor corresponds to forgetting
equivariance, and $U$ to its right adjoint. Forgetting again
after this adjoint gives the sum of the $H$-translates of $P$,
each of dimension $\FP(P)$.

It follows that $\B_0$ is integral, since its simple dimensions
are rational algebraic integers. The tensor embeddings
$\E\to\B\to\C$ induce fully faithful tensor functors
$\F\to\B_0\to\C_0$. Here a morphism between modules in a full
subcategory is $A$-linear there exactly when it is $A$-linear
in the ambient category, and the same balanced product is used.
Thus $\F$ is integral. Its index $n_0/f$ in $\B_0$ is a rational
algebraic integer by \cite[Proposition~8.15]{ENO}.

By the center equivalence for local modules
\cite[Theorem~3.20]{DMNO}, $\Z(\C_0)$ identifies with the
category of local $A$-modules in $\M$. Here locality means that
the module action is unchanged by double braiding with $A$.
The categories $\E$ and $\E'$ centralize $\K$, so their
$A$-modules are local. Their images centralize one another,
since the braiding is induced on balanced products
\cite[Proposition~4.22]{DGNO}. The category $\F$ is nondegenerate
by \cite[Corollary~4.31(i)]{DGNO}, since $\K$ is the entire
symmetric center of $\E$. The dimensions of $\F$ and $(\E')_A$
multiply to
\[
       (e/h)\bigl(D^2/(eh)\bigr)=D_0^2,
\]
by \cite[Theorem~3.10]{DGNO}. Thus $(\E')_A$ is the entire
centralizer of $\F$ and \cite[Theorem~3.13]{DGNO} gives the
first factorization.

To check the twists, use the braided equivalence
$\E'\simeq((\E')_A)^H$. Each braided autoequivalence in this
action preserves the unique positive spherical structure.
That structure therefore induces a positive spherical structure
on the equivariantization, necessarily the given one on $\E'$.
Forgetting equivariance preserves twists, and every simple
object of $(\E')_A$ occurs in a forgotten object by induction.
Consequently every simple twist of $\M_0$ occurs already in
$\E'$. Proposition~\ref{separate} applies.

The same center equivalence in $\B$ gives the second embedding
of $\F$. More explicitly, for $Z\in\F$ and $P\in\B_0$ let
$\pi_{Z,P}$ denote passage to the balanced product of the
underlying objects, suppressing forgetful functors. In either
center the half-braiding $\widetilde c$ satisfies
\[
     \widetilde c_{Z,P}\,\pi_{Z,P}=\pi_{P,Z}\,c_{Z,P}
\]
by the construction of \cite[(22)]{DMNO}. The right side is the
same in both constructions, and $\pi_{Z,P}$ is an epimorphism. This gives
the claimed compatibility. The positive structures agree on
$\B_0$ by uniqueness. Splitting off $\F$ gives $\N$ of the
asserted dimension. It is integral since its objects forget to
objects of $\B_0$.
\end{proof}

\section{Second indicators and parity}\label{parity}
We will compare a row of $ST^2S$ in the two centers of
\eqref{factors}. The contributions from $\B_0$ agree. The sum
over the remaining simples will vanish by reduction at all
places above $q$. This is where it matters that $q$ was selected
as a rational prime.

For a simple $P$ of $\C_0$ outside $\B_0$,
write $U(P)$ for its underlying object in $\C$ and put
\[
 k_P=\sum_i w_i[U(P):X_i].
\]
The parts of $U(P)$ in $\B$ and outside $\B$ are stable under
$A$ since $A$ belongs to $\B$. Therefore $U(P)$ is entirely
outside $\B$ and $\FP(P)=k_P d/h$. Subtracting the global
dimensions of $\B_0$ and $\C_0$ gives
\begin{equation}\label{weights}
 \sum_{P\notin\B_0} k_P^2=lh,\qquad h^2\mid\alpha k_P^2 .
\end{equation}
For the divisibility, the rational part of
$\FP(PP^*)=k_P^2(\alpha+md)/h^2$ in the basis $1,d$ is the
dimension of the part in $\B_0$, which is integral.

For a simple $Z$ in the center of a pseudo-unitary fusion
category $\D$, denote the generalized second indicator of $P$
by $\nu_2^Z(P)$. It is the trace of rotation on
$\Hom(FZ,P^{\otimes 2})$, where $F$ now denotes the corresponding
forgetful functor. The square of the rotation is
$\theta_Z^{-1}$ times the identity
\cite[Lemmas~2.5 and 2.7]{NS}. The ordinary indicator,
at $Z=\one$, is $0$ for a simple $P$ with $P\not\simeq P^*$
and $\pm1$ for $P\simeq P^*$, since the rotation space then
has dimension zero or one, respectively.
By \cite[Corollary~5.6]{NS} we have
\begin{equation}\label{sumind}
 \sum_{P\in\Irr\D}\FP(P)\nu_2^Z(P)
     =(\FP\D) R^{\Z(\D)}(2)_{0Z}.
\end{equation}
Indeed $\nu_2^Z(P)=\sum_Y S_{ZY}\theta_Y^2[FY:P]$ in the
normalized convention, and the weighted multiplicities sum
to $\FP(Y)$.

Take $Z\in\Irr\F$, identified with $(Z,\one)$ in both centers
of \eqref{factors}. Write $R^{\mathcal{L}}=R^{\mathcal{L}}(2)$
when the exponent is omitted. Applying \eqref{sumind} in
$\C_0$ and $\B_0$ gives
\begin{align}
 c_Z+d b_Z
    &=D_0 R^\F_{0Z} R^{\M_0}_{00},\label{sumC}\\
 c_Z&=n_0 R^\F_{0Z}R^\N_{00},\qquad
 b_Z=\frac1h\sum_{P\notin\B_0} k_P\nu_2^Z(P). \label{sumB}
\end{align}
Here $c_Z=\sum_{P\in\Irr\B_0}\FP(P)\nu_2^Z(P)$ is the same
in both equations. Indeed $\B_0$ is full, $FZ\in\B_0$, and
both the half-braidings and the positive spherical structures
agree there, so the two rotation operators coincide.

All entries $c_Z,b_Z$ range over finite sets. For $c_Z$ this
follows already from integrality and bounded dimension of
$\B_0$ and the bounded order of $\theta_Z$. For $b_Z$,
the numbers and weights of the terms are bounded by
\eqref{weights}. The rotation spaces have bounded dimension
since for $b$ simple in $\B_0$,
\[
 [PP:b]=[bP^*:P]\leq\FP(b)
\]
by rigidity and dimensions. Also $FZ\in\B_0$ has bounded
dimension, and all rotation eigenvalues square to
$\theta_Z^{-1}$. To see that the required modular data are
also drawn from a finite list, note that $\B_0$ is integral of
bounded dimension, so it has finitely many possibilities up to
tensor equivalence \cite[Theorem~2.28]{ENO}. Its positively
spherical center has only finitely many full fusion subcategories.
This applies to both $\F$ and $\N$, including their twists.

\begin{proposition}\label{eqboth}
Along a subsequence,
\[
 b_Z=0 \quad(Z\in\Irr\F),\qquad
      |R^\N_{00}|^2=1/\FP\N .
\]
\end{proposition}

It is important here to keep every place over the same rational
prime. Indeed, \eqref{modq} makes $m/2$ a root of $X^2+\alpha$
modulo $q$. Thus the fixed irrational number $\sqrt{-\alpha}$
itself reduces to $m/2$ at a suitable place over each such $q$.
The conjugate place gives the opposite root.

\begin{proof}
The multiplicative central charge of $\M_0$ is the reciprocal
of that of $\F$, since their product is a center. Thus in
Lemma~\ref{replace} we may take $\lambda$ of bounded order,
prime to $q$ for large terms. Choose $b$ prime to the level
of the lift for $\M_0$ and congruent to $2$ on its odd part.
By \eqref{factors} and Lemma~\ref{replace}, at every prime
over $q$ we have, with $c$ an inverse of $b$ modulo that level,
\begin{equation}\label{modularcongruence}
 D_0 R^{\M_0}_{00}
   \equiv D_0\lambda^{-b-2c}\sigma_c(\sqrt f/D_0)
   \equiv \kappa\sqrt f ,
\end{equation}
where $\kappa$ is a root of unity of bounded order. Indeed, the
error in replacing the exponent by $b$ is integral at $q$ and
$D_0=D/h$ has positive valuation at every place above $q$
by \eqref{modq}, as $h\mid n$.
For the second reduction, fix one extension of $\sigma_c$ to
$\overline{\Q}$ for the term of the sequence under consideration.
It sends $\sqrt f$ to $\pm\sqrt f$ and $D_0$ to $D_0$ or $D_0'$.
Thus $D_0/\sigma_c(D_0)$ is $1$ or $u$, reducing to $1$ or $-1$
at \emph{every} place above $q$. The same signs, and hence the same
root of unity $\kappa$, work at all those places.

Pass to a subsequence with fixed $n_0,h$, a fixed labeling of
$\F$, and fixed $c_Z,b_Z,\kappa,\sqrt f,R^\F_{0Z}$.
By
\eqref{sumC}, \eqref{modq} and \eqref{modularcongruence},
\[
 c_Z+(m/2)b_Z\equiv \kappa\sqrt f R^\F_{0Z}
                   \pmod{\mathfrak q}\qquad(\mathfrak q\mid q).
\]
If $b_Z\ne0$, the fixed algebraic number
$x=(\kappa\sqrt f R^\F_{0Z}-c_Z)/b_Z$ reduces to $m/2$ at all
places above infinitely many $q$, after discarding primes at
which our fixed constants have denominators or $b_Z$ fails to
be a unit. Indeed, take a fixed normal field containing the
constants and then, for each term, its compositum with the
field used for that term. Every place of the fixed field has
an extension to the compositum.
Thus $x^2+\alpha$ vanishes modulo infinitely many primes by
\eqref{modq}, and so vanishes identically. In particular
$\overline x=-x$. For any such place $\mathfrak q$, the
congruence at its complex conjugate gives
$\overline x\equiv m/2\pmod{\mathfrak q}$ as well. This
would force $m\equiv0\pmod q$, contradicting
$m^2\equiv-4\alpha\pmod q$ for large $q$.

Hence all $b_Z$ are zero. Applying the same finiteness of the
prime divisors of a fixed nonzero algebraic number now gives
$c_Z=\kappa\sqrt f R^\F_{0Z}$ exactly. Since the vacuum row of
$R^\F$ has norm one, summing the squared absolute values in
\eqref{sumB} yields $n_0^2|R^\N_{00}|^2=f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply \eqref{sumind} at the unit to the modular category $\N$
itself. Under $\Z(\N)\simeq\N\boxtimes\N^{\mathrm{rev}}$
the twists in the second factor are inverse to those in the
first and the vacuum rows of $S$ agree. Proposition~\ref{eqboth}
therefore yields
\[
 \sum_{Y\in\Irr\N}\FP(Y)\nu_2(Y)
       =(\FP\N)|R^\N_{00}|^2=1 .
\]
For integral $\N$ each self-dual simple contributes
$\FP(Y)\nu_2(Y)\equiv\FP(Y)^2\bmod 2$. A non-self-dual pair
contributes zero on the left and an even number to the sum of
squares. Thus $\FP\N=n_0(n_0/f)$ is odd.
Since $n_0/f$ is an integer, $n_0$ is odd.

For each outside simple, \eqref{weights} and $\alpha=n/l$
give $lh\mid n_0 k_P^2$. Put $a=v_2(lh)$. Then every
$k_P^2$ is divisible by $2^a$ and the sum of these squares
is $lh$. If $a$ were odd every summand would be divisible
by $2^{a+1}$. Thus $a$ is even, and the integers
$k_P/2^{a/2}$ have odd sum of squares. Duality preserves
$\FP(P)$, hence also $k_P$. Applying the parity argument to
these normalized weights gives
\[
    \sum_{P\notin\B_0}(k_P/2^{a/2})\,\nu_2(P)
                      \equiv 1\pmod 2 .
\]
By \eqref{sumB} this is $h b_{\one}/2^{a/2}$, which vanishes
by Proposition~\ref{eqboth}. This contradiction rules out the
sequence and proves the theorem.
\end{proof}

\section{Two double cosets over a nonintegral base}\label{double}
We now remove the integrality hypothesis on the base of the
double cosets. This requires controlling both the positive
dimension character and the intrinsic squared norms. In this
section the parameters are local to the new argument.

\begin{theorem}\label{doublethm}
For each real $B>0$ there are only finitely many complex fusion
categories $\C$ up to tensor equivalence admitting a fusion
subcategory $\B$ with $\FP\B\le B$ and exactly two
$\B$--$\B$ double cosets in $\C$.
\end{theorem}

A special case is covered by Palcoux
\cite[Theorem~51.1]{Pa6}. He considers a fixed fusion ring
$B$ whose Perron character identifies $B_{\Q}$ with the
field generated by its Perron dimension, and an extension
$B[X]/(X^2-PX-\one)$ with basis $b,bX$ for $b$ simple in $B$.
He gives a conductor bound in this setting. Here the outside
component need not be a regular copy of the base, and we
impose no field hypothesis on the base ring.

In particular the base may be any fixed fusion category. The
conclusion also holds at fixed rank when the bases range over
any rank-finite class. A least rank witnessing failure of
unrestricted rank-finiteness would therefore still witness
failure after excluding every category having such a proper
subcategory with two double cosets.

\subsection{Reduction to an unbounded sequence}
Each simple outside $\B$ occurs in some $b X c$ for any fixed
outside simple $X$, with $b,c$ simple in $\B$. Choose $X$ of
smallest outside dimension. The total multiplicity outside
$\B$ in $bXc$ is at most $\FP(b)\FP(c)$. Hence the rank is
bounded in terms of $B$. Up to subsequences the base belongs
to one tensor equivalence class, by rigidity and bounded
dimension. If the assertion fails, we can take
\[
 \begin{gathered}
 n=\FP\B,\quad e=\dim\B,\quad D=\FP\C,\quad E=\dim\C,\\
 u=D/n-1,\qquad v=E/e-1
 \end{gathered}
\]
with $n,e$ fixed and $u\to\infty$. Both $u$ and $v$ are
positive. We will work with this sequence until the end of
the section.

\subsection{Regular projections and relative induction}
We recall the rank-one dimension matrix for an indecomposable
module category with a module trace
\cite[Propositions~5.4--5.7]{Schaumann}. We use it for a
spherical fusion category $\mathcal L$ acting on a semisimple
category with a compatible trace, that is, a nondegenerate
cyclic trace compatible with partial traces over $\mathcal L$.
If $z_i$ are its nonzero real dimensions on the simples $M_i$,
then
\begin{equation}\label{moduleproj}
 Q_{ij}:=\sum_{a\in\Irr\mathcal L}
        \dim(a)[aM_j:M_i]
       =(\dim\mathcal L)\frac{z_i z_j}{\sum_k z_k^2}.
\end{equation}
We recall why the trace gives rank one. For a natural
endomorphism $b$ of the identity on the module category put
\[
    h_M=\sum_{X\in\Irr\mathcal L}\dim(X)
                \operatorname{ptr}_X(b_{X M}),
\]
where $\operatorname{ptr}$ takes the left partial trace.
Then $h_{aM}=\mathrm{id}_a\otimes h_M$ for $a\in\mathcal L$.
Here is the averaging calculation. For simple $a$, decompose
$Xa$ using pairs of inclusions $p:Y\to Xa$ and projections
$r:Xa\to Y$. Bend the $a$-strand by duality to obtain
$\widehat p:Ya^*\to X$ and $\widehat r:X\to Ya^*$.
For fixed $X,Y$, the composites $\widehat p\widehat r$
are the corresponding Kronecker deltas times
$\dim(Y)/\dim(X)$, by taking spherical traces. Thus for
fixed $Y$,
\[
       \sum_{X,p}\dim(X)\widehat r\widehat p
                         =\dim(Y)\,\mathrm{id}_{Ya^*}.
\]
In $\operatorname{ptr}_X(b_{XaM})$ insert the decomposition
$b_{XaM}=\sum_{Y,p}(p\otimes1)b_{YM}(r\otimes1)$.
Cyclicity in the traced factor moves $\widehat p$ past the
partial trace, giving the displayed sum on $Ya^*$. The two
duality maps on $a$ then cancel by the triangle identity,
leaving $\dim(Y)\mathrm{id}_a\otimes\operatorname{ptr}_Y(b_{YM})$
for this $Y$. This proves the averaging identity.

Indecomposability makes $h$ scalar. For $b$ the projection
onto the $M_i$-isotypic part, trace compatibility says that
this scalar times $z_j$ is $z_i Q_{ij}$. Thus $Q$ has rank
one. It is symmetric by rigidity and sends $z$ to
$(\dim\mathcal L)z$, which gives \eqref{moduleproj}. The
version for Frobenius--Perron dimensions follows directly
from the positive regular projection.

For the sphericalization $\widetilde\C$ use the full preimage
$\widetilde\B$ of the base. Its dimension is $2e$ and its
Frobenius--Perron dimension is $2n$. Its outside simples form
one double coset, since the negative lift of the unit exchanges
the two lifts of every simple. The spherical trace of
$\widetilde\C$ restricts to a module trace both for the left
action of $\widetilde\B$ and for the two-sided action of
$\widetilde\B\boxtimes\widetilde\B^{\mathrm{op}}$.
For the latter assertion one takes the left and right partial
traces successively, using sphericality.

\begin{lemma}\label{parameters}
After passage to a subsequence there are fixed positive
algebraic numbers $a_i,c_i$ such that the outside simples
$X_i$ of $\C$ satisfy
\begin{equation}\label{twoweights}
 \FP(X_i)^2=a_i u,\qquad |X_i|^2=c_i v .
\end{equation}
There is a fixed finite set of rational primes outside which
$u,v$ and their inverses are integral. Also $u$ has degree
at most two over a fixed number field, and whenever this
degree is two its relative conjugate is a fixed positive multiple of $u^{-1}$.
\end{lemma}

\begin{proof}
The multiplicities for the two base actions are bounded. For
example take the outside simple of smallest dimension as above.
Every other outside dimension is at most $B^2$ times this
one. The same bounds hold on passing to the two lifts. Thus
we may fix all the action matrices, the base dimensions and the
dualities. The finite choices of base dimensions follow from
the two signs of the intrinsic lengths and rigidity of the base.

Apply \eqref{moduleproj} to the two-sided action on the
outside. For the two dimension vectors the respective sums
of squares are $2nu$ and $2ev$. The diagonal entries now give
\eqref{twoweights}. Applying the formula to each indecomposable
left component shows also that the dimension of the
$\widetilde\B$-part of $YY^*$ is a fixed positive number for
each outside lift $Y$, for either choice of dimension function.
Indeed this dimension is exactly the diagonal entry of the
left action matrix $Q$, by rigidity.

The parameters are integral away from a fixed finite set by
\eqref{twoweights}. Enlarge that set so that the fixed
nonzero coefficients and the base parts just computed are
units away from it. At a remaining place where one parameter
has positive valuation, all the corresponding outside
dimensions vanish on reduction. The dimension equation for
$YY^*$ would then make its base part vanish as well. This
proves the assertion on inverses.

Finally fix $X=X_1$, put $x=\FP(X)$ and write
$\FP(X_i)=b_i x$ with fixed $b_i=\sqrt{a_i/a_1}$.
The product $XX^*$ gives $x^2=\beta+mx$ with $\beta$ the
fixed positive dimension of the base part and $m$ a nonnegative
integral combination of the $b_i$. Take a fixed normal field
containing $\beta,a_1,n,e$ and the $b_i$. If $u=x^2/a_1$
does not belong to it, then the conjugate of $x$ over it
is $-\beta/x$. This gives the last assertion.
\end{proof}

We will also use the following consequence of \eqref{moduleproj}.
For a dominant pivotal tensor functor between spherical fusion
categories $\mathcal L\to\mathcal T$ with right adjoint $I$,
\begin{equation}\label{adjindex}
   \dim I(\one)=\dim\mathcal L/\dim\mathcal T .
\end{equation}
Indeed, $\mathcal T$ is an indecomposable module category by
dominance and its trace is compatible by pivotality. Its
unit diagonal entry in \eqref{moduleproj} is $\dim I(\one)$
by adjunction. The positive regular projection gives the
analogous Frobenius--Perron identity.

Factor the forgetful functor through the relative center
as in \cite[proof of Theorem~4.10]{DMNO},
\[
 \Z(\widetilde\C)\longrightarrow
 \Z_{\widetilde\B}(\widetilde\C)
 \longrightarrow\widetilde\C .
\]
The first arrow restricts half-braidings to $\widetilde\B$,
and the second forgets them. These are dominant functors and
are pivotal for the inherited spherical structures. For the
first arrow let $A$ be the right adjoint applied to the unit.
For the second arrow the right adjoint on the unit is the
ordinary induction of the unit to $\Z(\widetilde\B)$, viewed
in the relative center. Indeed the base and outside parts
are preserved by a relative half-braiding, and the outside
part has no map to the unit. Its dimension is therefore
$\dim\widetilde\B$, and similarly for Frobenius--Perron
dimension. Applying \eqref{adjindex} twice gives
\begin{equation}\label{relA}
       \dim A=1+v,\qquad \FP A=1+u .
\end{equation}
In addition $A$ is a subobject of the ordinary induction of
the unit to $\Z(\widetilde\C)$.

\subsection{Controlling the two dimension fields}
For a spherical category $\mathcal L$ let $V$ range over the
irreducible modules of its complexified Grothendieck ring.
Write $f_V$ for the formal codegree, with the convention that
the functional extracting the coefficient of the unit is
$\sum_V\operatorname{Tr}_V/f_V$. The central element $FY$
for $Y$ in the center acts on $V$ by a scalar $\chi_V(FY)$.
Ostrik's induction theorem \cite[Theorems~2.5 and 2.13]{O3}
gives labels $A_V$ in the induction of the unit, with
\begin{equation}\label{indformula}
    [FA_V:\one]=\dim V,\qquad \theta_{A_V}=1,\qquad
    S_{A_V,Y}=\frac{\chi_V(FY)}{f_V}.
\end{equation}
Indeed $A_V$ is the label of the corresponding character
of the center, with the dual convention changed if needed.
The normalization is $S_{00}=1/\dim\mathcal L$.
These rows are permuted without signs by Galois, since the
character values and formal codegrees are conjugated together.
In particular the row of the Frobenius--Perron character $P$
is $\FP(Y)/\FP\mathcal L$.

\begin{lemma}\label{fixedfield}
All the parameters $u,v$ in the sequence belong to one
fixed number field, after passage to a subsequence.
\end{lemma}
\begin{proof}
Apply \eqref{indformula} to $\mathcal L=\widetilde\C$.
An automorphism $g$ of the algebraic numbers sends the
vacuum row to a label $J_g$. Evaluating at $A_P$ gives
$\FP(J_g)=D/gD$. If $gD=D$, then $J_g$ is invertible, and
as an induction label it forgets to the unit. Its spherical
dimension is one, whence $gE=E$. Thus $E\in\Q(D)$.
This is the simultaneous induction observation of
\cite[\S2]{Pa7}.

We recall the Fourier estimate in a form that works before
spherical descent, following \cite{Sch,Zh,PW}. On the
canonical representation of $\Z(\widetilde\C)$, let $\Pi$
project onto the invariants of the upper unipotents $U(b)$.
For a vector $z$ fixed by these unipotents and transforming
under $H(a)$ by a Dirichlet character $\chi$ of conductor $c$,
\begin{equation}\label{fourier}
              \|\Pi S z\|^2\le \|z\|^2/c.
\end{equation}
The matrices are unitary also here, by character orthogonality
for the commutative fusion ring and the real spherical
dimensions. For the proof, $\|\Pi S z\|^2$ is the average
of $\langle z,\rho(L(x))z\rangle$ over residues modulo the
level, with $L(x)$ the lower unipotent of parameter $x$.
Fix $j=\gcd(x,\text{level})$. For any unit $a\equiv1\bmod j$
choose $b$ with $1+bx=a$ modulo the level. The identity
\[
 U(b)L(x)=L(x/a)\Diag(a,a^{-1})U(b/a)
\]
shows that the sum on this gcd class is multiplied by $\chi(a)$
under the permutation $x\mapsto x/a$. Thus it vanishes unless
$c\mid j$, proving \eqref{fourier}.

The orbit of the vacuum under $H(a)$ spans a space of
dimension at most twice the original rank, by
\eqref{indformula}, and lies in the upper-unipotent invariants.
Let $R$ be a common bound for this dimension. Decompose $e_0$
orthogonally by the diagonal characters. For any $g$ fixing
all roots of unity of order at most $M$, only characters of
conductor greater than $M$ contribute to the difference
between $\sigma_g(S)e_0$ and $S e_0$, where $\sigma_g$ is the
action of $g$ on the entries. Since $e_{A_P}$ is also fixed by
upper unipotents, \eqref{gal} and \eqref{fourier} give
\[
    \left|\frac1{2gD}-\frac1{2D}\right|
               \le 2\sqrt{R/M}.
\]
Choose $M$ so the right side is less than $1/(4n)$. Enlarge
the fixed field of Lemma~\ref{parameters} by these roots.
If $u$ is outside the enlarged field, an automorphism over
it sends $u$ to a fixed multiple of $1/u$, and $gD\to n$.
This contradicts the estimate. Thus $D$, and hence $E$, are
in the enlarged field for all sufficiently large terms.
\end{proof}

\begin{lemma}\label{sunit}
After taking a subsequence, $u$ is quadratic over $\Q$ with
nontrivial conjugate $1/u$, and $v=u$ or $v=1/u$.
\end{lemma}
\begin{proof}
Work in one fixed normal number field containing the data
of Lemmas~\ref{parameters} and \ref{fixedfield}. Use a fixed
finite Galois-stable set of places containing the archimedean
ones and all primes needed for the parameters, $n$ and $e$
to be units outside that set. We use the following form of
the $S$-unit theorem \cite[Theorem~1.1]{ESS}. If $x,y$ and
$z=(1+y)/(1+x)$ are totally positive $S$-units and $x$ takes
pairwise distinct values, then, with finitely many exceptions,
$y=x$ or $y=1/x$. Indeed the relation $1+y=z+zx$ has only
finitely many nondegenerate solutions up to common scaling.
A vanishing proper subsum pairs the two sides, giving precisely
the alternatives.

By the $d$-number property of $D,E$
\cite[Corollaries~1.3 and 1.4]{Ocode}, the ratios
$(1+g u)/(1+u)$ and $(1+g v)/(1+v)$ are $S$-units for every
automorphism $g$. Total positivity follows from the squared
norms and \eqref{twoweights}, or directly by writing the
numerators of $u,v$ as sums over the outside simples.
For $v$ these summands are the squared dimensions of the
lifts. All their conjugates are positive.
Both parameters have bounded denominators, as do their
inverses: multiply by $n$ or $e$ for the parameters. For
the inverses use the fixed nonzero base part of $YY^*$ in
Lemma~\ref{parameters}. More explicitly, all outside dimensions
are algebraic integers. If a parameter has positive valuation,
the smallest valuation of the corresponding outside dimensions
is at least half that valuation minus a fixed constant by
\eqref{twoweights}. The dimension equation for $YY^*$ bounds
this minimum above by the valuation of its fixed base part.

We may take $u$ and $v$ pairwise distinct along the sequence.
For $v$ this follows since $E/D$ is integral and the absolute
norm of $D$ tends to infinity. In fact every conjugate of $D$
is at least one, being a sum of squares of real character
values including the unit. Apply the preceding unit argument
with $y=g x$ for each $g$ and $x=u,v$. Each parameter has
at most two conjugates and they are reciprocal if distinct.
The rational case occurs only finitely often by the bounds on
denominators of both the parameter and its inverse.

Finally every conjugate of $E$ is at most $D$ by the Perron
bound on dimensions in the sphericalization. Hence both $v$
and $1/v$ are $O(D)$, and
\[
 \frac{(1+v)(1+1/v)}{(1+u)(1+1/u)}=O(1).
\]
Taking norms in the fixed field shows that the algebraic
integer $E/D$ has bounded absolute norm. After enlarging the
finite set of places, $(1+v)/(1+u)=(n/e)(E/D)$ is an
$S$-unit. Applying the argument once more gives the claim.
\end{proof}

\subsection{Descent to the two rational classes}

\begin{lemma}\label{positivepiece}
After transport of scalars, $\C$ has a pseudo-unitary fusion
subcategory containing at least one outside simple.
\end{lemma}
\begin{proof}
The relative induction object $A$ of \eqref{relA} satisfies
$g(\dim A)=\FP A$ for an automorphism $g$ by
Lemma~\ref{sunit}. Use the spherical structure on the transported
sphericalization. On every constituent of the underlying object
of $A$ the transported dimension must equal the positive
Frobenius--Perron dimension, by the triangle inequality. This
equality is preserved by tensor products, duals and summands.

The underlying object must contain an outside lift. Indeed it
is a summand of the underlying induction of the unit, whose
class is $\sum_Y YY^*$ over the simples of $\widetilde\C$.
For $b$ in the lifted base, each multiplicity
$[YY^*:b]=[bY:Y]$ is bounded by $\FP(b)$. Bounded rank bounds
the total contribution from the base, whereas $\FP A\to\infty$.
After projecting the generating objects down to the transported
category, each simple in the subcategory they generate has a
lift on which the two dimensions agree. The intrinsic squared
norm downstairs is the square of this lifted dimension. This
proves pseudo-unitarity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{doublethm}]
Among pseudo-unitary subcategories containing an outside simple
choose one of smallest rank, denoted $\mathcal L$. Write
$\mathcal U=\mathcal L\cap\B$ after transport. Any fusion
subcategory of a pseudo-unitary category is pseudo-unitary,
so any outside simple in $\mathcal L$ generates $\mathcal L$.
Use the positive spherical structure on $\mathcal L$.
By \eqref{twoweights}, after passing to a subsequence
\[
     d_0=\FP\mathcal L=n_1+c u,\qquad n_1=\FP\mathcal U ,
\]
where $c,n_1$ are fixed totally positive numbers. Indeed $c$
is a sum of the $a_i$ in \eqref{twoweights}.
All simples of $\mathcal L$ outside $\mathcal U$ have
unbounded dimensions, uniformly along the sequence.

Consider the regular idempotent
$p=R_{\mathcal U}/n_1$ of the base in the complexified fusion
ring of $\mathcal L$. Let $m_V$ be its rank on the irreducible
module $V$. Taking the unit coefficient gives
\begin{equation}\label{mass}
        \sum_V m_V/f_V=1/n_1,\qquad m_P=1,\qquad f_P=d_0.
\end{equation}
In $\Z(\mathcal L)$ set $W=\sum_V m_V A_V$ with
\eqref{indformula}. This object has dimension $d_0/n_1$.
For any simple $Y$ whose image is in $\mathcal U$, the action
of $FY$ on the image of $p$ in $V$ is multiplication by
$\FP(Y)$. Consequently
\[
    S_{W,Y}=\sum_V m_V S_{A_V,Y}=\FP(Y)/n_1 .
\]
Here the $S$-row is extended additively. By positivity $W$
centralizes $F^{-1}(\mathcal U)$. Its underlying object contains
an outside simple, by the same base multiplicity bound as in
Lemma~\ref{positivepiece}, since $m_V\le\dim V$.
Thus $FW$ generates $\mathcal L$. The half-braiding argument
of Lemma~\ref{full}, applied to $W\oplus W^*$, shows that
$F^{-1}(\mathcal U)\to\mathcal U$ is fully faithful.
In particular, a bounded-dimensional induction label $A_V$
must eventually be the unit: it forgets into $\mathcal U$
and its image contains the unit.

Let $g$ be any automorphism interchanging $u$ and $1/u$.
The formal codegree of the conjugate representation $gV$ is
$g f_V$. Conjugate \eqref{mass}, omit the Perron summand and
multiply by $d_0$ to get
\begin{equation}\label{boundedlabels}
 \sum_{V\ne P}m_V\FP(A_{gV})
    =d_0\left(\frac1{g n_1}-\frac1{g d_0}\right)
    =\frac{d_0\,g(c)}{u\,g(n_1)\,g(d_0)}=O(1).
\end{equation}
The bound is uniform in $g$ since $n_1,c$ are fixed and
$g(d_0)=g(n_1)+g(c)/u$. Every label on the left with
$m_V>0$ is therefore the unit. There is at least one such
$V\ne P$ by \eqref{mass}, and it must satisfy $gV=P$.
It is unique and one-dimensional. Since $m_V>0$, this
character restricts to the positive dimension character of
$\mathcal U$. As $V=g^{-1}P$, the automorphism $g$ fixes
every simple dimension of $\mathcal U$. This holds for the
whole nontrivial coset of the index-two subgroup fixing $u$.
That coset generates the Galois group. Thus $\mathcal U$ is
integral.

Left multiplication by $p$ has rank
$\sum_V m_V\dim V=2$. Hence the outside is a single left
$\mathcal U$-component. Its simple dimensions are rationally
proportional by the regular projection for the integral base.
Theorem~\ref{main} now bounds $d_0$ in bounded rank, contradicting
$d_0=n_1+c u\to\infty$. This proves Theorem~\ref{doublethm}.
\end{proof}

\section{The norm of the index minus one}\label{normsection}

There is an obstruction that applies to an arbitrary number of
double cosets. For a proper fusion subcategory $\B\subset\C$
put
\[
 n=\FP\B,\qquad D=\FP\C,\qquad d=D/n,\qquad u=d-1 .
\]
Write $N(u)=|N_{\Q(u)/\Q}(u)|$, taking each distinct conjugate
once. The index $d$ is an algebraic integer by
\cite[Proposition~8.15]{ENO}. Every conjugate of $u$ is positive,
by expressing the numerator of $u$ as the sum of the squares of
the dimensions outside $\B$. Dimension characters on a fusion
ring are real at every embedding, since they take the same
value on a simple and its dual.

\begin{theorem}\label{normbound}
Fix an integer $r$ and a real number $B>0$. There is a constant
$c(r,B)>0$ such that, whenever $\operatorname{rank}\C\le r$
and $n\le B$,
\[
               N(d-1)\ \ge\ c(r,B)\sqrt{D}.
\]
If $s=[\Q(d):\Q]\ge 3$, then for every $\eta>0$ one also has
\[
 N(d-1)\ \ge\ c(r,B,\eta)\, D^{1-1/s-\eta}
\]
with a positive constant. In particular a bound on the norm of
the index minus one gives finiteness up to tensor equivalence.
\end{theorem}

The subtraction is important. Schopieray
\cite[Theorem~3.1]{Norm} proved finiteness at fixed norm of the
intrinsic global dimension. Even in the pseudo-unitary case
with trivial base, a bound on $N(D-1)$ allows $N(D)$ to grow
in the quadratic family of Section~\ref{intro} with $n=1$.
We need the two-coset result precisely at a possible unit
exception.

\subsection{The unit case and a small conjugate}

\begin{lemma}\label{massunit}
If $d-1$ is a unit, the outside simples form a single left
$\B$-component.
\end{lemma}

\begin{proof}
For a left component $L$ put
\[
 q_L=\frac{\sum_{X\in L}\FP(X)^2}{n}.
\]
This is a totally positive algebraic integer by
\cite[Theorem~3.5]{BP}. We include the argument for this case.
Fix $X\in L$ and let $A$ be the $\B$-part of $XX^*$. It is
the internal endomorphism algebra of $X$ over $\B$, acting on
$X$ by evaluation. The diagonal entry of the positive regular
projection on $L$ gives $\FP A=\FP(X)^2/q_L$.

The algebra $A$ is connected and separable. Indeed the free
right modules $b\otimes A$ in $\B$ identify fully faithfully
with $bX$ under tensoring over $A$ with $X$, since
\[
 \Hom_{\B}(b,cA)\simeq\Hom_{\C}(bX,cX)
\]
compatibly with composition. Splitting idempotents gives the
semisimple category of the component $L$. Every module has a
presentation by free modules, and every morphism between free
modules splits into an isomorphism and a zero map in this
idempotent completion. Thus all right modules are semisimple.
Apply \cite[Proposition~2.7]{DMNO}. The bimodule splitting of
multiplication still exists in $\C$.

On right $A$-modules in $\C$, tensor on the right over $A$
with the bimodule $XX^*$, using the two outer actions. This
endofunctor commutes with the left $\C$-action. The module
category is indecomposable because $A$ is simple as a right
module and all modules are summands of free ones. Hence the
functional giving the underlying Frobenius--Perron dimension
is scaled by the endofunctor, by uniqueness of the common
Perron line \cite[Proposition~8.7]{ENO}. Evaluation on $A$
gives the multiplier $\FP(X)^2/\FP A=q_L$. It is an eigenvalue
of an integral matrix. Positivity at every embedding follows
from the displayed sum of squares.

Now $1=\sum_{L\ne\B}q_L/u$. If $u$ is a unit, each summand
is a totally positive algebraic integer. Its mean over all
embeddings of a common field is at least one by the
arithmetic-geometric mean inequality. There is exactly one
summand.
\end{proof}

\begin{lemma}\label{smallbranch}
In any sequence under the rank and base bounds of
Theorem~\ref{normbound} such that some conjugate of $d$ tends
to one, all simple Frobenius--Perron dimensions belong to a
fixed number field after passage to a subsequence.
\end{lemma}
\begin{proof}
Fix the base by passing to a subsequence. Choose $g$ term by
term with $gd\to1$. The estimate in the proof of
Lemma~\ref{fixedfield} uses only the rank bound. Applied to
two Galois translates of the vacuum it gives
\[
 \left|\frac1{2hgD}-\frac1{2gD}\right|
                    \le 2\sqrt{2r/M}
\]
for every $h$ fixing all roots of unity of order at most $M$.
Indeed the diagonal character components of the translated
vacuum have the same norms as the original ones. Require $h$
also to fix the normal closure of the simple dimension field
of the base. The two positive numbers $hg n$ and $g n$ agree
and belong to a fixed finite set. Thus for a fixed sufficiently
large $M$ we have $hg d<2$ for every such $h$ and all
sufficiently large terms.

Compare the dimension characters $g\FP$ and $hg\FP$.
On $\B$ they agree and their inner product there is $g n$.
The squared norms of their restrictions to the outside
positions are $g n(gd-1)$ and $g n(hgd-1)$. Their product of
norms is strictly less than $g n$. Consequently the two full
characters are not orthogonal and hence coincide. Indeed the
dimension vectors are common eigenvectors of left multiplication
by the simples, whose transposes are left multiplication by their
duals. Distinct real dimension characters give orthogonal
vectors by moving a distinguishing matrix across the inner
product. All the numbers
$g\FP(X)$ are therefore in the fixed normal field just
specified, and normality gives the same conclusion for $\FP(X)$.
\end{proof}

\subsection{Approximation of the index by a trace}

We give the short form of the Subspace Theorem argument that
will be used below. It is related to the approximation of
integers by units in \cite{CZapprox}. Absolute values in number
fields are normalized for the product formula. We use the
Subspace Theorem in the form stated in \cite[\S2]{CZgcd}.
For a number field $K$, a finite set $S$ including the
archimedean places and $m$ independent linear forms $L_{vi}$
over $K$ at each $v\in S$, the inequality
\[
 \prod_{v\in S}\prod_{i=1}^m |L_{vi}(\mathbf x)|_v
                 < H(\mathbf x)^{-\epsilon}
\]
places the nonzero $S$-integral vectors in finitely many
proper subspaces, for fixed $\epsilon>0$. Here
$H(\mathbf x)=\prod_v\max_i |x_i|_v$ is the projective height.
This sufficient condition follows by dividing by the local
maxima, since the maxima outside $S$ are at most one.

For sequences of $S$-units we will pass to subsequences on
which each ratio is constant or takes pairwise distinct values.
Terms having a constant ratio are grouped using one
representative. Such representatives satisfy no fixed
nontrivial linear relation infinitely often. Indeed on a
subsequence a minimal vanishing subsum would have all ratios
fixed by the unit equation theorem \cite[Theorem~1.1]{ESS}.
In particular a fixed linear combination of the representatives
with nonzero coefficients cannot be smaller in modulus at
one embedding than their maximum times $D^{-\epsilon}$
infinitely often, provided their heights are polynomial in
$D\to\infty$. To see this, replace the largest coordinate form
at that place by the linear combination. All other forms are
coordinates. Their product is bounded by a fixed negative
power of $D$, and the Subspace Theorem gives the excluded
relation. With one term the assertion is immediate.

\begin{lemma}\label{neartrace}
Let $K$ be a fixed normal field, $S$ Galois-stable, and let
$b\to\infty$ be positive rational integers. Suppose $v$
ranges over totally positive $S$-units of $K$ with heights
polynomial in $D\to\infty$, with $b$ also polynomial in $D$.
If $|b-v|<D^{-\epsilon}$ for some fixed $\epsilon>0$,
then, with finitely many exceptions,
\[
                  b=\operatorname{Tr}_{\Q(v)/\Q}(v).
\]
\end{lemma}

\begin{proof}
Otherwise take a sequence of exceptions. Group the distinct
conjugates as just described, choosing $v=v_1$ to represent
its group and $v_2,\ldots,v_j$ for the other groups.
We may fix the stabilizer of $v$ and the grouping in
$\mathrm{Gal}(K/\Q)$ on a subsequence. At each archimedean
place one conjugate has value $v$ in the corresponding
embedding. Replace the coordinate $b$ by its difference
from that conjugate, expressed as a fixed multiple of its
representative. The other forms are coordinates. At finite
places in $S$ keep all coordinate forms. The product is at
most $D^{-\epsilon}$ by the product formula on the units and
integrality of $b$. The Subspace Theorem and the independence
just proved give, on a subsequence,
\[
                   b=\sum_{i=1}^j c_i v_i
\]
with fixed coefficients. This expression is unique, so
Galois conjugation permutes the terms with their coefficients
included. In particular all the coefficients are nonzero,
since the group acts transitively on the groups of conjugates.

We must have $c_1=1$. Otherwise subtracting $v_1$ gives a
linear combination of the representatives smaller than a
fixed negative power of $D$, while $v_1\to\infty$. This
contradicts the preceding consequence of the Subspace Theorem.
Every automorphism preserving the group of $v_1$ now fixes
$v_1$ itself, by uniqueness of the expression. Hence all the
groups are singletons and all the coefficients are one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{normbound}]
Suppose one of the bounds fails along a sequence. By rigidity
we can assume $D\to\infty$, with $n$ fixed. Fix the degree
$s$ on a subsequence. It is at most $r$ because the
Frobenius--Perron character has at most $r$ conjugates.
Write $d_1,\ldots,d_s$ for the distinct conjugates of $d$
and $P=\prod d_i$. They all exceed one, and all are bounded
by a constant times $D$ by Perron domination and boundedness
of the base. Also $P\ge D/n$. For $s=1$ the claim is
immediate. For $s\ge2$ failure of the asserted bound implies
$N(d-1)=o(P)$, so we can suppose $d_1\to1$ with $d_1$ the
least conjugate. Lemma~\ref{smallbranch} puts all dimensions
in a fixed normal field $K$.

There is a positive rational integer $b$ with
$b\asymp P^{1/s}$ such that all $v_i=b/d_i$ are units outside
a fixed set of places. In fact the ideal of $D$ in $K$ is
Galois invariant by the $d$-number property. Above each
rational prime all its valuations normalized at that prime
are equal. Take their integer parts as the exponents of $b$.
Then $D/b$ has ideal supported at ramified primes with
bounded exponents. Its absolute norm in $K$ is bounded above
and below. Taking norms of $D=nd$ gives the claim, enlarging
the set of places to include the primes of the base and their
conjugates. All heights in use here are polynomial in $D$ by
the bounds on $d_i$ and $b$.

If $s=2$, we have
\[
                  N(u)-1=d_1d_2-d_1-d_2.
\]
A fixed positive integer times this rational integer is a
multiple of $b$, since $d_i/b$ have bounded denominators.
If it is nonzero, $N(u)\gg\sqrt D$. If $N(u)=1$, then $u$
is a unit. Lemma~\ref{massunit} and Theorem~\ref{doublethm}
exclude an unbounded family in this case.

Now suppose $s\ge3$. We can decrease $\eta$ to assume
$0<\eta<1/4$ and take
\[
             N(u)\le D^{1-1/s-\eta}.
\]
For each $i\ne1$ we have $d_i-1\ge D^{-\eta/(2s)}$ eventually.
Indeed if this fails on a subsequence then $d_i/d_1$ is an
$S$-unit distinct from, but within $D^{-\eta/(2s)}$ of, one.
This contradicts the two-term consequence of the Subspace
Theorem above. It follows by taking the product of
$1-1/d_i$ that
\[
   d_1-1\ll \frac{N(u)}{P}D^{\eta/2},
   \qquad
   0<b-v_1\ll P^{1/s-1}D^{1-1/s-\eta/2}\ll D^{-\eta/2}.
\]
Lemma~\ref{neartrace} gives $\sum_i 1/d_i=1$. Consequently
all $d_i$ with $i\ne1$ tend to infinity. Let $d_2$ be the
least of those remaining. Since $d_1-1\ge1/d_2$, we obtain
\[
             N(u)\gg\prod_{i=3}^s d_i\ge D/n ,
\]
where we used that the list after removing its two smallest
terms retains its maximum. This contradicts the assumed bound.
\end{proof}

\begin{corollary}\label{ratios}
Fix the rank bound and the base bound. If the pairwise ratios
of Frobenius--Perron dimensions of outside simples belong to a
fixed finite set,
then there are only finitely many categories up to tensor
equivalence, with no restriction on the number of double cosets.
\end{corollary}
\begin{proof}
In a putative unbounded sequence we may take
$\FP(X_i)^2=a_i u$ with $a_i$ fixed and positive, by the ratio
hypothesis. For a fixed outside $X_i$ the dimension $\beta$
of the base part of $X_iX_i^*$ is bounded and can be fixed,
since $[X_iX_i^*:b]\le\FP(b)$. At any finite place the
valuation of $\beta$ is at least the minimum of the valuations
of $\FP(X_i)^2$ and all the outside dimensions. Thus the
positive valuations of $u$ are bounded, and vanish outside
a fixed finite set of primes. The degree of $u$ is bounded,
so its absolute norm is bounded as well. Apply
Theorem~\ref{normbound}.
\end{proof}

\section{Dimension fields of minimal unbounded families}\label{dimfields}

Write $D=\FP\C$ and $K=\Q(D)$. The results in this section
impose no double coset hypothesis. In the companion to the
rank-six classification Palcoux \cite[Theorem~50.2]{Pa6}
proved rank-finiteness in arbitrary rank when the degree of
$D$ is an odd prime, when $K$ is a fixed field of odd degree,
and when $K$ is fixed of degree equal to the rank. His
Proposition~50.1 gives $D\le r^{2^r-1}$ for odd exponent
when Frobenius at two generates the Galois group.

\begin{theorem}\label{degreecase}
Fix a rank bound $r$ and a number field $L$. There are
only finitely many complex fusion categories, up to tensor
equivalence, of rank at most $r$ with $D\in L$ and $N(D)$
odd. In particular no hypothesis on the decomposition of
two in $L$ is needed.

More generally, if rank-finiteness fails with $D\in L$,
then it already fails in a single real quadratic subfield
of $L$, with $N(D)$ even and all proper fusion subcategories
of bounded Frobenius--Perron dimension.
\end{theorem}

Our main point is to force generation by Galois translates
of the vacuum, including in the absence of a pivotal
structure. This supplies a hypothesis of the interpolation
argument of Palcoux and Wang \cite[Proposition~94.2]{PW}.
We recall the arithmetic argument to specify the roles of
fixed and varying fields. In odd norm we will also obtain
a restriction on any family with varying fields.

Call a sequence \emph{minimal} here if the ranks are bounded,
$D\to\infty$, and there is a common upper bound for the
Frobenius--Perron dimensions of all proper fusion subcategories.
Starting with an unbounded family over a fixed field $L$,
we can choose a minimal sequence over $L$, preserving odd
norm when imposed. Indeed, for a fusion subcategory $\B$, its
Frobenius--Perron dimension $n$ lies in $K$. An automorphism
fixing $D$ takes each simple dimension to one of equal absolute
value, by Perron domination and equality of the sums of squares.
The dimensions are real at all embeddings, so their squares
lie in $K$. Also $D/n$ is integral, so odd norm passes to $\B$.
Rational dimension gives finiteness by
\cite[Proposition~8.38]{ENO}. Thus we may pass to unbounded
proper subcategories until the ranks can decrease no further.

\subsection{Centralizers over proper subcategories}\label{centralover}

We first give a reduction valid without any arithmetic
hypothesis. Let $F:\Z(\C)\to\C$ be the forgetful functor,
with right adjoint $I$. Following \cite{BP}, a conjugacy
class means a simple summand of $I(\one)$. Consider the
condition
\begin{equation}\label{generation}
 \langle FY\rangle=\C
   \quad\text{for every nonunit conjugacy class }Y .
\end{equation}
Here $\langle-\rangle$ means the fusion subcategory generated
by the indicated objects. We write $F(\mathcal A)$ for the
full fusion subcategory consisting of summands of images of
objects of $\mathcal A$.

\begin{proposition}\label{centralred}
Suppose $1<\operatorname{rank}\C\le r$ and let $m$ be the
maximum of $\FP\B$ over proper fusion subcategories $\B$.
Condition \eqref{generation} is equivalent to full faithfulness
of $F$ on $F^{-1}(\B)$ for every such $\B$. It holds if
\[
                         D>r m^2 .
\]
If it fails, there exist two proper fusion subcategories
$\mathcal B_1,\mathcal B_2$ and a positive integer $c$ bounded
in terms of $r$ alone such that, in the algebraic integers,
\begin{equation}\label{properfactors}
           D\ \mid\ c\,\FP(\mathcal B_1)\FP(\mathcal B_2).
\end{equation}
\end{proposition}

\begin{proof}
For $\mathcal H=F^{-1}(\B)$, rigidity reduces full faithfulness
to lifting morphisms $\one\to FY$ for simple $Y\in\mathcal H$.
By adjunction this is precisely the absence of nonunit
conjugacy classes in $\mathcal H$.

Suppose such a class belongs to $\mathcal H$. Write
$\mathcal H'$ for the centralizer in $\Z(\C)$. Then
$\mathcal B_1=F(\mathcal H)$ and
$\mathcal B_2=F(\mathcal H')$ are both proper. Indeed
$\mathcal B_1\subseteq\B$. If $\mathcal B_2=\C$, the
half-braiding calculation in Lemma~\ref{full} lifts every
$\one\to FY$ for $Y\in\mathcal H$: its compatibility with
all $FX$ for $X\in\mathcal H'$ follows from naturality
and trivial double braiding, and passes to summands.
This contradicts the failure of full faithfulness.

We recall the estimate of Rao \cite[Theorem~1.1]{Rao}
in the form $\FP\mathcal A\le r(\FP F(\mathcal A))^2$
for every fusion subcategory $\mathcal A\subseteq\Z(\C)$.
For a quick proof take the regular element $w$ of its image
of dimension $b$ and extend $I$ linearly. Then
\[
 \FP\mathcal A\le\|I(w)\|^2
 =\sum_{X\in\Irr\C}\langle w,XwX^*\rangle
 =\operatorname{Tr}(L_w R_w)\le r b^2 .
\]
The first inequality holds since each simple in $\mathcal A$
has coefficient equal to its dimension by adjunction. The
two equalities use central induction and rigidity. The
commuting operators $L_w/b,R_w/b$ of left and right
multiplication are idempotent. With $b_i=\FP(\mathcal B_i)$,
nondegeneracy and \cite[Corollary~3.9 and Theorem~3.14]{DGNO}
therefore give
\[
     D^2=\FP(\mathcal H)\FP(\mathcal H')
                         \le r^2 b_1^2 b_2^2 .
\]
This proves the stated sufficient condition.

To obtain divisibility, put
$\mathcal S=\mathcal H\cap\mathcal H'$ and
$\mathcal P=\mathcal H\vee\mathcal H'$.
The category $\mathcal S$ is symmetric, hence integral
by \cite[Corollary~2.46]{DGNO}. Its image is weakly integral.
In fact for any $\mathcal A\subseteq\Z(\C)$ the largest
subobject $A_{\mathcal A}$ of $I(\one)$ belonging to
$\mathcal A$ is a connected \'etale subalgebra and
\begin{equation}\label{centralimage}
 \FP\mathcal A=(\FP A_{\mathcal A})\FP F(\mathcal A).
\end{equation}
Apply \cite[Lemmas~3.5 and 3.11]{DMNO} to the restriction
of the central functor $F$. Its right adjoint at the unit
represents the same functor $\Hom(F(-),\one)$ on $\mathcal A$,
so the multiplication is the restriction of that of $I(\one)$.
For $\mathcal S$ the quotient in \eqref{centralimage} is a
rational algebraic integer. By \cite[Proposition~8.38]{ENO},
$\FP F(\mathcal S)$ is bounded in terms of $r$. Rao's bound
now shows that $c=\FP\mathcal S$ is a bounded integer.

Put $\ell=\FP F(\mathcal P)$ and $a=\FP A_{\mathcal P}$.
By \cite[Lemma~3.38]{DGNO} and \eqref{centralimage},
\[
                     c a\ell=D^2 .
\]
In $\Z(\C)_{A_{\mathcal P}}$ the right module $I(\one)$
has Frobenius--Perron dimension $D/a$, an algebraic integer.
This dimension formula follows by evaluating the underlying
dimension functional on the unit module, as in
Section~\ref{factor}. Thus $D\mid c\ell$.

Finally $\ell$ divides $b_1b_2$. Indeed the regular element
of each image $\mathcal B_i$ is central in the fusion ring
over $\mathbb R$, since it is proportional to the image of
the corresponding regular element upstairs. This
proportionality follows from the Perron line for a dominant
tensor functor \cite[Proposition~8.8]{ENO}. The product of
these two regular elements has the defining eigenvalue
property for every simple in either image, hence is a
multiple of the regular element of $F(\mathcal P)$. To see
uniqueness, multiply by the sum of all simples in both
images. Its fusion matrix on $F(\mathcal P)$ is irreducible
by generation and duality. Comparison at the unit makes the
multiple $\FP(\mathcal B_1\cap\mathcal B_2)$. Taking
dimensions proves \eqref{properfactors}.
\end{proof}

In particular the unrestricted rank-finiteness question is
equivalent to rank-finiteness under \eqref{generation}.
Indeed at the least rank admitting an unbounded sequence,
all proper subcategories have bounded dimension.
The divisibility in \eqref{properfactors} will allow us to
preserve estimates on prime factors even away from this
least rank.

\subsection{Generation by Galois translates}

For an automorphism $g$ let $U_g$ be the forgetful image
of the conjugacy class $g_*\one$ of \cite[Theorem~1.1]{BP}.
For an ordinary irreducible representation $V$ denote the
scalar of a central class by $\chi_V$. We have
\begin{equation}\label{Ug}
 \chi_V(U_g)=\frac{f_V}{g f_V},\qquad \FP(U_g)=\frac D{gD}.
\end{equation}
This is \cite[Proposition~7.2]{BP}. Alternatively use the
vacuum translate in the center of the sphericalization,
as in Lemma~\ref{fixedfield}, and forget both times.
Indeed \cite[Lemma~7.1]{BP} identifies the lift of a
conjugacy class by its negative sign sector. By symmetry
and \eqref{indformula} the vacuum translate acts on the
pullback of $V$ by $2f_V/g(2f_V)$, giving \eqref{Ug}.
The translate contains the unit once upon forgetting.
All $f_V$ belong to $K$, since $gD=D$ implies $U_g=\one$.
In particular $K$ is totally real abelian and $U_g$
depends only on the restriction to $K$. Its multiplication
matrix is real symmetric positive definite, since the scalars
in \eqref{Ug} are positive on every irreducible and the
regular representation respects adjoints. It is unimodular
since conjugation permutes the codegrees with their
representation dimensions. Thus the scalars are algebraic
units.

\begin{proposition}\label{gen}
Under \eqref{generation}, for every nonidentity
$g\in\mathrm{Gal}(K/\Q)$ the simple constituents of $U_g$
generate $\C$. For every proper fusion subcategory $\B$,
\[
       \Q(D/\FP\B)=K .
\]
\end{proposition}

\begin{proof}
The first assertion follows from \eqref{Ug}, since the
class has dimension greater than one.
For the final assertion, the base part of $U_g$ is
$U_g^{\B}$, the corresponding object for $\B$
\cite[Proposition~7.2]{BP}. Indeed for $b\in\Irr\B$ the
multiplicity in $U_g$ is
$\sum_V\operatorname{Tr}_V(b^*)/(g f_V)$ by \eqref{Ug}.
If $a_{VL}$ are the restriction multiplicities to irreducible
base modules $L$, comparison of the two expressions for the
unit functional gives $\sum_V a_{VL}/f_V=1/f_L^\B$.
Conjugating this rational-coefficient relation gives the
claimed multiplicities. In particular $g(D/n)=D/n$ implies
$\FP U_g=n/(g n)=\FP U_g^\B$, so $U_g$ lies in $\B$.
Generation now gives the field equality.
\end{proof}

\subsection{Interpolation and the smallest conductor}

\begin{proposition}\label{onlytwo}
Consider a sequence with bounded rank satisfying
\eqref{generation} and $D\to\infty$. For fixed $K$ one has
$[K:\Q]=2$. With pairwise distinct fields, after
passage to a subsequence all the fields contain a common
nontrivial proper subfield.
\end{proposition}

\begin{proof}
We apply the arguments of \cite[Proposition~94.2 and
Lemma~94.3]{PW}. For fixed $K$ write $G=\mathrm{Gal}(K/\Q)$,
and let $P$ be the ordinary positive dimension character.
For $V\ne P$ put $x_V=D/f_V$. By Proposition~\ref{gen},
left multiplication by $U_g$ for $g\ne1$ is irreducible.
Indeed the object is self-dual, and every simple occurs in
some power. Rigidity then connects any two vertices. The
Perron eigenvalue is simple. Formula \eqref{Ug} shows
that no nonidentity $g$ fixes $x_V$, so
\begin{equation}\label{fullx}
                    \Q(x_V)=K\quad(V\ne P).
\end{equation}

Let $\mathfrak a_V$ be the ideal in $\mathcal O_K$ generated
by $1-x_V/g x_V$ for $g\in G$. Then
\begin{equation}\label{interpolation}
                  \prod_{V\ne P}\mathfrak a_V\subseteq (D).
\end{equation}
To see this choose $g_V$ independently and take the unit
coefficient of the central element
\[
                  \prod_{V\ne P}
            (U_{g_V}-\chi_V(U_{g_V})\one).
\]
It is integral. Only $P$ contributes to the trace expression,
giving $1/D$ times the product of the eigenvalue differences.
Each difference is a unit times a chosen generator, up to sign.

If $[K:\Q]\ge3$, two of the units $x_V/g x_V$ must be
multiplicatively independent. Otherwise their subgroup is
trivial or infinite cyclic by total positivity. It is stable
under $G$, since a translate is a quotient of two generators.
Each $h$ in the kernel of the action fixes $x_V/h x_V$, so
raising this ratio to the order of $h$ gives one. Hence $h$
fixes $x_V$, in contradiction to \eqref{fullx} since the
kernel has index at most two.

For independent units $a,b$ of a fixed field the gcd estimate
of Corvaja and Zannier \cite[Proposition~2]{CZgcd} gives
\[
    \log N_K(1-a,1-b)\le\epsilon\max\{h(a),h(b)\}
                             +O_{K,\epsilon}(1)
\]
for every $\epsilon>0$, with $h$ the absolute logarithmic
height and $N_K$ the absolute ideal norm. Here finite
exceptions are absorbed in the constant. In our application
both heights are at most $2\log D$, because each unit is a
ratio of two eigenvalues of a single $U_g$, all of whose
conjugates are bounded by $D/(gD)\le D$. By
\eqref{interpolation},
\[
       \log D\le\log N_K(D)
          \le\sum_{V\ne P}\log N_K(\mathfrak a_V)
          \le 2r\epsilon\log D+O_{K,r,\epsilon}(1).
\]
This excludes fixed degree at least three in a fixed field.
Degree one was already excluded by weak integrality.

For varying fields write $G=\mathrm{Gal}(K/\Q)$ term by
term. Pass to a subsequence along which the least
conductor of a nontrivial character of $\mathrm{Gal}(K/\Q)$
stays bounded or tends to infinity. The first case gives a
common nontrivial subfield, proper after discarding at most
one term. In the second case let $M$ tend to infinity below
the least conductor. The subgroup fixing all roots of unity
of order at most $M$ contains the subgroup fixing the
cyclotomic field of level $\mathrm{lcm}(1,\ldots,M)$.
To control the latter level, take $M$ increasing sufficiently
slowly that this least common multiple is itself less than
the least conductor. Then restriction from this subgroup to
$\mathrm{Gal}(K/\Q)$ is surjective by the character criterion
for cyclotomic subfields.

The estimate in Lemma~\ref{fixedfield} at the induction label
of any ordinary $V$ now gives
\[
           |1/f_V-1/(g f_V)|\le4\sqrt{2r/M}
                                  \quad (g\in G).
\]
Indeed the pullback to the sphericalization has codegree
$2f_V$, and every induction label is fixed by the upper
unipotents. Keep the number and dimensions of the modules
constant and let all reciprocals converge on a subsequence.
Every positive limit forces bounded conjugates, hence a
finite set of algebraic integers $f_V$ of bounded degree.
Fix these terms. Their contributions to
$\sum_V(\dim V)/f_V=1$ already sum to one in the limit,
leaving no room for the positive summand $1/D$ which tends
to zero. This proves the second assertion.
\end{proof}

\subsection{Odd norms and the second indicator}

We give the special case of the dyadic transfer of
\cite[Theorems~5.11, 5.15 and Corollary~5.17]{Pa} that we need.
It allows us to work in the original category when applying
the indicator identity.

\begin{lemma}\label{odddescent}
If $N(D)$ is odd, $\C$ has a spherical structure for which
the twists of $\Z(\C)$ have odd order.
\end{lemma}

\begin{proof}
Take a sufficiently large splitting extension of the
$2$-adics with ring of integers $\mathcal O$. In the fusion
order of $\widetilde\C$ over $\mathcal O$, impose
$\varepsilon=1$ and $\varepsilon=-1$ to obtain the ordinary
and signed orders. Choosing one lift of each simple gives
bases in which these orders agree modulo $2\mathcal O$.
The original order maps injectively to their product with
image the pairs agreeing modulo $2\mathcal O$, as is seen
by taking sums and differences in each pair of lifts.

The ordinary Perron idempotent
$p=\sum_X\FP(X)X/D$ is integral at two. Lift its reduction
to a signed idempotent $p'$ by completeness. For example,
starting with any lift $x$ one can iterate $3x^2-2x^3$,
which squares the ideal of the idempotency error at each step.
Left multiplication by $p'$ has rank one, since an
idempotent's image is a direct summand and the rank agrees
with the rank modulo the maximal ideal. It therefore selects a
one-dimensional signed character of codegree $f'$. Let $z$
be the idempotent corresponding to $(p,p')$ in the original
order. For the unit functional $\tau$ upstairs we have
\[
          \tau(\varepsilon z)=\frac12(1/D-1/f').
\]

We check that this is zero. Let $2^a$ be the exact power
of two in the order of the twist of $\Z(\widetilde\C)$.
For any object $X$ upstairs, $\tau(\varepsilon X^{2^j})$
is the dimension of $\Hom(\varepsilon,X^{\otimes 2^j})$.
The rotation with insertion $J$ has $2^j$-th power $-1$,
and the traces of all its powers are in the cyclotomic field
of the twist order by \cite[Lemmas~2.5, 2.7 and
Proposition~5.7]{NS}. Its characteristic polynomial is
defined there by Newton's identities. All eigenvalues have
order $2^{j+1}$, so their orbits have size divisible by
$2^{\max(0,j+1-a)}$ since $a\ge1$. Hence this power divides
the dimension.

The same divisibility holds for $\tau(\varepsilon x^{2^j})$
for every $x$ in the integral order. Group words in the
expansion into cyclic orbits of length $2^i$. The scalar
coefficient and trace are constant on an orbit by centrality
of $\varepsilon$ and cyclicity. Each word is a $2^{j-i}$-th
power, so the object case supplies the remaining divisibility.
Apply this to $z$ and let $j\to\infty$. Thus $f'=D$.

Transport the resulting algebraic character to $\CC$ at the
given embedding of $D$ and pull it back upstairs, writing
$\psi$ for the pullback. Its codegree is $2D$. Consequently
$\sum_Y|\psi(Y)|^2=\sum_Y\FP(Y)^2$ over the simples upstairs.
Perron domination forces equality term by term. Hence
$u_Y=\psi(Y)/\FP(Y)$ has modulus one and the phases multiply
on every summand of a product. They satisfy
$u_{\varepsilon Y}=-u_Y$. Their squares grade $\C$ faithfully
by a finite cyclic group of order $m$. The homogeneous parts
have equal Frobenius--Perron dimension, by multiplying the
regular element component by component. Thus $D/m$ is integral
and $m$ is odd. The sign $u_Y^m$ selects a neutral subcategory
with exactly one lift of each simple. This gives a spherical
structure downstairs.

Now in $\Z(\C)$ the Perron induction column has entries
$\FP(Y)/D$, all nonzero and integral at two. The proof of
Corollary~\ref{sparse}(1) applies to this column, which has
twist one. Indeed the canonical representation has trivial
anomaly and is unitary at every embedding, and the proof of
Lemma~\ref{int} uses only the modular relations and rotations.
The column is therefore fixed by $T_2$, giving the odd order
assertion.
\end{proof}

\begin{lemma}\label{oddprop}
For $N(D)$ odd, let $s$ be inverse Frobenius at two on
$K$. If $K\ne\Q$ then $s\ne1$. Moreover
\[
                \sum_V(\dim V)\frac{f_V}{(s f_V)^2}\le r .
\]
\end{lemma}

\begin{proof}
We first recall the argument of \cite[Proposition~50.1]{Pa6}
for the displayed bound. Use Lemma~\ref{odddescent} and work
in the center of $\C$ itself
and let $s$ act by inverse squaring on the roots of unity of
its twist order. This field contains the induction entries,
hence $K$, and is unramified at two. For a simple $X$ the
ordinary indicator is an integer. With $J_s$ now denoting
the vacuum translate in this center, \cite[Corollary~5.6]{NS}
gives
\[
 \nu_2(X)
 =s\left(\sum_Y S_{0Y}\theta_Y^2[FY:X]\right)
 =\sum_Y S_{J_s,Y}\theta_Y[FY:X]
 =\nu^{J_s}_1(X)=[FJ_s:X].
\]
The last equality uses that insertion has twist one, so
rotation at length one is the identity. As $\nu_2(X)$ is
$0$ or $\pm1$, the squared norm of $FJ_s$ in the simple basis
is at most $r$. Evaluating the unit coefficient of its product
with its dual by \eqref{Ug} gives the stated inequality.

To prove nontriviality we apply the identity once more,
to a different category. If $sD=D$, then $J_s$ is invertible
and self-dual, the latter
because its $S$-row is real. An invertible of order two in a
braided fusion category gives a nontrivial character of order
two on the simples of a modular category by double braiding
and nondegeneracy. Here that is impossible since all twists
are odd. Hence $J_s=\one$, so $s$ fixes the spherical dimensions
of every simple of $\M=\Z(\C)$. In
$\Z(\M)\simeq\M\boxtimes\M^{\rm rev}$ the twists still have
odd order and the entire vacuum row is fixed by $s$.
Applying the same indicator identity to $\M$ now shows that
$\M$ has no self-dual simple except the unit. But all
translates $J_g$ in $\M$ are self-dual, and a nontrivial
automorphism of $K$ gives a nonunit translate by \eqref{Ug}.
Thus $K=\Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{degreecase}]
In a minimal sequence over $L$ there are only finitely
many choices of subfield $K$. Pass to a fixed $K$.
Proposition~\ref{onlytwo} leaves only degree two.

If infinitely many terms have odd norm, $s$ generates the
quadratic group on those terms by Lemma~\ref{oddprop}.
Pass to a subsequence on which the
reciprocal codegrees converge and the module dimensions are
fixed. If $s f_V$ is bounded, the estimate of that lemma
bounds $f_V$ as well. Thus every codegree with a positive
reciprocal limit has bounded conjugates and can be fixed.
Their contributions to the unit trace exhaust one, again
contradicting the presence of the term $1/D$ tending to zero.
\end{proof}

\begin{corollary}\label{splits}
In every sequence of bounded rank with $N(D)$ odd and
$D\to\infty$, some subsequence has a common nontrivial
proper subfield of the fields $\Q(D)$ in which two splits
completely.
\end{corollary}

\begin{proof}
Pass to pairwise distinct fields by Theorem~\ref{degreecase}.
For each term let $s$ be as in Lemma~\ref{oddprop}.
If nontrivial characters of $G$ trivial on $s$ have bounded
conductor along a subsequence, pass to a single such
Dirichlet character. Its field has the required properties.
Otherwise let $M$ tend to infinity slowly enough that no
such character has conductor dividing $\mathrm{lcm}(1,\ldots,M)$.
Let $H\le G$ be the restriction of the group fixing all
roots of unity of orders at most $M$. Then $H$ and $s$
generate $G$, since a character trivial on both would have
conductor dividing this least common multiple.

As in Proposition~\ref{onlytwo}, take limits of the reciprocal
codegrees. If $1/f_V$ has positive limit, the estimate there
bounds $h f_V$ uniformly for $h\in H$. Every conjugate is
of the form $s^{-j}h f_V$ with $0\le j<r$. The inequality
of Lemma~\ref{oddprop}, applied to each conjugate module,
gives $s^{-1}f\le r f^2$ for every codegree $f$. Thus all
conjugates of $f_V$ are bounded. The same unit trace
contradiction proves the claim.
\end{proof}

\subsection{Large prime divisors in a fixed field}

For an integer $a>0$ and a real $y\ge 1$, write
$a_{\le y}=\prod_{p\le y}p^{v_p(a)}$ and
$a_{>y}=a/a_{\le y}$. The following consequence has no
parity hypothesis.

\begin{theorem}\label{largeprimes}
Fix $r$, a number field $L$ and $0<\eta<1$. As $D\to\infty$
with $D\in L$ and rank at most $r$,
\[
           \log N(D)_{\le(\log D)^{1-\eta}}=o(\log D).
\]
Equivalently the primes above this threshold contribute
$\log N(D)-o(\log D)$ to $\log N(D)$.
\end{theorem}

\begin{proof}
First assume \eqref{generation}. There are only finitely many
subfields of $L$. Proposition~\ref{onlytwo} reduces us to
real quadratic $K$. Let $\sigma$ be the nonidentity
automorphism and let $u>1$ generate the totally positive
units of $K$. By \eqref{fullx} and \eqref{interpolation},
\[
        N(D)\ \mid\ \prod_{V\ne P}|N_{K/\Q}(1-u^{j_V})|,
        \qquad 1\le j_V\ll_L \log D .
\]
Indeed $x_V/\sigma x_V$ is a nontrivial totally positive
unit, whose exponent has the stated bound by the height
estimate in that proof. We may invert this unit without
changing the ideal. Palcoux and Wang \cite[\S95]{PW} use
such interpolation to bound the contributions at two and
three. We sum over growing sets of primes by grouping them
according to the order of the unit in the residue field.

Put $a_j=|N_{K/\Q}(1-u^j)|$ and let $\tau(j)$ count divisors.
We claim
\[
        \log (a_j)_{\le y}\ll_L (y+1)\tau(j)+\log(2j).
\]
The primes above two or the discriminant contribute
$O_L(\log(2j))$. Indeed at a fixed prime ideal choose the
order of $u$ modulo a power of that ideal of normalized
valuation greater than $1/(p-1)$, where $v(p)=1$. Exponents
indivisible by this order have bounded valuation of $1-u^j$.
At multiples of this order the binomial expansion adds the
$p$-adic valuation of the multiplier.

For an unramified odd prime $p$, the order $b$ of $u$
modulo a prime above $p$ divides $p-1$ in the split case
and $p+1$ in the inert case, since $u$ has norm one. When
this prime contributes we have $b\mid j$, and again the
binomial expansion gives
\[
               v(1-u^j)=v(1-u^b)+v_p(j/b).
\]
With residue degrees included, the second terms cost at
most $2\log j$ in total. The first terms contribute at most
\[
      \sum_{\substack{b\mid j\\b\le y+1}}\log a_b
                 \ll_L (y+1)\tau(j),
\]
which proves the claim. Now $\tau(j)\ll_\epsilon j^\epsilon$
for each $\epsilon>0$, by bounding $k+1$ by $p^{k\epsilon}$
for large primes and absorbing a constant at each smaller
prime. Choosing $\epsilon<\eta$ proves the estimate under
\eqref{generation}.

For the general case argue by induction on $r$, the case
of rank one being immediate. If \eqref{generation} fails,
use \eqref{properfactors} and put $b_i=\FP\mathcal B_i$.
Both $b_i$ belong to $K$ and satisfy $b_i\le D$. The norm
$N(D)$ divides $c^{[K:\Q]}\prod_i N(b_i)^{[K:\Q(b_i)]}$.
Pass to a subsequence on which $\log b_i/\log D$ has a
limit for each $i$. A zero limit contributes $o(\log D)$
even without restricting the primes, since $N(b_i)\le b_i^r$.
At a positive limit we have
$(\log D)^{1-\eta}\le(\log b_i)^{1-\eta/2}$ eventually.
The induction hypothesis applies with $\eta/2$. The bounded
factor $c^{[K:\Q]}$ completes the proof.
\end{proof}

\section{The decomposition field at two}\label{relative}

When $N(D)$ is odd, the second indicator allows us to
replace the field $K$ by a potentially much smaller field.
Write $H=\langle s\rangle$ for the subgroup generated by
inverse Frobenius at two and $F=K^H$. Thus $F$ is the largest
subfield of $K$ in which two splits completely. Indeed $K$
is unramified there by Lemma~\ref{odddescent}. In what follows,
$N(E)$ is the absolute norm of the intrinsic global dimension
$E$ from $\Q(E)$.

\begin{theorem}\label{relativecase}
Fix $r$ and suppose $N(D)$ is odd. There are finitely many
tensor equivalence classes of complex fusion categories of
rank at most $r$ under either of the following conditions.
\begin{enumerate}
\item $F$ is contained in a prescribed number field having
no real quadratic subfield in which two splits completely.
\item $[F:\Q]$ is an odd prime.
\end{enumerate}
More generally, if $F$ is contained in an arbitrary fixed
number field, then for $0<\eta<1$ and all sufficiently large
$D$ we have
\[
       N(E)_{>(\log D)^{1-\eta}}\ \ge\ D^{c_r}
\]
for a constant $c_r>0$. In particular $N(D)$ has a prime
divisor exceeding $(\log D)^{1-\eta}$.
\end{theorem}

The assertions about $F$ allow $K$ to vary and to have
composite degree. For example, in degree twice an odd
prime, an inverse Frobenius of order two suffices for
finiteness. The basic issue in projecting to $F$ is that
several codegrees may have the same relative norm up to a
rational factor. We keep their contributions together in the
unit trace. The second indicator then controls the entire
group of contributions at a single embedding.

\subsection{The size of the relative norm ratios}

For each irreducible $V$ write $n_V=\dim V$ and set
\[
   a_V=N_{K/F}(f_V),\qquad
   B=\max_{V,g\in G}\frac{a_V}{g a_V},
   \qquad G=\mathrm{Gal}(K/\Q).
\]
Here and below a maximum with these indices runs over all
ordinary irreducibles and all automorphisms. Thus $B$ bounds
ratios between arbitrary conjugates of the same $a_V$.

\begin{lemma}\label{ratioest}
Put $b=r2^r$ and $A=(1+rb+r)^r$. Then
\[
       f_V\ \le\ a_V\ \le\ (r f_V)^b,\qquad
       D\ \le\ (r^2 B)^A .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{oddprop}, $s^{-j}f_V\le(r f_V)^{2^j}$ for
$0\le j<|H|\le r$. Take the product, using that all
codegrees are at least one. In particular
$g f_V\le B(r f_V)^b$.

Starting with $Q=1$, remove orbits of codegrees from
$\sum n_V/f_V=1$, always taking the orbit of the smallest
remaining value $f$. Include all copies with that value
and its conjugates. At each step multiply $Q$ by the absolute
norm of $f$ from its own field. The positive remaining sum,
if nonempty, is rational with denominator dividing the
current $Q$, since the removed groups are Galois invariant.
Thus $f\le rQ$. It follows that at the next step
\[
            Q_{\rm new}\le Q B^r(r^2 Q)^{rb}.
\]
Starting with $1$, after $j$ steps we have
$Q\le(r^2B)^{(1+rb+r)^j}$, by induction. There are at most
$r$ steps and the final product includes $N(D)\ge D$.
\end{proof}

\subsection{Interpolation over the decomposition field}

Partition the irreducibles into classes $C$ by rational
proportionality of $a_V$. Put
\[
              w_C=\sum_{V\in C}\frac{n_V}{f_V}.
\]
The group $H$ preserves each class, so $w_C\in F$, and all
its conjugates belong to $(0,1]$. Let $\mathfrak d_C$ be the
denominator ideal $\{z\in\mathcal O_F:z w_C\in\mathcal O_F\}$.
For distinct classes $C,C'$ and representatives $V,V'$ set
\[
 \mathfrak b(C,C')=
 \left(1-\frac{a_V/g a_V}{a_{V'}/g a_{V'}}:g\in G\right)
                    \subseteq\mathcal O_F .
\]
These nonzero ideals are independent of the representatives.

\begin{lemma}\label{relativeinterp}
For each $C$ we have
\[
         \prod_{C'\ne C}\mathfrak b(C,C')
               \ \subseteq\ \mathfrak d_C .
\]
Some class satisfies
\[
         N_F(\mathfrak d_C)\ \ge\ r^{-2} B^{1/b},
\]
where $N_F$ denotes absolute ideal norm.
\end{lemma}

\begin{proof}
The central elements
\[
            L_g=\prod_{h\in H}U_{gh}U_h^{-1}
\]
belong to the integral fusion ring by unimodularity in
\eqref{Ug}. Their action on $V$ is by $a_V/g a_V$, a unit
of $F$. For each $C'\ne C$ subtract the eigenvalue on $C'$
from an independently chosen $L_g$. The unit coefficient
of the product is integral over $\ZZ$. In the unit trace
only $C$ survives, with contribution $w_C$ times the product
of eigenvalue differences. This proves the inclusion, as in
the proportionality argument of \cite[Theorem~50.2]{Pa6},
now applied to the relative norms.

Choose $C$ containing a maximizer of $a_V/g a_V$. Then
$a_W=B g a_W\ge B$ for every $W\in C$. By
Lemma~\ref{ratioest}, $w_C\le r^2 B^{-1/b}$. All other
conjugates are at most one. Taking norms of the integral
ideal $w_C\mathfrak d_C$ gives the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{relativecase}]
First let $F$ lie in a fixed number field. We can pass to a
single $F$ in any sequence with $D\to\infty$. Consider each
$\mathfrak b(C,C')$ in the lemma. With $z=a_V/a_{V'}$ its
generators have the form $1-z/gz$. All the units $z/gz$
have height $O_r(\log D)$, since each is a product of ratios
of conjugates of ordinary codegrees. More explicitly each
ratio $h f_V/(gh f_V)$ is a conjugate of an eigenvalue in
\eqref{Ug}, of height at most $\log D$.

If two of the units are multiplicatively independent, the
gcd bound used in Proposition~\ref{onlytwo} gives
\[
                 \log N_F(\mathfrak b(C,C'))=o(\log D).
\]
In every other case the argument following
\eqref{interpolation} shows that $\Q(z)$ is quadratic.
Indeed the nontrivial cyclic group generated by the units
is stable under the Galois group, and the kernel of its
action fixes $z$. This quadratic field is real and two
splits completely in it. Under the first hypothesis of the
theorem it is excluded. Thus the upper bound for the norm
of every denominator ideal is $D^{o(1)}$, contradicting the
two lemmas, which give a lower bound
$r^{-2-2/b}D^{1/(A b)}$ for one class.

For the second hypothesis, Corollary~\ref{splits} would give
a fixed nontrivial subfield contained in $F$ along a
subsequence. As $F$ has prime degree this fixes $F$ itself.
Its odd degree allows us to apply the first assertion.

For arbitrary fixed $F$, the quadratic cases contribute only
$o(\log D)$ to the logarithm of the part of the ideal norms
supported at primes at most $y=(\log D)^{1-\eta}$. Indeed
there are finitely many quadratic subfields. In each case
choose a nontrivial $z/gz$. It is a power with absolute
exponent $O_r(\log D)$ of the totally positive generator
of that quadratic field. Apply the estimate for $a_j$ in
Theorem~\ref{largeprimes}, taking account of the bounded
extension degree. Consequently the class of
Lemma~\ref{relativeinterp} satisfies
\[
             N_F(\mathfrak d_C)_{>y}\ge D^{1/(2A b)}
\]
for sufficiently large $D$.

Finally $E/f_V$ is an algebraic integer by induction in the
spherical structure of Lemma~\ref{odddescent}. Thus $Ew_C$
is integral, so $(E)\subseteq\mathfrak d_C\mathcal O_K$
by local valuations. Taking absolute norms and using
$[K:\Q(E)]\le r$ gives the claimed bound with
$c_r=1/(2rA b)$. The prime supports of $N(D)$ and $N(E)$
agree by \cite[Corollary~5.17]{Pa}. For completeness, if a
prime $p$ is absent from $N(D)$, the Perron column in
$\Z(\C)$ is integral over $p$ and has full support.
Corollary~\ref{sparse}(1) makes the column label $p$-invariant.
Its $S$-image has full support, so all twists are prime to
$p$. The local factor is trivial, and $S$ is integral at
$p$ by Lemma~\ref{int}. Its vacuum entry $1/E$ proves the
required implication. The reverse follows from integrality
of $E/D$.
\end{proof}

\subsection{A conductor condition without a parity hypothesis}

The conductor of an abelian number field is the least $m$
for which it is contained in $\Q(\zeta_m)$. We now allow
variation even in the field over which the indicator
estimate gives no information.

\begin{theorem}\label{escapethm}
Fix $r$, $\rho>0$ and a number field $L$ containing no real
quadratic subfield. For each category put $K=\Q(D)$.
Suppose every subfield of $K$ of conductor at most $D^\rho$
is contained in $L$. Then there are only finitely many such
categories of rank at most $r$, up to tensor equivalence.

For odd $N(D)$ it suffices to test subfields in which two
splits completely, and to exclude from $L$ only real
quadratic fields in which two splits completely.
\end{theorem}

For instance, one may keep an odd-degree subfield fixed
while all character conductors outside it grow at least
as a positive power of $D$. The case in which all nontrivial
character conductors tend to infinity already follows from
the Fourier argument of \cite[Lemma~94.3]{PW}. Here the
least nontrivial conductor can stay bounded.

The following statement identifies the field relevant to
the theorem. A multiquadratic field means a compositum of
quadratic fields.

\begin{proposition}\label{smallmodes}
Consider a sequence of bounded rank with $D\to\infty$.
Pass to a subsequence with the ordinary irreducibles indexed
by a fixed finite set, on which every
$\log f_V/\log D$ has a limit. Write $\mathcal J$ for the
indices with limit zero and put
\[
 T=\{g\in G:g\text{ preserves the multiset of codegrees
 of }\mathcal J\},\qquad M=K^T .
\]
Then, for all sufficiently large terms, $M\ne\Q$. Its
conductor is $D^{o(1)}$. When $N(D)$ is odd, two splits
completely in $M$.

If $M$ is constant, it is multiquadratic. In this case, for
each $0<\eta<1$ and some $\delta>0$ along the sequence,
\[
                   N(E)_{>(\log D)^{1-\eta}}\ge D^\delta .
\]
In particular $N(D)$ has a prime divisor above the threshold.
\end{proposition}

\begin{proof}
The limits exist after extraction since $1\le f_V\le D$.
For the upper bound, the regular trace element
$\sum_X XX^*$ acts on $V$ by $n_V f_V$, as follows from
the unit trace on the matrix blocks, and has Perron
eigenvalue $D$. The set $\mathcal J$ is nonempty by the
unit trace and excludes the Perron character. There is
$\gamma>0$ such that all other $f_V$ exceed $D^\gamma$.
Galois conjugation permutes the codegrees preserving module
dimensions. Thus if $T=G$, the omitted positive sum
$1-\sum_{V\in\mathcal J} n_V/f_V$ is rational. Its
denominator divides $\prod_{V\in\mathcal J} f_V=D^{o(1)}$,
whereas its size is at most $rD^{-\gamma}$, a contradiction.
For odd norm, $s^{-1} f\le r f^2$ shows that $s\in T$.

For a character $\psi$ of $G$ of conductor $c$, the
normalized Fourier coefficient of $g\mapsto1/(g f_V)$
has modulus at most $2/\sqrt c$. Indeed project $e_0$ in
the sphericalization to the corresponding diagonal character
space by averaging the translates with character weights.
The resulting vector has norm at most one. Apply
\eqref{fourier} and take the coordinate of the induction
label of the pullback of $V$, which gives half the required
coefficient by \eqref{indformula}. A character not factoring
through the diagonal action gives a zero coefficient.
For any $\epsilon>0$ let $H$ be the common kernel of the
characters of conductor at most $D^\epsilon$. By Fourier
inversion, for $h\in H$ we have
\[
                |1/f_V-1/(h f_V)|\le 4r D^{-\epsilon/2}.
\]
This implies $H\subseteq T$ eventually. All characters of
$G/T$ are therefore products of characters of conductor at
most $D^\epsilon$. Their conductors divide a common least
common multiple at most $D^{r\epsilon}$. Since $\epsilon$
is arbitrary, the conductor assertion follows.

Suppose now that $M$ is fixed. Use the definitions preceding
Lemma~\ref{relativeinterp} with $H=T$ and $F=M$, including
$a_V=N_{K/M}(f_V)$. The integral central elements $L_g$ and
the interpolation argument are available for every subgroup,
independently of parity. We need an estimate for a union
$\mathcal A$ of proportionality classes, with weight
$w=\sum_{C\in\mathcal A}w_C$. If $\mathfrak d(w)$ denotes
its denominator ideal in $M$, then
\begin{equation}\label{cutideal}
         \prod_{\substack{C\in\mathcal A\\ C'\notin\mathcal A}}
                 \mathfrak b(C,C')\ \subseteq\ \mathfrak d(w).
\end{equation}
To prove this, choose $g$ independently for each displayed
pair, with distinct eigenvalues on the two classes. Subtract
from $L_g$ its eigenvalue on $C'$ and divide by the
difference of the eigenvalues on $C,C'$. For each $C$ let
$R_C$ be the product of these expressions over the outside
classes. Then
\[
                1-\prod_{C\in\mathcal A}(1-R_C)
\]
acts by one on the union and by zero outside. Its unit
coefficient is $w$. Clearing denominators proves
\eqref{cutideal}, since the differences give the ideal
generators up to units. No pair within the union is needed.

Fix a nonidentity $u$ of $\mathrm{Gal}(M/\Q)$ and lift it to
$G$. For some $V\in\mathcal J$, $u f_V$ is outside the
small set. Thus $a_V=D^{o(1)}$ and $u a_V>D^\gamma$.
Take all classes with $a_W/a_V$ fixed by $u$. For every
$W$ in this union,
\[
                u a_W/a_W=u a_V/a_V>D^{\gamma/2}.
\]
In particular $u f_W$ is outside the small set, since
otherwise all its $T$-conjugates would be small. Hence
$0<u w\le rD^{-\gamma}$, while the other conjugates
are at most one. We obtain
$N_M(\mathfrak d(w))\ge D^\gamma/r$.

For any pair across this cut the quotient $z=a_W/a_{W'}$
is moved by $u$. As in Theorem~\ref{relativecase}, the
corresponding ideal has norm $D^{o(1)}$ unless $\Q(z)$ is
quadratic. There are at most $r^2$ pairs. It follows that
each nonidentity $u$ acts nontrivially on some quadratic
subfield of $M$. This proves the multiquadratic assertion.
Moreover the estimate for quadratic units in the same proof
shows that the part of $N_M(\mathfrak d(w))$ supported at
primes up to $(\log D)^{1-\eta}$ is $D^{o(1)}$.

Finally $E/f_V$ is integral even without spherical descent.
In \eqref{indformula} the pullback has codegree $2 f_V$ and
the sphericalization dimension $2E$, so the corresponding
central simple has dimension $E/f_V$. Thus $Ew$ is integral,
and the ideal norm argument of Theorem~\ref{relativecase}
applies with $M$ in place of $F$. For the last implication
use \cite[Corollary~5.17]{Pa}, which gives equality of prime
supports also without parity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{escapethm}]
An unbounded sequence would have $M\subseteq L$ eventually.
Passing to a fixed $M$ in Proposition~\ref{smallmodes} gives
a nontrivial multiquadratic subfield, contrary to the
respective hypothesis on $L$. A bound for $D$ gives
finiteness by rigidity.
\end{proof}

\section{The dimension plane and large formal codegrees}\label{plane}

For a quadratic Perron dimension it is useful to measure
the denominators of a projection, independently of the
dimension field. Palcoux and Wang \cite[Theorem~96.1]{PW}
treat simple commutative rings with spherical realizations.
They allow one extra unbounded rational codegree beyond
$D,D'$ if the remaining rows are bounded. We give a
quantitative version of their two-dimensional argument.
It allows nonsimple and noncommutative rings. We then
give a consequence in arbitrary dimension degree, including
a version without a pivotal structure.

Suppose $[\Q(D):\Q]=2$. Let $d=(d_i)_i$ be the vector of
simple Frobenius--Perron dimensions, with $d_0=1$,
and let $d'$ be its conjugate under an automorphism moving
$D$. If some simple dimensions lie outside $K$, the
two-dimensional space below need not be rational. We
therefore assume first that all $d_i\in K$. Write
\[
    P=\frac{d d^{\mathsf t}}D+\frac{d'(d')^{\mathsf t}}{D'},
    \qquad B=\min\{b\in\ZZ_{>0}: bP\text{ is integral}\}.
\]
The vectors are orthogonal, so $P$ is the rational
orthogonal projection onto their span.

\begin{proposition}\label{planeineq}
If all $d_i$ divide $D$ in the algebraic integers, then
either the dimension condition of Theorem~\ref{main}
holds or
\[
                         D\le 11 B^8.
\]
\end{proposition}

\begin{proof}
Let $s=P_{00}=1/D+1/D'$ and $U=D/D'>1$. Set
\[
    A=Bs,\quad a_i=B P_{0i},\quad Q_i=B P_{ii},
         \quad M_i=A Q_i-a_i^2 .
\]
These are integers with $1\le A,Q_i\le B$ and $M_i\ge0$.
By direct expansion,
\begin{equation}\label{planecoords}
     (A d_i-a_i)^2=U M_i,\qquad
     (A d_i-a_i)(A d_i'-a_i)=-M_i .
\end{equation}
The first formula uses $A d_i-a_i=B(d_i-d_i')/D'$,
and $M_i=B^2(d_i-d_i')^2/(D D')$.
Thus the nonrational positions are exactly those with
$M_i>0$. If all of these have $a_i=0$, they lie in the
kernel of the rational linear functional
$x\mapsto x/D+x'/D'$ on $K$. This kernel is a line,
as required in Theorem~\ref{main}.

Choose $i$ with $M_i>0$ and $a_i\ne0$, suppress the
index and write $x=d_i$. We have
\[
             a D=B(x+Ux'),\qquad Q=a(x+x')-Axx'.
\]
Since $x\mid D$ and $U$ is a unit, $x\mid Bx'$.
For every additive finite valuation $v$, conjugation gives
$|v(x)-v(x')|\le v(B)$. The formula for $Q$ gives
$\min(v(x),v(x'))\le v(Q)$. Hence $xx'\mid BQ^2$,
so $|xx'|\le BQ^2$. By \eqref{planecoords},
\[
 |a|\sqrt M\,(\sqrt U-1/\sqrt U)
   =|A^2xx'+AQ-2a^2|\le 2A^2 BQ^2.
\]
The positive integers $a^2$ and $M$ sum to $AQ$,
so $a^2 M\ge AQ/2$. Thus
\[
 D=\frac BA(1+U)
   \le 3B/A+8A^2B^3Q^3\le11B^8 .
\]
\end{proof}

\subsection{The signed dimension plane}

The preceding divisibility hypothesis concerns positive
dimensions. To obtain an unconditional result we first
work in the signed order of Lemma~\ref{odddescent}. Recall
that this is the fusion ring of the sphericalization modulo
$\varepsilon=-1$, with a basis consisting of one lift of
each simple, including the unit. We use the positive lifts.
The unit coefficient is the trace with this basis orthonormal
under $x,y\mapsto\tau(xy^*)$. Indeed in the sphericalization
the coefficient of $\varepsilon$ in a product of one positive
lift and the dual of another is zero by rigidity. The signed
order is a direct factor over $\CC$, so its formal codegrees
are defined by the same trace convention as before. On
passage to the sphericalization these codegrees double.

The real character $e$ given by spherical dimensions has
codegree $E$. The field generated by its values contains
$K$. Indeed $E=\sum_i e_i^2$, and for the induction label
$A_P$ of the pullback of the Perron character,
\begin{equation}\label{signedalpha}
                 e(F A_P)=E/D=:\alpha
\end{equation}
by \eqref{indformula}, with $F$ now forgetting to the
sphericalization. Here and below the class of $F A_P$ is
taken in the signed order. The element $\alpha$ is an
algebraic integer. The simultaneous evaluation in
\eqref{signedalpha} is used in
\cite[Propositions~5.19 and 5.20]{Pa} for descent. We use
the denominator of a single projection to bound two traces.

\begin{proposition}\label{signedplane}
Suppose $D$ is irrational and $e$ has exactly two conjugates.
Let $B_-$ be the least positive denominator of the orthogonal
projection onto their span. Then either some Galois conjugate
of $\C$ is pseudo-unitary or
\[
                              D\le4B_-^4 .
\]
\end{proposition}

\begin{proof}
The field of $e$ is $K$ and is quadratic. By transport of
scalars we may take $E\ge E'$. Transport permutes the two
vectors up to a common change of signs of the chosen basis
elements, preserving $B_-$. The Perron data depend only on
the fusion ring, so $D$ stays at its larger real value.

The sum of the two primitive idempotents acts in the regular
representation by the orthogonal projection
\[
            P_-=\frac{ee^{\mathsf t}}E
                         +\frac{e'(e')^{\mathsf t}}{E'} .
\]
Its unit column has coefficients $\operatorname{Tr}_{K/\Q}
(e_i/E)$. Apply the unit coefficient after multiplication
by the unit and by $F A_P$, respectively. Thus both
\[
        B_- t=B_-(1/E+1/E'),\qquad
        B_- s=B_-(1/D+1/D')
\]
are integers, the second by \eqref{signedalpha}.
In particular $E'\le2B_-$. If $\alpha$ is rational, it is
a positive integer at most one by Perron domination. Then
$E=D$, as required. Otherwise the algebraic integer
\[
             B_-(s-\alpha't)=B_-\frac{\alpha-\alpha'}{E}
\]
is nonzero. Taking its absolute norm gives
\[
        D\le DD'\le EE'
                 \le B_-^2(\alpha-\alpha')^2\le4B_-^4 .
\]
Here $D'\ge1$, $0<\alpha\le1$ and
$0<\alpha'=E'/D'\le2B_-$.
\end{proof}

\begin{theorem}\label{thirdheight}
Fix $r\ge3$. For every complex fusion category of rank at
most $r$ with $D$ sufficiently large in terms of $r$, at
least three distinct irreducible representations of its
signed order have formal codegrees $f$ satisfying
\[
                \max_g g f\ \ge\ (D/11)^{1/(8(r-2))}.
\]
If the category is pivotal, the conclusion holds for its
ordinary fusion ring. Different representations are counted
separately even if their codegrees agree.
\end{theorem}

\begin{proof}
Degree one for $D$ is excluded by \cite[Proposition~8.38]{ENO}.
If $e$ has at least three conjugates, they suffice.
Indeed $E\in K$ by the proof of Lemma~\ref{fixedfield},
$[K:\Q]\le r$, and $E/D$ is integral, so
$\max_g g E\ge D^{1/r}$.

Otherwise apply Proposition~\ref{signedplane}. In the
pseudo-unitary conjugate the positive lifts are closed under
tensor products by equality of dimensions. Thus $P_-$
becomes the ordinary projection $P$ up to signs.
Burciu, Palcoux and Shen \cite[Theorem~1.1]{BPS} give
$d_i\mid D$ in that conjugate, so Proposition~\ref{planeineq}
applies. The dimension condition of Theorem~\ref{main}
would give bounded $D$. In every remaining case
$D\le11B_-^8$.

Put $L=\prod_V f_V$, with $V$ running over the signed
irreducibles except the two conjugates of $e$. This is a
positive rational integer by Galois invariance. The primitive
central idempotent of $V$ has coefficients
$\operatorname{Tr}_V(X^*)/f_V$ in our basis by the trace
formula. All traces are algebraic integers by the regular
representation. The sum of these idempotents acts by
$1-P_-$, so $L P_-$ is integral. Thus
$B_-\le L\le(\max_{V,g}g f_V)^{r-2}$ for these $V$.
This proves the estimate.

For the pivotal assertion one can work directly with the
ordinary dimension vectors. If the Perron character has at
least three conjugates they suffice. Otherwise the simple
dimensions generate the quadratic field $K$. The pivotal
dimension character has codegree $E$ by the formula for
squared norms in \cite[\S2]{ENO}. If it differs from the two
Perron conjugates, $\max_g g E\ge\sqrt D$ suffices.
If it is one of them, transport gives a pseudo-unitary
conjugate, and the projection argument above applies in
the ordinary order.
\end{proof}

\subsection{Descent with unbounded rational codegrees}

For quadratic $K$ the preceding comparison admits another
form in which \emph{every} rational supplementary codegree
can be omitted from a denominator. The signed dimension
character may now have more than two conjugates.
By \cite[Proposition~5.19]{Pa} a pseudo-unitary conjugate
exists if all signed codegrees off the dimension orbit are
rational. The next result gives a quantitative alternative
when irrational ones occur.

\begin{theorem}\label{irrationalheight}
Suppose $[K:\Q]=2$ and $\operatorname{rank}\C\le r$.
Let $B$ be the product of the irrational signed codegrees
off the Galois orbit of $e$, one for each such irreducible,
with empty product one. Either some Galois conjugate of
$\C$ is pseudo-unitary or
\[
                 D\le (8r^3 B)^{6\cdot4^{r-2}} .
\]
In particular a bound on just these irrational codegrees
and their conjugates leaves only finitely many exceptions
to descent, even if the rational ones are unrestricted.
\end{theorem}

\begin{proof}
Use the sphericalization as above. All signed codegrees belong
to $K$, by \cite[Proposition~5.19]{Pa}. We recall the
calculation. Write $U$ for the forgotten image of the
translate of the vacuum by an extension of the nontrivial
automorphism $\sigma$ of $K$. Work in the signed quotient,
put $L=F A_P$, and use $\chi_V$ for central scalars there.
Symmetry in \eqref{indformula} gives
$\chi_V(U)= f_V/\sigma f_V$. The same calculation for a
Galois automorphism fixing $D$ gives the unit as the
forgotten image, by the argument of Lemma~\ref{fixedfield}.
This proves the field assertion. In particular $B$ is a
positive rational integer, since its factors form a union
of Galois orbits.

Let $2m$ be the number of conjugates of $e$. This is even
because its field contains $K$. As before take $E\ge E'$
by transport. If $\alpha=E/D$ is rational we are done.
Otherwise $c=\alpha'-\alpha$ is irrational, with $c'=-c$.
We have $|c|\le E'$ since $E',D'\ge1$ and $\alpha\le1$.

Consider the integral unit coefficient of $(1-U)L$,
as in the simultaneous induction calculation of
\cite[Proposition~5.19]{Pa}. It is
\[
           \sum_V n_V\chi_V(L)
                     \left(\frac1{f_V}-\frac1{\sigma f_V}\right).
\]
Every rational codegree disappears. The summands on the
dimension orbit give, by \eqref{signedalpha},
\[
                    W=mc(1/E'-1/E).
\]
All other terms have denominators cleared by $B$, since
the $\chi_V(L)$ are algebraic integers. Hence $BW\in\ZZ$.
Indeed $W$ is rational by conjugation.

We must still account for rational terms in the ordinary
reciprocal sum of the signed order. Start with $Q=B$.
After omitting all irrational supplementary terms and
removing any number of the rational supplementary terms,
multiply $Q$ by the product of the removed rational
codegrees, starting from $B$ each time. Then
\[
           R=m/E+m/E'+v,\qquad QR,QW\in\ZZ ,
\]
where $v$ is the remaining rational supplementary sum,
with multiplicities $n_V$. This follows from the unit trace
and Galois invariance of the omitted terms.

At every step we claim
\begin{equation}\label{residual}
                  2m/E+v\ge 1/(8m^2 Q^3).
\end{equation}
If $R\ge 2m/E'$ then $2m/E+v\ge R/2\ge 1/(2Q)$.
Otherwise $E'<2mQ$. The algebraic integer $Q(cR-W)$
is nonzero because $c$ is irrational and $R$ is positive
and rational. Its absolute norm gives
\[
  1\le Q^2 c^2 (2m/E+v)(2m/E'+v)
    \le 8 m^2 Q^3(2m/E+v),
\]
where $2m/E'+v\le 2R<4m/E'$. This proves the claim.

Take the least of $E$ and the remaining rational codegrees.
By \eqref{residual} it is at most $8r^3 Q^3$, since the
sum of the multiplicities, including $2m$, is at most $r$.
Stop if this least value is $E$. Otherwise remove the term
and replace $Q$ by at most $8r^3 Q^4$. After $j$ removals,
\[
           Q\le(8r^3)^{(4^j-1)/3} B^{4^j}.
\]
There are at most $r-2$ removals. Now $D\le EE'\le E^2$
gives the claimed bound.
\end{proof}

\section{Three large constituents in quadratic degree}\label{threespace}

The previous section forces a third representation with
a large conjugate of its codegree. When this is all that
occurs in the signed regular representation we can determine
the shape of the remaining problem. In particular there
must be a nontrivial integral subcategory. We count a
matrix block of degree $a$ with weight $a^2$, its dimension
in the regular algebra.

\begin{theorem}\label{threecase}
For every $r$ there exist $\delta>0$ and $C>0$ with the
following property. Suppose the rank is at most $r$ and $D>C$. If the signed blocks with
$\max_g g f_V\ge D^\delta$ have total weight at most three,
then $[K:\Q]=2$ and the category has a pseudo-unitary
conjugate. Its
integral-dimensional simples form a proper fusion
subcategory $\B\ne\mathrm{Vec}$. Its regular element is
central, and the left, right and double cosets of $\B$
coincide. There are exactly three of them. Moreover the
simple dimensions within each coset are rationally
proportional.
\end{theorem}

In particular simple categories in arbitrary degree require
at least four large constituents, counted with the indicated
weights. The three-dimensional argument below is based on
Palcoux and Wang \cite[Theorem~96.1]{PW}. In their setting
the ring is simple and commutative with a spherical
realization, and the remaining rows have bounded length.
We allow all the complementary blocks to vary at subpower
scale, use Theorem~\ref{irrationalheight} for descent, and
identify the subcategory in the case where the rational
part of the dimension vector is supported on integral
positions.

\subsection{The three-dimensional projection}

\begin{proof}[Proof of Theorem~\ref{threecase}]
If the assertion fails take a sequence with $D\to\infty$
and the threshold exponent tending to zero. By
Theorem~\ref{thirdheight}, exactly three signed blocks
have to be retained, all scalar. Each other codegree has
all conjugates at most $D^{o(1)}$. The orbit of the
spherical character $e$ has length divisible by $[K:\Q]$
and its codegrees have maximum conjugate at least $D^{1/r}$.
Thus $[K:\Q]\le3$. Degree one is excluded by weak
integrality and degree three by \cite[Theorem~50.2]{Pa6}.
Hence $[K:\Q]=2$ and this orbit accounts for two of the
three blocks. The last is a rational
character $z$, since its Galois orbit is a singleton. Its
codegree $k$ is at least a fixed positive power of $D$.
Theorem~\ref{irrationalheight} gives a pseudo-unitary
conjugate. We work in that conjugate, identifying the signed
and ordinary orders by the positive lifts. In particular
all $d_i\in K$, and $d_i\mid D$ by \cite[Theorem~1.1]{BPS}.
The conclusions about cosets and positive dimensions depend
only on the fusion ring.

We write $x\ll_* y$ for $|x|\le D^{o(1)}|y|$ and
$x\asymp_* y$ for the two inequalities. A rational number
will be called small in this proof if its numerator and
denominator are $D^{o(1)}$ in absolute value. A fixed
number of rational operations preserve this property when
defined. In particular the reciprocal of a nonzero small
rational is small.

Let $P$ now project orthogonally onto
$V=\langle d,d',z\rangle$. The entries of $P$ are small
rationals by the idempotent argument of
Theorem~\ref{thirdheight} on the remaining blocks. Write
\[
 s_0=P_{00}=1/D+1/D'+1/k,\quad H=P e_0/s_0,\quad
 V_0=V\cap e_0^\perp,\quad \xi=z-H .
\]
Thus $H_0=1$, $\|H\|^2=1/s_0$, $H\perp V_0$ and
$\|\xi\|^2=k-1/s_0$. In particular $D'\asymp_*1$.
Put $U=D/D'$, $T=U+1/U$ and $h=\sqrt{DD'}/k$.
By induction $k$ divides $D$, so $h^2$ is a positive
integer. We have
\begin{equation}\label{threecong}
        T+2=h^2(s_0 k-1)^2,\qquad k\mid C_1(h^2-4),
\end{equation}
for a positive integer $C_1\ll_*1$.
For the divisibility, the unit coefficient of
$U_\sigma^2-1$ for quadratic conjugation $\sigma$ is integral.
The dimension pair contributes $(s_0-1/k)(T-2)$, the
character $z$ contributes zero, and the remaining terms
have denominators cleared by a small integer, since the
eigenvalues are units. Also $T$ is an integer. Clearing
small denominators thus gives $k\mid C_2(T-2)$ for a
small integer $C_2$. The first formula gives the assertion.

Choose a rational map of $V_0$ taking each vector to a
perpendicular vector and scaling squared lengths by $m>0$,
with small rational entries and small $m$. Indeed a rational
basis can be selected from the columns of the projection
$P-s_0 HH^{\mathsf t}$. In orthogonal rational coordinates
of squared lengths $a,b$, take $(x,y)\mapsto(-by,ax)$.
Let $v$ be the image of $\xi$. Orthogonality to $z$ gives
\begin{equation}\label{threecoords}
 d=H-\frac{\xi}{s_0 k-1}+\lambda v,\qquad
 \lambda^2=\frac{kU}{m(s_0 k-1)^2},\qquad
 \lambda\lambda'=-\frac{k}{m(s_0 k-1)^2}.
\end{equation}
Indeed the part perpendicular to $v$ has squared length
$1/(s_0-1/k)$. Use $\|d\|^2=D$ and $(d,d')=0$.
Here $\lambda\in K$ and the sign of the map may be chosen
so $\lambda>0$. We obtain
\[
          \lambda\asymp_* h\sqrt k,\qquad
    |\lambda'|\asymp_*1/(h k^{3/2}),\qquad
                      d'_i=H_i+O(D^{o(1)}/\sqrt k).
\]
The entries of $z$ are integers, and $\xi,v$ have common
denominators bounded by small integers. Thus every nonzero
$v_i$ is positive and $d_i\asymp_*h\sqrt k\,v_i$ there.
If $v_i=0$, then $d_i=d'_i$ is integral and differs from
$H_i$ by at most $D^{o(1)}/\sqrt k$, so $d_i=H_i=z_i$
eventually. These are exactly the rational positions.

\subsection{A product bound with varying denominators}

We give the details of the estimate of \cite[\S96]{PW}
with the present denominators. For any set $I$ of pairwise
nonproportional coordinate functionals on $V$,
\begin{equation}\label{threeprod}
                 \prod_{i\in I}|d_i d_i'|\ll_* h^2 k^{3/2}.
\end{equation}
If $\gcd(k,z_i)\ll_*1$ for every $i\in I$, the bound is
$\ll_* h^2$.

First, for any two selected positions every common ideal
divisor of $d_i,d_j$ divides a small nonzero integer. If
the unit coordinate belongs to the span of these two
functionals, solve for it by linear algebra with small
rational entries. Otherwise the three functionals give
coordinates on $V$. In the slice with unit coordinate one
let $a$ be the vector at which the two selected coordinates
vanish. It has small rational entries. Each entry of $d-a$
is a small rational linear combination of $d_i,d_j$.
Since both divide $D$, their common divisor divides a small
integer times $(a,a)>0$ after clearing denominators. Hence
$\prod_{i\in I}d_i$ divides a small integer times $D$.

For the improvement at primes $p\mid k$, write $l=v_p(k)$,
and normalize valuations over $p$ by $\operatorname{val}(p)=1$.
All errors below are bounded by $O(v_p(C))$ for a common
small positive integer $C$ which may be enlarged by small
integer factors. Include the denominators and nonzero numerators
of the small rational data above, the pairwise common divisor
bounds and the factor $2$. Primes with $l=O(v_p(C))$ cost only
a small factor in the improvement from $k^2$ to $k^{3/2}$.
For the others, \eqref{threecong} gives
$\operatorname{val}(h^2)=O(v_p(C))$. Thus $D,D'$ have
valuation $l$ up to these errors, and $\lambda,\lambda'$
have valuation $l/2$ up to the same errors. Furthermore
\[
                (\lambda+\lambda')^2
                   =\frac{k(T-2)}{m(s_0 k-1)^2}
\]
shows that the trace has valuation at least $l$ up to the
errors. By \eqref{threecoords} we obtain
\begin{equation}\label{threeval}
 \operatorname{val}(d_i-z_i),\operatorname{val}(d_i'-z_i)
           \ge l/2-O(v_p(C)),\qquad
                k\mid C(d_i d_i'-z_i^2).
\end{equation}
For the divisibility use the trace and norm of $\lambda$,
and note that the rational part in \eqref{threecoords}
differs from $z$ by a multiple of $k$ locally, after
clearing the small denominators. Enlarging $C$ covers the
previously omitted primes as well.

For a fixed $p$ at most one selected position contributes
more than $O(v_p(C))$ to the valuation of the product of
norms. Indeed, if one of $d_i,d_i'$ has appreciable valuation
so do both at the same place by \eqref{threeval}, and we
have bounded pairwise common ideal divisors. At this
position the smaller valuation is at most
$l/2+O(v_p(C))$. Otherwise use
\[
       P_{0i}=d_i/D+d_i'/D'+z_i/k,\qquad
       P_{ii}=d_i^2/D+(d_i')^2/D'+z_i^2/k .
\]
The first equation forces $z_i$ to have valuation above
$l/2$ by the same excess up to the errors, contradicting
the second since $P_{ii}$ is a nonzero small rational.
The larger valuation is at most $l+O(v_p(C))$ by
divisibility. This saves $p^{l/2}$ up to the error factors.
If the indicated gcds are small, include them in $C$.
Then \eqref{threeval} bounds both valuations by $O(v_p(C))$,
saving $p^{2l}$ up to those factors. Multiplying over
the primes proves \eqref{threeprod} and its refinement.

\subsection{The support of the rational vector}

Suppose some irrational positions have $H_i\ne0$.
Pass to a subsequence fixing this set $J$ and put
$w=\max_{i\in J} v_i$. Since $(H,v)=0$ there are two
positions $i,j\in J$ with opposite signs of $H$ and
$v_i,v_j\asymp_* w$. Their functionals are independent
by evaluation on $H$ and $v$. Both absolute norms are
$\asymp_* h\sqrt k\,w$, so \eqref{threeprod} gives
$w\ll_* k^{1/4}$. The restriction of $V_0$ to $J$ has
rank one. Indeed rank two would give $\|v\|\ll_*w$ by
solving in small rational coordinates, whereas
$\|v\|\asymp_*\sqrt k$.

Choose perpendicular small rational directions $a,b$ in
$V_0$ with $b$ spanning the kernel of restriction to $J$.
Write
\[
             \xi=p a+q b,\qquad v=\mu p b+\nu q a
\]
with nonzero small rationals $\mu,\nu$. Thus $p,q$ are
rational with small denominators, $|p|\asymp_*\sqrt k$
and $|q|\asymp_*w$. If $|q|\ll_*1$, then $\gcd(z_l,k)$
is small for $l=i,j$. Indeed
\[
             z_l=H_l+p a_l,\qquad
             k=1/s_0+\|a\|^2p^2+\|b\|^2q^2 ,
\]
and the second polynomial at the zero of the first is a
positive small rational. Polynomial division and clearing
denominators prove the assertion. The refined bound in
\eqref{threeprod} now contradicts the two norms above.

Otherwise pass to a subsequence on which $|q|$ exceeds a
fixed positive power of $D$. Choose $l$ with $b_l\ne0$.
It has $v_l\asymp_*\sqrt k$ and $H_l=0$ and gives a third
direction. We have $|z_l|\asymp_*\sqrt k$ if $a_l\ne0$,
and $|z_l|\asymp_* |q|$ otherwise. In both cases
\[
      d_l\asymp_*hk,\qquad
      d_l'=-z_l/(s_0 k-1)+O(D^{o(1)}/(hk)).
\]
Thus $|d_l d_l'|\asymp_* h|z_l|$, and the three positions
give $h q^2|z_l|\ll_*\sqrt k$. This excludes $a_l\ne0$
and gives $h^2\le kD^{-\epsilon}$ for some $\epsilon>0$.
By \eqref{threecong}, $h^2=4$ eventually. But then
$|d_l d_l'|\asymp_* |z_l|$, with $|z_l|$ growing at least
as a power of $D$ and $z_l^2\ll_* \sqrt k$.
The divisibility in \eqref{threeval} forces
$d_l d_l'=z_l^2$, a contradiction.

Consequently $H$ is exactly the dimension vector on the
rational positions, extended by zero. These positions form
a fusion subcategory $\B$, since their dimensions are
$\ll_*1$ and every other simple has dimension at least
$h\sqrt k/D^{o(1)}$. The category is proper since $D$ is
irrational. Put $n=\FP\B$. Then $n=1/s_0$ and $P e_0$
is its regular element divided by $n$. As $P$ acts by a
central idempotent, this element is central and left and
right multiplication by it both equal $P$. Its support
blocks are simultaneously the left and right components
and hence also the double cosets. Within each component
the projection has rank one by positivity and idempotence.
Thus there are three components. The entries within a block
are rational and its range contains the restricted positive
dimension vector, so the dimensions there have rational
ratios. Finally if $\B=\mathrm{Vec}$, $P$ is the identity,
giving rank three, excluded for large $D$ by the pivotal
rank-three classification \cite{O3}.
\end{proof}

\section{Three double cosets over an integral subcategory}\label{threecosets}

The three-dimensional space in the preceding proof can
also be obtained from a subcategory. This imposes no
restriction on the size of any of the other codegrees.
In particular the subcategory need not have three
one-sided components.

Let $\B$ be integral and suppose that there are exactly
three $\B$--$\B$ double cosets. Write $n=\FP\B$ and
define $x,y>0$ by
\[
          x^2=\frac1n\sum_{i\in X}d_i^2,\qquad
          y^2=\frac1n\sum_{i\in Y}d_i^2 ,
\]
where $X,Y$ are the two outside double cosets. For a
nonzero algebraic integer $z$ in a quadratic field with
conjugation $\sigma$, being a $d$-number means that
$z/\sigma z$ is an algebraic unit \cite{Ocode}.

\begin{theorem}\label{threegeneral}
At bounded rank, with finitely many exceptions up to tensor
equivalence, every complex fusion category with such a
subcategory has a pseudo-unitary Galois conjugate, the field
$K=\Q(D)$ is real quadratic, and all $d_i$ belong to $K$.
Write $U=D/D'$, choose any $i\in X,j\in Y$ and put
\[
      w=-\frac{d_i d_j}{U d_i'd_j'} .
\]
This number is independent of the choices. In a suitable
ordering of $X,Y$, one of the following holds.
\begin{enumerate}
\item For a real $p>0$ with $p^2$ rational,
\begin{equation}\label{exceptional}
 x=p+\sqrt{p^2+2},\qquad y=x^2/2,\qquad
                 D/n=2(p^2+2)y .
\end{equation}
\item The denominator of $w+w^{-1}$ in lowest terms is
at least $c_rD^{1/12}$, for a positive constant depending
only on the rank bound.
\end{enumerate}
In particular if $d_i d_j$ is a $d$-number, only
\eqref{exceptional} remains, up to finitely many exceptions.
\end{theorem}

The first assertion is a descent theorem. The alternatives
are necessary conditions on the positive dimensions. They
do not settle realizability of either family.

\subsection{Descent in the three-dimensional corner}

\begin{proof}
We work along an arbitrary sequence with $D\to\infty$,
passing to subsequences. All estimates by constant factors
below can be made with the rank bound alone. In particular
$n$ is bounded by \cite[Proposition~8.38]{ENO}. Define the
idempotent
\[
                       b=\frac1n\sum_{i\in\B}d_i X_i
\]
in the ordinary order over $\Q$ and in the signed one,
using positive lifts there. These lifts form a subcategory
by weak integrality, as in Section~\ref{param}.
The map $P:a\mapsto bab$ is a self-adjoint projection.
In the ordinary case its positive blocks are the double
cosets and each block has rank one. In the signed case
each entry in absolute value is at most the corresponding
ordinary entry. On each double coset the trace of the
signed projection is therefore at most one. It is at least
one since $e$ is in its range and has no zero entry.
Thus in either case
\begin{equation}\label{cornerdim}
                      3=\sum_V m_V^2,\qquad
                     m_V=\operatorname{rank} V(b),
\end{equation}
by taking the matrix blocks of the algebra.

All conjugates of the Perron character occur in the ordinary
sum. Degree one for $D$ is excluded by weak integrality.
Degree three is excluded by \cite[Theorem~50.2]{Pa6}.
Alternatively a sequence of pairwise distinct cubic fields
is excluded by the varying-field argument in
Proposition~\ref{onlytwo}, which does not use generation,
and a fixed cubic field by Theorem~\ref{escapethm}.
Thus $[K:\Q]=2$. The degree of the full Perron character
field is a multiple of two and at most three, so that
field is $K$. The same applies to $e$ by
\eqref{signedalpha}. In either projection the last
contributing block is Galois fixed and has $m_V=1$, even
though the representation itself might have larger dimension.

Apply the proof of Theorem~\ref{irrationalheight} in the
signed order with a factor $b$ in each unit trace.
The trace of $b$ is $1/n$ and the multiplicities $n_V$
are replaced by $m_V$. The last block has rational
codegree, so
\[
        \tau\bigl(b(1-U_\sigma)L\bigr)
                    =(\alpha'-\alpha)(1/E'-1/E)
\]
has denominator dividing $n$. Here $U_\sigma$ denotes the
signed class used in that proof. In the absence of a
pseudo-unitary conjugate, \eqref{residual} applies starting
at $Q=n$, with $m=1$ and at most one removal. It would
bound $E$ and hence $D$ in terms of $r$. We can therefore
work with a pseudo-unitary conjugate.

In the ordinary projection let $z_i=\operatorname{Tr}_V(bX_i)$
for the last block in \eqref{cornerdim}, and write $k=f_V$.
These are rational, with $n z_i$ integral. Indeed Galois
fixes the block, and the traces of integral classes are
algebraic integers. The character of the corner on its
one-dimensional range in $V$ evaluates $bX_i b$ as $z_i$.
Row orthogonality in this form gives
\[
              P=dd^{\mathsf t}/D+d'(d')^{\mathsf t}/D'
                                    +zz^{\mathsf t}/k .
\]
To see this, evaluate $\tau((bX_i b)^* bX_j b)$ block by
block. Thus $\|z\|^2=k$, $z_0=1$, and $z_i=d_i$ on $\B$.
The projection onto the first two vectors has denominator
at most $n^2 k$. Proposition~\ref{planeineq} and
Theorem~\ref{main} imply
\begin{equation}\label{ksize}
                   k\gg_r D^{1/8} .
\end{equation}

\subsection{Coordinates and divisibility}

All the steps through \eqref{threeval} now apply with
$s_0=1/n$ and \emph{bounded} auxiliary integers. Indeed
$P$ has denominator dividing $n^2$ and bounded entries.
For the congruence in \eqref{threecong} use
$\tau(b(U_\sigma^2-1))$, with denominator dividing $n$,
which receives no other contributions. In particular
$k\mid C(h^2-4)$ for a bounded integer $C$, where
$h^2=DD'/k^2$ is a positive integer because $k\mid D$
by induction. As before $T=U+1/U$.

Each outside block of $P$ has the form
$(c_i c_j/n)_{i,j}$, where $d_i=c_i x$ on $X$ and
$d_j=c_j y$ on $Y$. The positive $c_i$ come from a fixed
finite set, since $c_i^2=n P_{ii}$, and their ratios within
a block are rational. This proves the choice independence
in the theorem. Divide all three dimension and character
vectors by $\sqrt n$ and express them in the three
orthonormal block directions. They take the form
\[
        (1,x,y),\qquad (1,x^*,y^*),\qquad (1,p,-q).
\]
The star denotes conjugating the original dimension
entries before taking these coordinates. Here $p,q>0$
after exchanging blocks. Indeed in \eqref{threecoords}
the vector $H$ is supported on the base, and the positive
outside direction $v$ is perpendicular to the outside
part of $z$. Thus its two coordinates have opposite signs
in $z$. Write
\[
       a=p^2,\quad b_1=q^2,\quad R=k/n=1+a+b_1,
       \qquad v_0=qx+py=\sqrt{R U}.
\]
The last equality follows by orthogonality and
$D/n=R(1+U)/(R-1)$. Solving for the two coordinates gives
\begin{equation}\label{cornerXY}
 x=\frac{qv_0-p}{R-1},\qquad y=\frac{pv_0+q}{R-1}.
\end{equation}
The starred formulas replace $v_0$ by $-R/v_0$, by
orthogonality. Put
\[
              A=-xx^*,\qquad A-1=yy^*,\qquad
              L_0=(A+a)/R .
\]
All of $a,b_1,R,A,L_0$ are rational with bounded
denominators. For $L_0$ use \eqref{threeval} at a position
of $X$, where $d_i d_i'=-c_i^2 A$ and $z_i^2=c_i^2 a$.
Also $a,b_1$ are bounded away from zero.

We will use two further rationals with bounded denominators,
\[
              C_x=(1+b_1)^2/A,\qquad
              C_y=(1+a)^2/(A-1).
\]
Indeed \eqref{cornerXY} gives
\[
 (R-1)x^2+2px=b_1D/n-(1+b_1),\qquad
 (R-1)y^2-2qy=aD/n-(1+a).
\]
Since $d_i\mid D$ and $p=z_i/c_i$ on $X$, this gives
$d_i\mid C(1+b_1)$ for a bounded integer $C$. Take norms
and argue identically on $Y$.

Direct multiplication in \eqref{cornerXY} gives
\begin{align}
 (R-1)^2 A &= b_1 R-a+pq(v_0-R/v_0),\label{Aform}\\
 a b_1 h^2 &=R(A+L_0-1)^2-4A(A-1).\label{Aeq}
\end{align}
For the second formula square the first after moving
$b_1 R-a$ to the left, and use
$(v_0-R/v_0)^2=R(T-2)$ and $T+2=h^2(R-1)^2$.
In particular $A\asymp h p q/\sqrt R$ and $A>0$ eventually,
since $pq\gg\sqrt R$ and $h\ge1$.

\subsection{The trace of the dimension ratio}

The number $w=-xy/(U x^* y^*)$ has norm one. The identity
$xy+U x^*y^*=pq(1+U)/(R-1)$ gives
\begin{equation}\label{cornertrace}
 w+w^{-1}=2+\frac{a b_1 h^2}{A(A-1)}
          =R-\frac{C_x-C_y-1}{R}.
\end{equation}
The last equality follows from \eqref{Aeq} and $R L_0=A+a$.

We first exclude $w+w^{-1}=R$ along any infinite
subsequence. The fields $K$ may be fixed by the varying-field
argument in Proposition~\ref{onlytwo} applied in degree two.
All $\sqrt R$ then lie in a fixed number field by the formula
for $v_0$, since the $c_i$ take finitely many values and
the units $U$ have only finitely many square classes in $K$.
If the equality holds, $w$ and its inverse are integral
away from the bounded denominators of $R$. Enlarge the
fixed field once more to contain $u=\sqrt w$, using finite
generation of the group of $S$-units, with $S$ fixed and
including primes over two. The numbers
\[
        j=u+u^{-1}+\sqrt R,\qquad l=u+u^{-1}-\sqrt R
\]
are $S$-units since $jl=2$. In $j+l=2u+2/u$ there is no
proper vanishing subsum. A pairing across the equality would
give $jl=4$ and the sum of either side is nonzero. The unit
equation theorem \cite[Theorem~1.1]{ESS} bounds the number
of ratios $u^2$, contradicting $R\to\infty$.

Suppose $L_0\to\infty$, and write $d$ for the least positive
denominator of $w+w^{-1}$. Use the integer $C$ controlling the errors in the proof of
\eqref{threeprod}, enlarged by the bounded rational data
in the two outside blocks. Separate the primes $\ell$ with
$v_\ell(k)>C_0 v_\ell(C)$, where $C_0$ is large enough for
the local estimates of that proof. At these primes the
product of the prime powers in $A(A-1)$ is $O(Rd)$,
allowing bounded denominators.

In fact take one position $i$ in $X$
and one $j$ in $Y$. As in the proof of \eqref{threeprod},
at a place above a selected $\ell$ at most one pair
$(d_i,d_i')$, $(d_j,d_j')$ has appreciable valuation.
All local errors here are $O(v_\ell(C))$ for a bounded
positive integer $C$. In that pair the smaller valuation
is at most $v_\ell(k)/2$ up to this error. The absolute
difference of the two valuations is $|v_\ell(w)|$ up to
the same error, by the formula for $w$ and the fact
that $U$ is a unit. Moreover $|v_\ell(w)|=v_\ell(d)$
by the ultrametric inequality, including when $w$ is a
local unit. Since $A$ and $A-1$ differ from the absolute
norms by bounded rational factors, adding the two valuations
and taking products proves the claim.

At the other primes use
\[
  1+b_1=A-R(L_0-1),\qquad 1+a=R L_0-(A-1).
\]
The bounded denominators of $C_x,C_y$ imply that
$R^2(L_0-1)^2/A$ and $R^2 L_0^2/(A-1)$ have bounded
denominators, by expanding the two squares.
Outside the selected primes the numerator of $R=k/n$
has bounded prime-power product, including the primes
dividing $k$ to small order. Thus the remaining part of
$A(A-1)$ divides a bounded integer times $L_0^2(L_0-1)^2$
after clearing bounded denominators.
Consequently
\[
 R^2 L_0^2\ll A(A-1)\ll R d L_0^2(L_0-1)^2,\qquad
 R\ll d L_0^2 .
\]
We have $C_x,C_y=O(R/L_0)$ since $A\asymp R L_0$.
By \eqref{cornertrace} and the exclusion of equality,
\[
                 1/d\ll |w+w^{-1}-R|\ll 1/L_0 .
\]
Thus $L_0\ll d$, $R\ll d^3$ and $A\ll d^4$. Both $C_x,C_y$
are positive with bounded denominators, so $a,b_1\gg\sqrt A$,
and the larger of them is $\gg R$. Now \eqref{Aeq} gives
$h^2\ll R A^2/(a b_1)\ll A^{3/2}$. Therefore
\[
                     D\le DD'=h^2 k^2\ll d^{12}.
\]

It remains to take $L_0$ bounded, hence fixed on a
subsequence. If $h^2\ne4$, then $h\gg\sqrt R$ by
\eqref{threecong}. If $L_0\ne1$, the original $O(R^{3/2})$ estimate of
\eqref{threeprod} at the selected primes, together with
the preceding bounded estimate elsewhere, gives
$A=O(R^{3/4})$, whence $a/R\to L_0$.
This forces $0<L_0<1$ and then $A\gg R$ by \eqref{Aform},
a contradiction. For $L_0=1$ we have $A=1+b_1$ and
\[
        h^2 a b_1=R(b_1+1)^2-4b_1(b_1+1).
\]
Now $b_1\gg R$ by this equation and $h^2\gg R$. Also
$R/b_1$ has bounded denominator by division of the equation
by $b_1$. Thus $b_1=\rho R$ for a fixed rational
$0<\rho<1$ on a subsequence. The right side must vanish
at $R=1/(1-\rho)$, the zero of $a$. Indeed division by
the linear polynomial $a$ leaves a fixed rational remainder
and the quotient has bounded denominators on the sequence.
The left side divided by $a$ has bounded denominators too.
At that zero the right side is $(b_1+1)(b_1-1)^2$.
Hence $\rho=1/2$ and $C_x-C_y=1$, already excluded.

Finally if $h^2=4$, then $A=O(\sqrt R)$ so $0<L_0\le1$.
Equation \eqref{Aeq} reduces to
\[
             (A+1-3L_0)^2=4L_0(1-L_0)(R-2).
\]
For $0<L_0<1$ we would have $A\to\infty$, but $A$ divides
a bounded multiple of $R^2(L_0-1)^2$ by the formula for
$C_x$. The expression for $R$ as a polynomial in $A$
has nonzero constant term $(L_0+1)^2/(4L_0(1-L_0))$.
Clearing denominators therefore bounds $A$, a contradiction.
Thus $L_0=1$, $A=2$, $q=1$ and $a=R-2$.
Now $\sqrt U=R-1+p\sqrt R$, and \eqref{cornerXY} gives
\eqref{exceptional}. This completes the proof.
\end{proof}

\subsection{One-sided components in the unit alternative}
\label{singlecorner}

\begin{proposition}\label{singlecase}
In the first alternative \eqref{exceptional} of
Theorem~\ref{threegeneral}, apart from finitely many categories
at bounded rank, the left, right and double cosets of $\B$
coincide. In particular $b$ is central and the remaining
representation $V$ in \eqref{cornerdim} has dimension one.
\end{proposition}

\begin{proof}
Write $d_i=c_i x$ on $X$ and $d_j=f_j y$ on $Y$, using
the coordinates of Section~\ref{threecosets}. Within each
set the ratios of the coefficients are rational, their
squares range over a fixed finite set of positive rationals,
and $\sum c_i^2=\sum f_j^2=n$. In particular
$x^2=2y$, $y=1+px$, and $y$ is an irrational algebraic
unit since $y^2=U>1$. The two outside double cosets are
self-dual for large $D$, since $x$ tends to infinity
and $y/x=x/2$.

We record a rationality observation that will also apply
after changing the base. We have $y\in K$ by
\eqref{exceptional}, and $y'=1/y$ since $y^2=U$ and $y$ is
totally positive. The ratios $d_i'/d_i$ are constant on
each part. Their values are $s_X/y$ on $X$ and $s_Y/y^2$
on $Y$ for signs $s_X,s_Y$, by squaring. Orthogonality
of the two dimension characters gives
$1+2s_X+s_Y=0$, hence $s_X=-1$ and $s_Y=1$. It follows
that $f_j=d_j/y$ and $pc_i=d_i(y-1)/(2y)$ are fixed by
conjugation and are rational.

By the component integrality used in Lemma~\ref{massunit},
each left component in $Y$ has mass
$y^2\sum_{j\text{ in the component}} f_j^2/n$ integral
over $\ZZ$. Thus the positive rational factor of the unit
$y^2$ is an integer, and these integers sum to one. On $X$
the same argument with the unit $y$ gives at most two left
components. If there are two, each has $\sum c_i^2=n/2$.

Suppose there are two. For $i,l\in X$ the dimension of the
$\B$-part of $i l^*$ is
\[
 B_{il}=\sum_{a\in\Irr\B}d_a[a l:i]
 =\begin{cases}
    2c_i c_l & \text{if $i,l$ have the same left component},\\
    0 & \text{otherwise}.
   \end{cases}
\]
Indeed multiplication on the left by $b$ projects on each
component onto its dimension line. If the $X$ and $Y$ parts
have dimensions $u x$ and $v y$, respectively, then
\[
                  2 c_i c_l y=B_{il}+ux+vy.
\]
Here $u/p,v,c_i c_l$ are rational by the observation above
and $p^2\in\Q$. Comparing coefficients of $1,y$ gives
$u=pB_{il}$ and $v=2c_i c_l-B_{il}$.

Index an object $i\in X$ by the column of its left
component and the row of the left component of $i^*$.
For $i,j,u\in X$ with $[ij:u]>0$, the column of $i$
equals the row of $j$. By applying this observation also
to $[i^*u:j]$ and $[u j^*:i]$, the row of $u$ is the
row of $i$ and its column is the column of $j$.
There is a nonempty diagonal cell $H$, since $i i^*$
has an $X$-summand. This cell is closed under duals
and $HH$ is supported on $\B$ and $H$.

Let $\B_1$ be generated by the base summands of $HH$.
All outside summands of $(HH)H$ have the column of $H$,
since left multiplication by the base preserves columns.
Those of $H(HH)$ have its row. By associativity the
base summands generating $\B_1$ therefore preserve $H$
on both sides. These generating summands are closed under
duality since $H$ is. Preservation therefore passes to
all their products and summands. Hence $\B_1$ and $H$ together form a fusion
subcategory. Its simple dimensions satisfy the hypothesis
of Theorem~\ref{main}, but those of $H$ tend to infinity.
This is a contradiction.

It follows by duality that the right components also
coincide with the double cosets. Left and right multiplication
by $b$ are the same orthogonal projection, proving centrality.
The last assertion follows from \eqref{cornerdim}.
\end{proof}

\Needspace{11\baselineskip}
\subsection{The bimodules in the unit alternative}

\begin{proposition}\label{invertcase}
Under the hypotheses of Proposition~\ref{singlecase}, again
up to finitely many exceptions at bounded rank, the full
additive subcategories $\mathcal X,\mathcal Y$ on $X,Y$
satisfy
\[
 \mathcal X\boxtimes_{\B}\mathcal X
       \simeq\B\simeq\mathcal Y
\]
as $\B$-bimodule categories. In particular there is a simple
$W\in Y$ of dimension $y$ with a half-braiding over $\B$,
and $b\mapsto bW$ identifies the simples of $\B$ with those
of $\mathcal Y$. There is also a squarefree positive integer
$d\mid n$ such that
\[
          c_i\in\sqrt d\,\ZZ_{>0}\quad(i\in X),\qquad
          p\in\sqrt d\,\ZZ_{>0}.
\]
In particular $p^2$ is a positive integer.
\end{proposition}

\begin{proof}
Pass to a sequence with $D\to\infty$, working in the
pseudo-unitary realization. We first show that the argument
of Proposition~\ref{singlecase} can be repeated after
a change of module category.

Fix $i\in X$. Put $A=(ii^*)_{\B}$ and $a=\FP A=c_i^2$,
using the regular projection on the single left component.
As in the proof of Lemma~\ref{massunit}, $A$ is connected
and separable and
\[
       \B_A\longrightarrow\mathcal X,\qquad
            P\longmapsto P\otimes_A i
\]
is a left module equivalence. In the fusion category
$ {}_A\C_A$ of bimodules the dimension of $M$ is
$\FP_{\C}(M)/a$. Indeed right tensor product over
$A$ by $M$ commutes with the left action of $\C$ on
$\C_A$. The positive dimension vector is unique up to
scale since every module is a summand of a free one and
$A$ is simple as a module. Evaluating at $A$ gives the
stated scale factor. The factors are additive on sums and
multiplicative on relative tensor products.

Every simple bimodule is supported on one of
$\mathcal V=\B,\mathcal X,\mathcal Y$, since its actions
preserve the three parts. Free bimodule adjunction gives
\[
 \sum_{M\in\Irr({}_A\mathcal V_A)}\FP_{\C}(M)^2
          =a^2\sum_{l\in\Irr\mathcal V}d_l^2.
\]
Indeed take dimensions in each free bimodule $AlA$ and
sum with weights $d_l$. Moreover
$\sum_M[M:l]^2=[AlA:l]\le a^2$, where $[M:l]$
is underlying multiplicity. Thus the rank stays bounded.
The base $\D={}_A\B_A$ has dimension $n$ and is integral,
since its dimensions are rational. Outside it, dimensions
are still of the form $c'_j x,f'_k y$, with coefficients
given by bounded sums of the original coefficients divided
by $a$. They satisfy the same rationality conditions and
normalizations. The three parts are preserved by duality
for large $D$ by their distinct orders of growth.

The proof of Proposition~\ref{singlecase} used only these
data and stability of the two outside parts under the
base actions and duality. In particular it did not need
prior indecomposability of those parts. Hence
$ {}_A\mathcal X_A$ is indecomposable as a right
$\D$-module. It follows that $ {}_A\mathcal X$ is
indecomposable as a right $\B$-module. Otherwise its
components would give a decomposition on passing to right
$A$-modules, and each would remain nonempty by the free
module construction.

Consider the tensor functor given by the right action
\[
 R:\B^{\mathrm{rev}}\longrightarrow
               \operatorname{Fun}_{\B}(\mathcal X,\mathcal X).
\]
Evaluation at $i$, retaining the left $A$-action, identifies
the target as a linear category with $ {}_A\mathcal X$.
Indeed on $\B_A$ a module endofunctor is right tensoring
over $A$ by its value on $A$, with left action induced
by multiplication. This follows first on free modules
and then on summands. Transport along the displayed
equivalence gives the assertion. In particular the target
is tensor equivalent to $\D^{\mathrm{rev}}$.
The objects $R(b)$ correspond to $ib$. Every simple of
$ {}_A\mathcal X$ occurs in some $ib$ by the right
indecomposability just proved. The functor is therefore
dominant and both sides have dimension $n$, so it is an
equivalence. Indeed the image of the regular element
is a positive common eigenvector for the image of the
fusion ring. Dominance makes the sum of the image action
matrices strictly positive, so this vector is proportional
to the regular element. The dimensions agree. Comparing
unit coefficients gives $[R(b):\one]=[b:\one]$, hence
full faithfulness by rigidity.

Thus $\mathcal X$ is invertible by
\cite[Proposition~4.2]{ENOht}. Its opposite is identified
with itself by duality, using the pivotal structure.
For clarity, the bimodule equivalence
$\Phi:\mathcal X\boxtimes_{\B}\mathcal X\to\B$ obtained
from \cite[Proposition~3.5 and Remark~3.6]{ENOht}
and $R$ satisfies
\[
 \dim\Hom_{\B}(\Phi(j\boxtimes_{\B}l),b)
       =\dim\Hom_{\C}(l,j^*b)=[jl:b]
\]
for simples $j,l\in X$, $b\in\B$. In fact the right
adjoint of the balanced product functor from the ordinary
Deligne product forgets module functor structure in that
description. The underlying functor corresponding to $b$
takes $j$ in the opposite category to $j^*b$, giving the
formula by evaluation.

Tensor product followed by projection to $\mathcal Y$
is balanced and gives a bimodule functor out of this
same relative product. Transporting it by $\Phi$ gives
a bimodule functor $\B\to\mathcal Y$, hence $b\mapsto bW$
for an object $W$ with a half-braiding over $\B$.
The regular projection and coefficient comparison in
Proposition~\ref{singlecase}, now with one left component,
give
\[
    \FP((jl)_{\B})=c_jc_l,\qquad
    \FP((jl)_{\mathcal Y})=c_jc_l y.
\]
The evaluation formula gives
$\Phi(j\boxtimes_{\B}l)\simeq(jl)_{\B}$,
so $ (jl)_{\mathcal Y}\simeq(jl)_{\B}W$ and $\FP W=y$. Each $f_j$ is a positive integer
since $f_j$ is rational and $y$ is a unit. Thus $W$ is
simple, and the regular projection on $\mathcal Y$ gives
$(WW^*)_{\B}=\one$. Rigidity gives full faithfulness of
$b\mapsto bW$, and left indecomposability gives essential
surjectivity.

It follows that $[jl:W]=[jl:\one]$ for all $j,l\in X$. By rigidity
$(iW)_{\mathcal X}\simeq(Wi)_{\mathcal X}\simeq i$.
Projecting the same tensor product functor to $\mathcal X$
instead gives an object $T$ there with a half-braiding
over $\B$. Since $\FP((jl)_{\mathcal X})=p c_j c_l x$,
we get $\FP T=px$ and therefore
\[
                     p=\sum_{i\in X}[T:i]c_i .
\]
But $c_i c_l=\FP((i l^*)_{\B})$ is a positive integer
for every $i,l\in X$. Thus all $c_i^2$ are integers
with the same squarefree part $d$. Their sum is $n$,
which proves both assertions.
\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}\label{centralcase}
In the setting of Proposition~\ref{invertcase}, in the
positive realization, let $A$ be the right adjoint image of
the unit under restriction $G:\Z(\C)\to\Z_{\B}(\C)$ of
half-braidings. Then
\[
                 A=\one\oplus J\oplus L ,
\]
where $J$ is the nontrivial vacuum translate and $L$ is
a self-dual simple of twist one and dimension $2y$. Its
forgetful image $FL$ has base part $\one$, $\mathcal X$-part
of dimension $y-1$, and $\mathcal Y$-part $gW$ for an
invertible $g\in\B$.
\end{corollary}

\begin{proof}
Write $I$ for induction to the center. For simple $b\in\B$,
\[
 [FA:b]=\dim\Hom_{\Z_{\B}(\C)}(\one,G I(b))
       =\dim\operatorname{Nat}_{\B}
             (\operatorname{Id}_{\C},-\otimes b).
\]
The first equality uses the two adjunctions and semisimplicity.
For the second, the end $FI(b)=\int_{i\in\C}i b i^*$
represents natural families $t_i:P i\to i b$ in the variable
$i$, with parameter $P$. Its universal family $u_i$ defines
the half-braiding $c$ by
$u_{ai}=(1_a\otimes u_i)(c_a\otimes1_i)$.
Here $a\otimes-$ preserves the end by rigidity. Thus the
family $u_{ai}$ gives a unique map $FI(b)\,a\to a\,FI(b)$.
Uniqueness gives naturality, the unit and tensor identities. Rigidity makes these maps invertible. This
construction represents maps from central objects to $b$
after forgetting, since for central $P$ the compatible
family is determined by $t_{\one}$ using its half-braiding.
For $P=\one$ compatibility over $\B$ is precisely left
module naturality. This proves the formula.

On each of the three components the right action identifies
$\B^{\mathrm{rev}}$ with the category of left module
endofunctors by Proposition~\ref{invertcase}. Thus
$(FA)_{\B}=3\one$. For every simple $Z$ in the center
we have $[A:Z]=[GZ:\one]\le[FZ:\one]$. The unit
occurs in $A$ once. The simple $J$ also occurs once, since
$(FJ)_{\B}=\one$ by the restriction argument of
Proposition~\ref{gen}, and the unit inclusion respects the
relative half-braiding by the loop computation in the
proof of Lemma~\ref{withbase} below, applied directly
in the positive realization. Thus $\one$ and $J$ account
for two of the three unit summands in $FA$. The third
forces precisely one further simple $L$ in $A$, with
$[A:L]=[FL:\one]=1$ and $(FL)_{\B}=\one$.

The object $A$ is self-dual, since
$[A:Z]=[GZ:\one]=[G(Z^*):\one]$. The vacuum row is
real, as is its Galois conjugate, so $J$ is self-dual.
The same multiplicity inequality shows that $A$ is a
summand of $I(\one)$, hence its twist is trivial. By \eqref{adjindex} as in \eqref{relA},
\[
             \FP L=D/n-1-y^2=2y.
\]
Now $2y=1+ux+vy$ with $u/p,v$ rational gives $u=p,v=1$.
The last assertion follows from the description of
$\mathcal Y$ in Proposition~\ref{invertcase}.
\end{proof}

\section{Dimension characters and the number of double cosets}\label{defect}

For an integral subcategory $\B$ let $l(\C,\B)$ be the
number of its double cosets. Put
\[
    m(\C)=[\Q(d_i:i\in\Irr\C):\Q],\qquad
    j(\C,\B)=l(\C,\B)-m(\C).
\]
Every conjugate dimension vector lies in the range of
$a\mapsto bab$ for the ordinary idempotent of
Section~\ref{threecosets}. They are mutually orthogonal,
so $j(\C,\B)\ge0$.

\begin{theorem}\label{relativefull}
Fix a number field $L$ and a rank bound $r$. Among the
complex fusion categories with $D\in L$ and rank at most
$r$, there are only finitely many up to tensor equivalence
admitting an integral subcategory $\B$ with $j(\C,\B)=0$.
If finiteness fails with $j(\C,\B)\le1$, it already fails
for a family with three double cosets over integral
subcategories and $D$ in a single real quadratic field.
\end{theorem}

For the trivial subcategory, equality of the degree of $D$
with the rank in a fixed field is the full-degree case of
\cite[Theorem~50.2]{Pa6}. The point of the relative statement
is to retain the subcategory throughout descent to a smaller
rank. In particular one needs generation only after adjoining
the base.

\begin{lemma}\label{withbase}
Let $\B$ be integral. For every $g$ acting nontrivially
on $K$, the object $U_g$ together with $\B$ generates
$\C$ if $D$ is sufficiently large in terms of the rank and
the largest dimension of a proper subcategory containing
$\B$.
\end{lemma}

\begin{proof}
Work upstairs in the sphericalization with the full
preimage $\widetilde\B$, and let $J_g$ be the translate of
the vacuum. Write $Y=FJ_g$ before projecting downstairs.
It contains the unit exactly once. Its part in
$\widetilde\B$ is precisely the unit, by the restriction
calculation in Proposition~\ref{gen} applied upstairs,
since the base has integral dimension. The image of $Y$
downstairs is $U_g$. Indeed for any irreducible $V$ upstairs
the normalized center matrix satisfies
$S_{A_V,J_g}=g(S_{A_V,0})=1/(g f_V)$ by symmetry and
\eqref{indformula}. Hence $Y$ acts on $V$ by $f_V/(g f_V)$.
In the pullback of an ordinary representation both codegrees
acquire a factor of two, which cancels in this ratio.

We verify that a nonzero arrow $i:\one\to Y$ respects the
half-braiding with the entire lifted base. For an object
$X$ of the sphericalization let $c_X:Y X\to X Y$ denote
this half-braiding. On the one-dimensional space
$\Hom(\one,Y)$ consider the operation
\[
 \one \xrightarrow{\mathrm{coev}_X} X X^*
 \xrightarrow{1\otimes i\otimes1} X Y X^*
 \xrightarrow{c_X^{-1}\otimes1} Y X X^*
 \xrightarrow{1\otimes\widetilde{\mathrm{ev}}_X}Y .
\]
Its scalar on $i$ is
additive in $X$ and multiplicative on tensor products.
Indeed expanding the coevaluation of $XZ$ inserts the
$ZZ^*$ pair between $X$ and $X^*$. The inverse half-braiding
first moves $Y$ past $Z$ and then past $X$, so closing
the inner pair acts on $i$ by the scalar for $Z$.
This defines a character.

For $X$ underlying a central object $W$, naturality of the
half-braiding of $W$ with $i$ identifies the displayed map
with the partial trace of inverse double braiding applied
to $i$. On the simple $J_g$ the scalar is the conjugate of
$S_{J_g,W}/S_{J_g,0}$, by taking the remaining trace.
Indeed inverse double braiding conjugates each eigenvalue
under the balancing formula, while all spherical dimensions
are real. This ratio is real and equals
$g(\dim X)$. By \eqref{indformula}, the central scalars
determine the irreducible character, since otherwise two
distinct rows would be proportional. Thus the character
on all objects is the Galois translate of spherical
dimension. For $X$ simple in $\widetilde\B$,
$\Hom(X,YX)$ has dimension one by the base restriction.
Consequently $c_X^{-1}(1\otimes i)$ is a scalar multiple
of $i\otimes1$. The formula above gives this scalar times
$\dim X$, and $g(\dim X)=\dim X\ne0$ by integrality of
the base. The scalar is therefore one.

Suppose $\B,U_g$ generate a proper subcategory $\mathcal T$.
Set $\mathcal H=F^{-1}(\widetilde{\mathcal T})$ and take
its centralizer $\mathcal H'$ upstairs. The arrow $i$
also respects the half-braiding with the image of
$\mathcal H'$, by the argument of Lemma~\ref{full}.
The objects with this compatibility are closed under tensor
products, summands and duals, by the half-braiding identity
and rigidity. Hence $\widetilde\B$ and $F(\mathcal H')$
generate a proper subcategory. Otherwise $i$ would lift to
a nonzero arrow $\one\to J_g$ in the center.
Any subcategory containing $\widetilde\B$ contains the
central sign and is the full preimage of its image downstairs.
Thus both images of $\mathcal H,\mathcal H'$ are contained
in full preimages of proper subcategories containing $\B$.
If their dimensions downstairs are bounded by $M$, the two
Rao bounds in Proposition~\ref{centralred} give
$(2D)^2\le (2r)^2(2M)^4$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{relativefull}]
For $\B\subseteq\mathcal A\subseteq\C$ we have
$j(\mathcal A,\B)\le j(\C,\B)$. Indeed restriction to the
positions of $\mathcal A$ projects the double-coset space
onto the corresponding space in $\mathcal A$, and sends
the span of the dimension characters onto its counterpart
there, since field embeddings extend.

Suppose $D$ is unbounded, and pass to a sequence of least
possible rank among pairs with the required bound on $j$.
Then proper subcategories containing the base have bounded
dimension, since their dimensions still belong to $L$. Pass
to fixed $K$. Here $m(\C)=[K:\Q]$ eventually. Otherwise
an automorphism fixing $D$ acts by nonconstant signs on
the dimensions, as in the introduction to
Section~\ref{dimfields}. Equality in Perron domination makes
these signs a grading. The neutral part contains $\B$ and
has dimension $D/2$, a contradiction.

For $g\ne1$ the sum of $U_g$ and all base simples has
irreducible multiplication matrix by Lemma~\ref{withbase}.
On any module with $m_V>0$ in \eqref{cornerdim} the image
of $b$ consists of vectors on which each base simple
acts by its positive dimension. Thus the Perron simplicity
argument in \eqref{fullx} applies to every such $V$ other
than the Perron character. In the interpolation product
\eqref{interpolation} use just these modules and insert
$b$ before taking the unit coefficient. Clearing the
denominator $n$ gives the same ideal inclusion with an
extra factor $(n)$ on the left. This is bounded since
$\B$ is integral of bounded rank. The fixed-field argument
of Proposition~\ref{onlytwo} now forces $[K:\Q]=2$.
If $j=0$ there are two double cosets, excluded by
Theorem~\ref{doublethm}. With $j\le1$, three double
cosets are the only possibility left.
\end{proof}

\section{Ratios of exponents in the quadratic case}\label{fractions}

In the remaining two sections $K=\Q(D)$ is real quadratic
and a prime denotes its nonidentity automorphism.
By the proof of Lemma~\ref{fixedfield}, the intrinsic
global dimension $E$ also belongs to $K$. We use the
two traces from $K$ to $\Q$ even if $E$ is rational.
By a positive realization we mean a pseudo-unitary Galois
conjugate of the given category, equipped with the positive
spherical structure. We may work in this conjugate since
the fusion rules, the number $D$, the two traces and the
ordinary codegrees are unchanged. The ratio $D/D'$ is a
totally positive unit by \eqref{Ug}, and exceeds one by
Perron domination. Write
\[
      D/D'=\eps^t,\qquad t\in\ZZ_{>0},
\]
where $\eps>1$ generates the group of totally positive
units of $K$.

The denominator of the whole projection can be much larger
than that of its $(0,0)$ entry. The difference forces precise
relations among the formal codegrees.

We first record a reduction that preserves the exponent exactly.
For $K=\Q(D)$ quadratic and $g$ its nonidentity automorphism,
use the fusion subcategory $\mathcal L$ generated by $U_g$
in \eqref{Ug}, and put $n=\FP\mathcal L$.
We have $n\in K$, as in Section~\ref{dimfields}.
The restriction calculation in the proof of
Proposition~\ref{gen} gives $U_g^{\mathcal L}=U_g$, since
the entire object belongs to $\mathcal L$. In particular
\begin{equation}\label{Ureduction}
       n/n'=D/D',\qquad c=D/n\in\ZZ_{>0},\quad c\le D'.
\end{equation}
Indeed the index is fixed by conjugation and is integral,
and $n'\ge1$. Thus $\Q(n)=K$ and the corresponding object
in $\mathcal L$ generates that category. Its multiplication
spectrum is a subset of the original spectrum by restriction.
No general generation hypothesis is needed.

\begin{corollary}\label{fraction}
Consider a sequence of rank at most $r$, with
$D\to\infty$ and $K=\Q(D)$ quadratic,
possibly varying. Suppose the denominators of both
$1/D+1/D'$ and $1/E+1/E'$ are $D^{o(1)}$.
For each distinct positive $j<t$ such that $f/f'=\eps^j$
for some ordinary formal codegree $f$, form $j/t=a/b$ in
lowest terms. Sum over the distinct $j$ for which both
$a$ and $b$ are odd. Then eventually
\[
                        \sum_j \frac1b\ge\frac14 .
\]
In particular, one fraction has odd numerator and odd
denominator $3\le b\le4r$. If there is just one such $j$,
it equals $t/3$.
\end{corollary}

\begin{proof}
Write $S$ for the denominator of $1/D+1/D'$. Write $L_0$ for
the least common multiple of the two trace denominators.
In the norm argument of Proposition~\ref{signedplane},
the only input from the projection is the integrality
of the two traces after multiplication by a common
denominator. We now have this with $L_0$. As $D>4L_0^4$ eventually, we may thus assume
a positive realization. More explicitly, after taking
$E\ge E'$ as there, $E'\le2L_0$ and the algebraic integer
$L_0(\alpha-\alpha')/E$, with $\alpha=E/D$, must vanish.
Indeed its being nonzero would imply $D\le4L_0^4$
by the same norm computation. Then $\alpha$ is a positive
rational algebraic integer at most one, so $E=D$. This works even when
the signed character has more than two conjugates.

Pass to $\mathcal L$ in \eqref{Ureduction}. Indeed
$D'\le 2S=D^{o(1)}$, so $n\ge D^{1-o(1)}$. The trace for
$n$ is $c$ times that for $D$ and the positive realization
restricts. Both $t$ and its field are unchanged, and the
conclusion for the smaller spectrum suffices. Relabel
$\mathcal L,n$ as $\C,D$ and use $S$ for the new denominator.

Let $W$ be the matrix of $U_g$ from \eqref{Ug}. It is
irreducible by generation, as in Proposition~\ref{onlytwo}. Its spectrum
is closed under inversion, and its largest and smallest
eigenvalues $\eps^{\pm t}$ are simple. Any automorphism fixing
$K$ sends the positive character to one with the same eigenvalue
on $U_g$, so that all $d_i$ belong to $K$. The matrix $P$ of Section~\ref{plane},
which we now denote by $\Pi$, is precisely the spectral
projection for these two extremes.
Let $L$ be the least denominator of $\Pi$. We have $S\mid L$
by looking at $\Pi_{00}$. By
Proposition~\ref{planeineq}, \cite[Theorem~1.1]{BPS} and Theorem~\ref{main}, $D\ll_r L^8$.

Put $T_j=\eps^j+\eps^{-j}$. The matrix $W+W^{-1}$ is
integral. Interpolating on its distinct eigenvalues gives
\[
              L\mid\prod_{j}(T_t-T_j),
\]
where the product includes every distinct $0\le j<t$ in the
spectrum, including zero if it occurs. Also $L\mid D$ in the
algebraic integers because $D\Pi$ is integral and the
entries of $L\Pi$ together with $L$ have greatest common
divisor one. Hence $L\mid S(1+\eps^t)$.

At any finite place the common valuation of $1+\eps^t$
and $T_t-T_j$ equals the minimum of the valuations of
$1+\eps^t$ and $(1+\eps^j)^2$, since
$T_i+2=(1+\eps^i)^2/\eps^i$.
If $j=0$ the common ideal divides $(4)$.
Otherwise put $h=\gcd(t,j)$ and $y=\eps^h$.
The common ideal of $1+y^b,1+y^a$ divides $(2)$ unless
$a,b$ are both odd, in which case it is $(1+y)$.
Indeed, modulo the common ideal both powers are $-1$,
and B\'ezout's identity gives $y=\pm1$ with the required
sign in the odd case. Squaring the second generator therefore
costs at most $(4)$ in the first case. In the odd case the
new common ideal divides $(b(1+y))$, since
$(1+y^b)/(1+y)$ is congruent to $b$ modulo $1+y$.

Taking absolute norms, using
$N(1+\eps^h)^{1/2}\le2\eps^{h/2}$, and applying
$\min(x,\sum y_i)\le\sum\min(x,y_i)$ for nonnegative
valuations, gives
\[
 L\le S(4t)^r(\eps^t)^{\frac12\sum_j 1/b}
\]
with the sum of the statement. We have $t\ll\log D$
uniformly since $\eps+\eps^{-1}\ge3$ and $\eps^t\le D$.
Consequently $\sum_j1/b\ge1/4-o(1)$. A sequence of sums
of at most $r$ reciprocal integers cannot approach $1/4$
strictly from below. Indeed, along a subsequence every
denominator is constant or tends to infinity, and the
constant terms would already sum to $1/4$. This proves
the result.
\end{proof}

\section{Primitive prime divisors in a real quadratic field}
\label{primitivenorm}

Palcoux and Wang \cite[\S95]{PW} use primitive primes
and interpolation for rank eight. Here we compare the
primitive part of the norm with the full norm in a varying
real quadratic field. The proof in Section~\ref{extreme}
used a bounded set of
coefficients in the trace of the vacuum column. In larger
families many of these coefficients can vary. We instead
restrict a linear system to the local blocks at two that
meet either of the two extreme powers of $\eps$. A norm
comparison then uses all primitive primes simultaneously.
Write $N_{\rm pr}(D)$ for the part of the absolute norm of
$D$ supported on the rational primes where $\eps$ has residue
order exactly $2t$, with $D/D'=\eps^t$ as in
Corollary~\ref{fraction}. We retain full multiplicities.
The residue order is independent of the place over a given
prime, since conjugation inverts $\eps$. We call a prime
dividing $N(D)$ with this residue order a primitive prime.
Here $N(D)=DD'$.

\begin{theorem}\label{primbound}
Fix a rank bound and a bound on the valuations of $D$
above two. Suppose $K=\Q(D)$ is quadratic and the
category admits a positive realization.
For any fixed $\eta>0$, along a sequence with $D\to\infty$
satisfying
\[
                       N_{\rm pr}(D)>(DD')^{1/2+\eta},
\]
one has $D'\gg t$.

In particular, fix only a rank bound, bounds on the
denominators of $1/D+1/D'$ and $1/E+1/E'$, and $\eta>0$.
There are finitely many complex fusion categories up to tensor
equivalence with $\Q(D)$ quadratic and
$\varphi(2t)/t\ge1/2+\eta$. This gives finiteness whenever
$t$ has at most two distinct odd prime divisors.
\end{theorem}

\begin{proof}
Suppose $D\to\infty$ with $D'=o(t)$, so $t\to\infty$.
Use a positive realization.
Write $Q$ for the set of primes
in $N_{\rm pr}(D)$ for the current term. Every member is at least
$2t-1$, since the order of a norm-one unit divides $q-1$
or $q+1$ at a split or inert prime, respectively. At a
ramified prime that order is at most two. Every $q\in Q$ has the same residue order
$2t$ at all primes above it, since conjugation inverts $\eps$.

Apply \eqref{Ureduction}. The index $c\le D'=o(t)$ is
coprime to every member of $Q$ for all sufficiently large
terms. Thus $N_{\rm pr}(n)=N_{\rm pr}(D)$, while $nn'\le DD'$,
$n'\le D'$, and $n\ge D/D'=\eps^t\to\infty$. The dyadic
valuation bound passes to $n$. We can therefore assume that
$U_g$ generates $\C$, so in particular all simple dimensions
lie in $K$ as in Corollary~\ref{fraction}.

\smallskip
\noindent\textit{The two extreme characters at $q$.}
In the center $\M=\Z(\C)$ put $\delta=S e_0$ and
$\delta'=S e_J$ as in Section~\ref{extreme}. Simplicity of
the two extreme eigenvalues in Corollary~\ref{fraction}
shows that the idempotent $p$ selecting the two corresponding
characters of the ordinary fusion ring is integral at all
places above each $q\in Q$. Indeed, interpolate in
$U_g+U_g^{-1}$, where $g$ is quadratic conjugation. The
eigenvalue $\eps^t+\eps^{-t}$ is $-2$ in residue, and none
of the values for smaller nonnegative exponents reduces to
$-2$. Thus for each central simple $Y$
\[
                   \delta_Y+\delta'_Y=\tau([FY]p)
\]
is integral at these places, where $\tau$ extracts the
coefficient of the unit. In particular
$1+\eps^t=D(1/D+1/D')$ is divisible locally by $D$.
Moreover,
\begin{equation}\label{qtracezero}
        \theta_{Y,q}\ne1\quad\Longrightarrow\quad
                    \delta'_Y=-\delta_Y .
\end{equation}
Indeed, by local invariance \cite[Theorem~5.11]{Pa} the
unit coefficient $\tau([FY]p^{q^j})$ tends to zero at $q$
in this case, and $p$ is idempotent. Equivalently one can
use the rotation and cyclic-word argument of
Lemma~\ref{odddescent} with insertion $Y$ and powers of $q$.

For any $Y$ write $\delta'_Y/\delta_Y=\pm\eps^j$. Its
absolute value is at most $\FP J=\eps^t$.
Indeed, writing $\delta_Y=\FP(Y)/D$, its conjugate
is $S_{JY}$. The ratio is the value of a fusion character
on $J$ and its conjugate is its inverse. This gives the
same bound for the inverse and justifies the expression
with a sign, since a norm-one unit is totally positive
or totally negative.
Consequently $|j|\le t$. If $|j|<t$ and
$\delta'_Y\ne-\delta_Y$, then $1\pm\eps^j$ is a unit at
each $q\in Q$. Thus $\delta_Y$ is integral there by the trace
identity above. Its inverse is integral as well, by the
formal codegree formula in Section~\ref{local}.

For a prime $q\ge5$ such a coordinate is $q$-invariant even
without a hypothesis on its twist. The argument of
Corollary~\ref{sparse}(1) gives an invariant line. The local
upper unipotent is conjugate to its fourth power via the
diagonal with first entry two, and has $q$-power order.
Its scalar on the line is therefore one. Thus among the
intermediate labels only those with $\delta'_Y=-\delta_Y$
can fail to be $q$-invariant. Any such failure implies
\begin{equation}\label{smalldeltaq}
                         \delta_Y\le 1/q .
\end{equation}
Indeed $\delta_Y^{-2}$ is a positive rational integer.
At an unramified $q$ dividing it, the valuation is at least
two, since $\delta_Y\in K$. At every other $q\in Q$ the
unit argument applies.

\smallskip
\noindent\textit{Restriction to finitely many dyadic blocks.}
Let $\mathcal H$ consist of the central objects whose simple
constituents $Y$ have $|\FP(Y)'|=\FP(Y)$. This is a fusion
subcategory since equality in Perron domination passes to all
summands of a product of two such simples, with multiplication
of the signs. These are precisely the labels with $j=t$,
and the signed Galois permutation $\Gamma$ for $g$ exchanges
them with the labels with $j=-t$. The positive-sign part
$\E$ is $F^{-1}(\B)$, where $\B$ is the subcategory of
integral simples of $\C$. An object of rational dimension
has equality term by term with positive sign under conjugation.
The dimension $n=\FP\B$ is bounded by
\cite[Proposition~8.38]{ENO}. Since $J$ centralizes $\E$
by the equality $S_{JY}=\eps^t\delta_Y$ there, and $FJ=U_g$
generates $\C$, the first part of the proof of
Lemma~\ref{full} shows that $\E\to\B$ is fully faithful.
The sign grading then gives $\FP\mathcal H\le2\FP\E\le 2n$
by equality of the dimensions of graded components.
Thus $\mathcal H$ has bounded rank, and its simple dimensions
belong to a finite set since their squares are integers.

By Corollary~\ref{sparse}(2) and the local block theorem
\cite[Corollary~2.4 and Theorem~3.2]{Pa}, the matrix $W=S_2$
is block diagonal on sets of bounded cardinality. In fact,
in each connected component of its support graph some row
has support the whole component, and the sizes of row
supports are bounded. Retain just the components meeting
the two sets of extreme labels. After passage to a subsequence,
fix the indexing on this bounded union, the entries of $W$
there, the positions with $\theta_{Y,2}=1$, the extreme
positions, their permutation with signs, and the dimensions
on $\mathcal H$. These choices are possible by the support
bound, the finiteness of the entries and the bound on the
number of extreme labels. Keep also the subset of intermediate positions
which fail to be $q$-invariant for at least one $q\in Q$.

On these blocks consider the linear subspace defined by
$T_2W^{-1}v=W^{-1}v$. Only the positions where the twist
has trivial $2$-part and the matrix $W$ enter its definition,
so it is fixed. Project it onto the extreme positions and
the retained intermediate positions failing invariance.
The image is a closed linear subspace. It contains the
projection of $D'(\delta-\delta')$, since $W^{-1}S=S_{2'}$
commutes with $T_2$ and $e_0,e_J$ have twist one.
On the indicated intermediate positions the projections
tend to zero by \eqref{smalldeltaq} and $D'=o(t)$.
On the extremes the projections converge as well.
Choose $v$ in the subspace with the limiting projection
and extend it by zero outside these blocks. We obtain
\[
              T_2 W^{-1}v=W^{-1}v,\qquad T_2 S v=S v
\]
as in \eqref{support}. The other intermediate entries need
not have limits.

Put $r_{\mathcal H}=\sum_{Y\in\Irr\mathcal H}\FP(Y)e_Y$
and let $r'_{\mathcal H}$ be obtained by conjugating its
coefficients. On the extreme positions $v$ equals
$\Gamma r'_{\mathcal H}-r'_{\mathcal H}$. In fact at
$Y\in\mathcal H$ the limit is $-\FP(Y)'$, and at its
Galois mate the limit is $\FP(Y)$, since the permutation
sign is the sign of $\FP(Y)'$. The remaining part of $v$,
and hence its $S$-image, is $q$-invariant. At any $Z$ with
$\theta_{Z,q}\ne1$ it follows that
\[
 \begin{aligned}
  (S v)_Z
    &=g(Sr_{\mathcal H})_Z-(S r'_{\mathcal H})_Z\\
    &=-\bigl(S(r_{\mathcal H}+r'_{\mathcal H})\bigr)_Z
      =-2(Sr_\E)_Z .
 \end{aligned}
\]
Indeed $(Sr_{\mathcal H})_Z$ is either zero or
$(\FP\mathcal H)\delta_Z$ by the regular idempotent formula,
$\FP\mathcal H$ is integral, and \eqref{qtracezero} applies.
This treats the negative signs without a positivity assumption
on the conjugate row. Since $T_2 S v=S v$, no simple of
$\E'$ has twist divisible in order by $2q$, for any $q\in Q$.

\smallskip
\noindent\textit{Reduction at all primitive primes.}
Lemma~\ref{full} and Proposition~\ref{splitting} now give
\eqref{factors} with the same exclusion for every $q\in Q$.
We invoke the proofs, which use the two-class hypothesis
only to establish the following inputs. The object $FJ$ generates by
\eqref{Ureduction}, $\E$ centralizes $J$ by its defining
positive sign, and $n$ and $\FP\E$ are bounded. The
nonintegrality of $(\FP\E)/D$ at $q$ is automatic.
The rank of $\C_0$ is bounded by $hr$: each simple is a
summand of a free module on a simple $X$, whose endomorphism
space has dimension $[XA:X]\le h$.

In the notation of Sections~\ref{factor} and \ref{parity},
$h$ is the dimension of the Tannakian subcategory
$\E\cap\E'$, $D_0=D/h$, and $f=\FP\F$. For each simple
$Z$ of $\F$ set
\[
 a_Z=\sum_{P\in\Irr\C_0}\FP(P)\nu_2^Z(P)
                         =D_0 R^\F_{0Z} R^{\M_0}_{00}.
\]
Every $\FP(P)$ belongs to $K$ by the underlying dimension
formula. The indicators take values in a fixed finite set:
the inserted objects have bounded dimensions and twists of
bounded order, and rigidity bounds the rotation spaces as
after \eqref{sumB}. In particular, after fixing $\F$ and
the finite modular data used here, all $a_Z$ belong to the
compositum $L$ of $K$ with a fixed number field. At any embedding
restricting to the identity on $K$ we have $|a_Z|\ll\sqrt D$
by Cauchy--Schwarz. At each other embedding $|a_Z|\ll\sqrt{D'}$
by the same argument with the sum of squares $D'_0$.

In \eqref{modularcongruence} the reduction holds modulo
the entire local ideal $(D)$ for all $q\in Q$ at once.
Indeed choose the same exponent $b$ and the same cyclotomic
automorphism for all these primes. The error in
Lemma~\ref{replace} is integral there, $h$ is a unit,
and $\eps^t\equiv-1$ modulo $(D)$ there.
Enlarge $L$ once to include the bounded-order roots of unity
and $\sqrt f$. Then
\[
          a_Z-\kappa\sqrt f R^\F_{0Z}
\]
is divisible locally by $D$ at all places of $L$ over $Q$.
This follows by extending each place to the field of the
modular data of the given term and then restricting back.
All denominators away from these primes can be cleared by
a fixed integer. If this difference is nonzero its absolute
norm after this clearing is at least
$N_{\rm pr}(D)^{[L:K]}$, whereas the archimedean bounds give
$O((DD')^{[L:K]/2})$, uniformly as $[L:K]$ is bounded. Hence every difference is zero eventually.
Taking the squared norm of this row and using unitarity yields
\[
                  D_0^2 |R^{\M_0}_{00}|^2=f .
\]

Apply \eqref{sumind} to $\M_0$ itself at the vacuum. Since
its center is $\M_0\boxtimes\M_0^{\rm rev}$ we obtain
\[
 \sum_{Y\in\Irr\M_0}\FP(Y)\nu_2(Y)
          =(\FP\M_0)|R^{\M_0}_{00}|^2=1.
\]
Modulo twice the ring of algebraic integers the left side
equals $\sum_Y\FP(Y)$: non-self-dual labels occur in equal
pairs, and self-dual labels have indicators $\pm1$. Squaring
gives $\FP\M_0\equiv1$ modulo two. But
$\FP\M_0=D_0(D_0/f)$ with $D_0/f$ integral since
$\F\subset\C_0$. Thus $N(D_0)$ is odd. Corollary~\ref{splits}
would then give a nontrivial proper subfield of the quadratic
field $\Q(D_0)=K$, a contradiction.

For the last assertion, bounded denominators give a positive
realization by the first part of the proof of
Corollary~\ref{fraction}. Now $s=1/D+1/D'$ ranges over a finite
set, since $0<s\le2$. Pass to a fixed $s$. Thus $D'$ is
bounded and we can fix $K$ by Lemma~\ref{field}, since
$|1/D-1/D'|$ is bounded away from zero. Now $D=(1+\eps^t)/s$ has bounded dyadic valuations
by the proof of Lemma~\ref{field}. Its primitive part contains
that of $\Phi_{2t}(\eps)$ away from the fixed primes of $s$.
The same proof gives
\[
   \log N_{\rm pr}(D)
          \ge \varphi(2t)\log\eps-O(\log t),\qquad
   \log D=t\log\eps+O(1).
\]
Apply the first assertion with a slightly smaller positive
$\eta$. Finally $\varphi(2t)/t$ is the product of $1-1/p$
over odd primes dividing $t$, at least $8/15$ when there
are at most two.
\end{proof}

\subsection{Orders of the unit on the dyadic blocks}\label{orders}

We can retain many primes of nonmaximal order in the last
argument. This gives a necessary condition involving only
boundedly many fractions, even if $t$ has arbitrarily many
distinct prime divisors. For a quadratic field $\Q(D)$ and a positive realization, first
pass to $\mathcal L$ in \eqref{Ureduction} and relabel
$\mathcal L,n$ as $\C,D$ for the following definition.
Define a set $\mathcal J\subset\{1,\dots,t-1\}$ as follows.
\begin{enumerate}
\item Include $j$ when an ordinary codegree satisfies
$f/f'=\eps^j$.
\item In the dyadic blocks of $\Z(\C)$ meeting an extreme
position of the proof of Theorem~\ref{primbound}, include
$j$ when $\delta'_Y/\delta_Y=\pm\eps^{\pm j}$
at some intermediate position $Y$.
\end{enumerate}
For $j\in\mathcal J$ put $b_j=t/\gcd(t,j)$. Retain the
distinct odd $b_j$ in a set $\mathcal B_*$. Each exceeds one.
Define
\[
 \lambda(\mathcal B_*)=
   \sum_{\mathcal A\subseteq\mathcal B_*}
      \frac{(-1)^{|\mathcal A|}}{\mathrm{lcm}(\mathcal A)},
              \qquad \mathrm{lcm}(\varnothing)=1 .
\]
This is the density of integers divisible by none of the
members of $\mathcal B_*$.

\begin{theorem}\label{cover}
Suppose $\Q(D)$ is quadratic, the rank and the valuations
of $D$ over two are bounded, and $t\to\infty$. Write $\operatorname{den}$ for the least positive denominator.
Assume a positive realization,
$\operatorname{den}(1/D+1/D')=D^{o(1)}$ and
$D'=O(t^{1-\delta})$ for some $\delta>0$.
Then eventually
\[
                          \lambda(\mathcal B_*)<1/2 .
\]
In fact the inequality holds on a subset of $\mathcal B_*$
with bounded members. In particular these odd denominators
cannot all be covered by two primes, in the sense that each
denominator is divisible by at least one of the two primes.
If both reciprocal traces in Theorem~\ref{primbound} have
bounded denominators, neither the assumption of a positive
realization nor the separate dyadic valuation bound is needed.
\end{theorem}

\begin{proof}
We may decrease $\delta$ so $0<\delta<1$. By
\eqref{Ureduction}, all the hypotheses pass to the reduced
category: $c\le D'=O(t^{1-\delta})$, $n\ge\eps^t$ and the
new reciprocal trace has denominator dividing the original
one. Work with this reduced category.
Let $Q$ consist of the primes $q\mid N(D)$ such that the
residue order of $\eps$ is $2h$, where
\[
 h\mid t,\qquad t/h\text{ odd},\qquad h>t^{1-\delta/2},
 \qquad h\nmid j\quad\text{for all } j\in\mathcal J.
\]
Write $N_Q(D)$ for the part of $N(D)$ on these primes. We claim
\begin{equation}\label{selected}
                     N_Q(D)\ll (DD')^{1/2}.
\end{equation}
Otherwise pass to a subsequence where the quotient tends to
infinity. The preceding proof works with this $Q$. In detail,
no smaller ordinary exponent gives $-2$ on interpolation,
since $\eps^j\equiv-1$ would require $h\mid j$.
This proves \eqref{qtracezero} for every central label and
the local divisibility of $1+\eps^t$ by $D$. For the unit
test on the intermediate labels we need only the retained
dyadic blocks. At their nonzero intermediate exponents
$\eps^j\not\equiv\pm1$. Exponent zero with positive sign
gives the unit $2$ in that test. Thus the only possible
failures are the trace-zero coordinates of
\eqref{smalldeltaq}. Since $q\ge 2h-1$, we still have
$D'/q\to0$ uniformly. The same linear projection, centralizer
calculation and norm comparison give an odd norm for $D_0$,
again impossible. This proves \eqref{selected}.

Put $P_d=1+\eps^d$ and $s=1/D+1/D'$. We have $D=P_t/s$,
and both the numerator and denominator of $s$ are $D^{o(1)}$
since $0<s\le2$. Also
$\log(DD')\sim t\log\eps$ and
$\log N(P_d)=d\log\eps+O(1)$ uniformly. For $b\mid t$ odd
the ideal $(P_{t/b})$ divides $(P_t)$. The common divisor
of the ideals for a nonempty subcollection of
$b\in\mathcal B_*$ is the ideal
$(P_{t/\mathrm{lcm}(b)})$ by the B\'ezout argument in
Corollary~\ref{fraction}. Inclusion-exclusion at each
valuation therefore gives for their least common multiple
$\mathfrak a$ the estimate
\[
 \log N\mathfrak a
       =(1-\lambda(\mathcal B_*))\,t\log\eps+O(1).
\]
The error is bounded since the number of retained blocks
and their sizes are bounded.

We justify using these ideal multiplicities when discarding
whole primes. At an odd prime over $q\ge5$ of residue order
$2h$ with $t/h$ odd, the valuation of $P_t$ exceeds that of
$P_h$ by $v_q(t/h)$, by the binomial expansion as in
Lemma~\ref{field}. For primes of order $2h$ with $h$ dividing
a member $j$ of $\mathcal J$, the integer $b_j$ is odd and
$P_h$ divides $P_{t/b_j}$. Thus the excess over
$\mathfrak a$ costs $O(\log t)$ in log norm. The primes
with $h\le t^{1-\delta/2}$ cost at most
\[
 O\bigl(t^{1-\delta/2}\tau(t)\log\eps+\log t\bigr)
                  =o(t\log\eps),
\]
by summing the log norms of $P_h$ over divisors $h$ of $t$
and charging the excess once. At two the valuations of $D$
are bounded by hypothesis. At three the contribution to
$\log N(P_t)$ is $O(\log\eps+\log t)$: the residue order
is at most eight, and after one cubing of a principal unit
the valuation of its difference from one exceeds $1/2$.
The initial valuation is bounded by the norm of
$\eps^{3k}-1$ for a residue order $k\le8$.
The change from $P_t$ to $D$ costs $o(\log D)$ in all.
Consequently
\[
        \log N_Q(D)\ge
             (\lambda(\mathcal B_*)-o(1))\, t\log\eps .
\]
Comparison with \eqref{selected} gives
$\lambda(\mathcal B_*)\le 1/2+o(1)$.

Along any subsequence we can fix the number of denominators
and make each constant or tending to infinity.
The limiting density is that for the constant denominators,
by inclusion-exclusion. This rational number has odd denominator
and hence is strictly less than $1/2$. This also gives the bounded-subset assertion
by contradiction, considering successively larger cutoffs.
If two primes suffice, the density is at least
$(1-1/3)(1-1/5)=8/15$. Finally bounded denominators of both
traces give the positive realization, fixed field and bounded
dyadic valuations as in Theorem~\ref{primbound}.
\end{proof}

\Needspace{13\baselineskip}
\subsection{A ramified prime and the integral subcategory}
\label{ramifiedprime}

There is a second use of the local blocks. When the prime
of the blocks acts nontrivially on the dimension field, a
single primitive prime suffices. Write $n_{\rm int}$ for
the dimension of the fusion subcategory of integral simples
in the original category.

\begin{theorem}\label{ramified}
Consider a sequence of bounded rank with $D\to\infty$,
$\Q(D)$ real quadratic and both reciprocal trace denominators
of Theorem~\ref{primbound} bounded. Pass to a subsequence
with $K=\Q(\sqrt k)$ and $n_{\rm int}$ fixed, where $k>1$
is squarefree. For each prime $p$ ramified in $K$ such that
$p\nmid n_{\rm int}$ and $k\nmid n_{\rm int}$, one has
\[
                         v_p(D)\longrightarrow\infty ,
\]
with $v_p(p)=1$. In particular $2\mid k$ forces
$2\mid n_{\rm int}$.

If the unit is the only integral simple, the discriminant
of $K$ must be odd, $K$ must contain a unit of norm $-1$,
and $t$ must eventually be odd with $v_p(t)\to\infty$
for every prime $p\mid k$. In particular, under the rank and
trace bounds there are only finitely many such categories
with even quadratic discriminant, up to tensor equivalence.
\end{theorem}

\begin{proof}
As in Theorem~\ref{primbound}, we may fix the field and
$s=1/D+1/D'$, use a positive realization and take
$D'=O(1)$. The integral dimension is bounded by
\cite[Proposition~8.38]{ENO}. Suppose that the valuations
at the indicated $p$ stay bounded along a subsequence.
Pass to \eqref{Ureduction}. This preserves $t$ and the
valuation bound, and the new integral subcategory $\B$
has dimension $n$ dividing $n_{\rm int}$ by
\cite[Proposition~8.15]{ENO}. Relabel as before.
Choose a single $q$ of order $2t$ for $\eps$ as in
Lemma~\ref{field}. Then $q\to\infty$, and $q$ divides
$D$ locally since $s$ is fixed and the reduction index is
bounded.

Use the notation $\mathcal H,\E,\Gamma$ from the proof
of Theorem~\ref{primbound}. We have $\mathcal H=\E$.
Indeed the negative component, if present, has dimension
$e=\FP\E$ and all its simple dimensions lie in
$\sqrt k\,\ZZ$, since they are anti-invariant algebraic
integers. Thus $k\mid e$. But $e\mid n$ by the fully faithful
embedding in $\B$, contrary to hypothesis. Restricting the
half-braidings as in Lemma~\ref{full} embeds $\E$ into
$\Z(\B)$ preserving twists. Since $p\nmid n$, these twists
have orders prime to $p$ by \cite[Corollary~5.17]{Pa}.

Choose $\sigma_a$ acting nontrivially on $K$ and trivially
on the prime-to-$p$ part of the level. Such a choice exists
because $K\subset\Q(\zeta_L)$ is ramified at $p$. Then
$\Gamma=H(a)^{-1}$ of \eqref{gal} belongs to the local
group at $p$. Put
\[
                 w=\Gamma r_\E-r_\E .
\]
Since $\Gamma$ normalizes the upper unipotents, $T_p w=w$.
Also $\Gamma^2r_\E=r_\E$. Indeed $\sigma_a^2$ fixes every
entry of the vacuum column, so the signed permutation
preserves every dimension with positive sign, and preserves
the set of integral labels. Thus $\Gamma w=-w$.

Apply the block argument of Theorem~\ref{primbound} up to
the construction of $v$, with $\{q\}$ for $Q$ and $p$ in
place of two. The support and finiteness argument of
Corollary~\ref{sparse}(2) works at any fixed prime by using
$p^c S_p$ integral, and \cite[Theorem~3.2]{Pa} applies there.
Since $D'/q\to0$ and $\mathcal H=\E$, the same projection
gives $T_p S v=S v$ and $v-w$ invariant under the local
group at $q$.

Let $P_q$ be the orthogonal projection onto the orthogonal
complement of the $q$-invariants. It commutes with the full
representation by normality and unitarity. Thus
$P_qw=P_qv$ is fixed by both $T_p$ and $S^{-1}T_p S$,
hence by the entire local group at $p$. Since $\Gamma$
negates it, $P_qw=0$.

This is impossible. At every label $Z$ with
$\theta_{Z,q}\ne1$, the regular idempotent formula and
\eqref{qtracezero} give
\[
      (S w)_Z=(\sigma_a-1)(S r_\E)_Z=-2(Sr_\E)_Z.
\]
At least one such entry is nonzero, as in Lemma~\ref{full}.
Otherwise $T_q$ fixes both $r_\E$ and $S r_\E$ so that
$S r_\E=S_{q'}r_\E$ is integral at $q$, although its
vacuum entry is $e/D$. Thus $Sw$ is not $q$-invariant.
This proves the valuation assertion. Valuations over two
are bounded by Lemma~\ref{field}, giving the claimed
restriction when $2\mid k$.

Now take $n_{\rm int}=1$. The same argument excludes all
even discriminants. Return to the original $D=(1+\eps^t)/s$.
At each odd ramified prime the norm-one unit $\eps$
reduces to $1$ or $-1$. Hence it reduces to $-1$ and $t$
is odd. The binomial expansion gives $v_p(t)\to\infty$
since $v_p(1+\eps^t)\to\infty$. For $p=3$ one may first
cube $-\eps$ to obtain valuation greater than $1/2$ for
the difference from one.

Finally the ideal $(1+\eps)$ is Galois invariant, so that
its norm has even valuations at unramified primes. At every
ramified prime $1-\eps$ is a unit and
$(1+\eps)/(1-\eps)$ is a nonzero rational multiple of
$\sqrt k$. Thus the norm has odd valuation there. Write
$N(1+\eps)=k m^2$ with $m$ a positive integer. Then
$(1+\eps)/(m\sqrt k)$ has square $\eps$ and norm $-1$,
as asserted.
\end{proof}

\subsection{Multiplicity of the primitive primes}
\label{multiplicity}

A height-zero row also gives a bound when the local blocks
have unbounded size. We use valuations with $v_\ell(\ell)=1$.
For any prime $\ell$ write $P_\ell$ for the orthogonal
projection off the local invariants as in the preceding proof.

\begin{theorem}\label{powerful}
Let $K=\Q(D)=\Q(\sqrt k)$ be quadratic with $k>1$
squarefree, and suppose $k\nmid n_{\rm int}$. Assume a
positive realization. Let $Q$ consist of the unramified
primes $q\ge5$ with $q>\max(n_{\rm int},D')$,
$v_q(D)>0$ and residue order $2t$ for $\eps$. Then
\begin{equation}\label{qquant}
     (1/D'-1/D)^2\sum_{q\in Q}q^{2-v_q(D)}
                         \le4 n_{\rm int}.
\end{equation}
In particular, retain $k\nmid n_{\rm int}$ and assume that
the rank and both reciprocal trace denominators are bounded.
Even without assuming a positive realization, every
primitive prime satisfies $v_q(D)\ge2$ for all sufficiently large $D$.
Only boundedly many can have $v_q(D)=2$.
\end{theorem}

\begin{proof}
Apply \eqref{Ureduction}, whose index is at most $D'$.
It preserves every $m_q=v_q(D)$ for $q\in Q$, increases the difference
$1/D'-1/D$ by the index factor, and can only decrease the
integral dimension by a divisor. Relabel the reduced category
as before. Choose a prime $p\mid k$ with $p\nmid n_{\rm int}$.
By the argument of Theorem~\ref{ramified} we have
$\mathcal H=\E$ and the objects of $\E$ have twists of order
prime to $p$ and to every $q\in Q$. Put
\[
      r=r_\E,\quad w=\Gamma r-r,\quad
      z=\delta-\delta',\quad b=1/D'-1/D .
\]
Here $\Gamma$ is the local diagonal of the preceding proof,
and $b>0$. All local diagonals
at $p$ act on $w$ by the nontrivial local quadratic character,
whose conductor is at least $p$. Indeed the diagonals inducing the
identity on $K$ leave the vacuum column fixed as a signed
permutation, hence act by positive permutations preserving
the integral labels and their dimensions. The remaining ones carry
$r$ to $\Gamma r$.

Let $B$ be the union of the $p$-blocks meeting $\Irr\E$.
Each such block is preserved by the local group at $p$,
since it is stable under $S_p$ and $T_p$. Thus $\Gamma$
preserves the blocks and $B$ contains both sets of extreme
labels. The restriction $z_B$
of $z$ to these blocks, extended by zero, is fixed by the
lower unipotents at $p$, since $z=S(e_0-e_J)$ and the
blocks are stable under the local group. On the extremes
$z_B=bw$ exactly. We claim
\begin{equation}\label{errorrow}
                 \sum_{q\in Q} q^2\|P_q(z_B-bw)\|^2 \le 4n_{\rm int}.
\end{equation}

For each intermediate coordinate $Y$ let $Q_Y$ consist
of those $q\in Q$ for which $e_Y$ fails to be $q$-invariant.
Only $Y$ with $Q_Y\ne\varnothing$ can contribute.
By \eqref{smalldeltaq} and its proof they satisfy
$\delta_Y'=-\delta_Y$, with $\delta_Y^{-2}$ a positive
integer divisible by every $q^2$ for $q\in Q_Y$. Write
$d_Y=-v_p(\delta_Y)$, so $p^{2d_Y}\mid\delta_Y^{-2}$.
The product of the distinct squares dominates their sum,
and $p\notin Q$. Here $2d_Y$ is a nonnegative integer
since $\delta_Y^{-2}$ is an integer. Thus
\[
            \delta_Y^2\sum_{q\in Q_Y}q^2\le p^{-2d_Y}.
\]
In each retained block choose $X\in\Irr\E$ in that block.
Since $\FP(X)\mid n$ by \cite[Theorem~1.1]{BPS} in $\B$ and the fully
faithful embedding, $X$ has height zero at $p$. Indeed
$-v_p(\delta_X)=v_p(D)$ is the maximum possible.
For each $Y$ in this block \cite[Theorem~3.2]{Pa} gives
\[
                       v_p((S_p)_{XY})=-d_Y.
\]
This entry is integral away from $p$ and belongs to the
cyclotomic field of $p$-power level, with its unique prime
over $p$. Its mean squared absolute value over all embeddings
is therefore at least $p^{-2d_Y}$ by its norm and the
arithmetic-geometric mean inequality. Summing over the row
and using unitarity at every embedding gives
$\sum_Y p^{-2d_Y}\le1$ on the block. The number of retained
blocks is bounded by the rank of $\E$, hence by $n_{\rm int}$.
For each $q$, discard all coordinates killed by $P_q$ before
using its operator norm bound one. Summing and using
$z_Y=2\delta_Y$ on the contributing positions proves
\eqref{errorrow} independently of $v_p(D)$.

For each $q\in Q$ the vector $P_q w$ is fixed by the upper unipotents at $p$
and transforms under the diagonals by the same quadratic
character. By the local version of \eqref{fourier}, obtained
by averaging over the $p$-power level alone, its orthogonal
projection onto the lower-unipotent invariants has norm at
most $p^{-1/2}\|P_qw\|$. Since $P_qz_B$ is itself a lower
invariant, \eqref{errorrow} gives
\[
        b^2(1-1/p)\sum_{q\in Q}q^2\|P_qw\|^2\le4n_{\rm int}.
\]

On the other hand the sum $r+\Gamma r$ is $q$-invariant.
Indeed $T_q$ fixes it, and \eqref{qtracezero} and the
regular idempotent formula imply that $T_q$ also fixes its
$S$-image. Thus $P_qw=-2P_qr$. The number
$\langle r,S_qr\rangle$ is rational, since every Galois
automorphism of the local cyclotomic field acts on $S_q$
by right multiplication by a local diagonal fixing $r$.
Here $q$ is unramified in $K$, so these diagonals preserve
the vacuum column. Also $q^{m_q} S_q$ is integral by
Lemma~\ref{int}, since the valuations of $D$ over $q$
all equal $m_q$. Consequently
\[
     0<\|r\|^2-\langle r,S_q r\rangle
         =\tfrac12\|(1-S_q)r\|^2
         \le 2\|P_qr\|^2
\]
is a rational number with denominator dividing $q^{m_q}$,
hence at least $q^{-m_q}$. Strict positivity holds because $T_q$
fixes $r$ and $q$-invariance would make $e/D$ integral at
$q$, as before. We obtain $\|P_qw\|^2\ge2 q^{-m_q}$,
giving \eqref{qquant} since $p\ge2$.

Finally, along an unbounded sequence under the trace bounds,
Theorem~\ref{primbound} and its proof allow us to fix $K$,
use a positive realization, and keep $D'$ bounded. Since
$n_{\rm int}$ is bounded and every primitive prime is at
least $2t-1\to\infty$, \eqref{qquant} excludes valuation
one at all such primes and bounds the number of terms with
valuation two. Unramified valuations are integers.
\end{proof}

\section*{Acknowledgment}
I chose the fixed-rank question for complex fusion categories
and gave priority to removing auxiliary hypotheses. I asked
for a result in arbitrary rank if the unrestricted problem
remained open. Astra, an AI assistant from OpenAI, developed the
arguments using local modular matrices, second indicators and
relative induction, field generation and unit equations, checked the proofs and sources, and drafted
the manuscript. A separate review by Astra covered the argument
for Theorem~\ref{main} and its applications in Section~\ref{intro}.
A further review by Astra checked the two-coset and norm
arguments and supplied the centralizer bound $D\le r m^2$
when \eqref{generation} fails. In a separate calculation
Astra sharpened the projection and trace denominator estimates,
developed the arguments on quadratic unit exponents and
primitive primes, and cross-checked the three-coset and
relative degree arguments. A further calculation and review
by Astra led to the bimodule and induction results in
Section~\ref{threecosets}.

\end{document}